\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage{newtxtext,newtxmath}
\usepackage[width=6.24in,height=9.07in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{enumitem,fancyhdr}
\usepackage[hypertexnames=false,hidelinks,pdftitle={Ternary cubic forms and the second moment of 3-torsion in class groups of quadratic fields},pdfauthor={Manjul Bhargava}]{hyperref}
\usepackage{xurl}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}\newcommand{\LL}{\mathcal L}
\newcommand{\V}{\mathcal V}

\newcommand{\Cl}{\mathrm{Cl}}\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Nm}{\operatorname{N}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SL}{\mathrm{SL}}\newcommand{\GL}{\mathrm{GL}}\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\disc}{\operatorname{disc}}\newcommand{\pr}{\mathrm{prim}}
\newcommand{\eps}{\varepsilon}\newcommand{\vol}{\operatorname{vol}}

\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\newcommand{\gb}{\mathfrak b}
\newcommand{\ind}{\mathbf 1}

\newcommand{\Reg}{\operatorname{Reg}}\newcommand{\FF}{\mathbb F}\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\PGL}{\mathrm{PGL}}\newcommand{\PP}{\mathbb P}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\sll}{\mathfrak{sl}}\newcommand{\so}{\mathfrak{so}}
\newcommand{\Adele}{\mathbb A}
\newcommand{\Dfr}{\mathfrak D}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\discF}{\operatorname{disc} F}
\newcommand{\lat}{\Lambda}

\newcommand{\Sel}{\operatorname{Sel}}
\allowdisplaybreaks[1]
\title{Ternary cubic forms and the second moment\\
of $3$-torsion in class groups of quadratic fields}

\author{Manjul Bhargava}

\date{December 14, 2026}
\begin{document}
\maketitle

\vspace{-.225in}
\begin{abstract}
We prove that, when real quadratic fields $K$ are ordered by discriminant,
the average value of $|\Cl(K)[3]|^2$ is $22/9$. The corresponding average
for imaginary quadratic fields ordered by absolute discriminant is $6$.
These results confirm the predictions of the Cohen--Lenstra heuristics
for the second moment of $3$-torsion in both families. 

We parametrize and count pairs $(F,G)$ of binary cubic forms,
with $F$ integral and $G$ classically integral, for which the
discriminant of $F$ equals the reduced discriminant of $G$.
To do so, we express plane sections of $F(s,t)+G(r,v)=0$ as
determinants of $3\times3$ matrices of integral linear forms.
Our principal external analytic input is the
effective equidistribution theorem of Einsiedler, Margulis and
Venkatesh for closed orbits of semisimple groups.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a quadratic field $K$ of discriminant $D$, let
$h_3(D)=|\Cl(K)[3]|$ denote the number of elements of order dividing
$3$ in the class group of $K$. In \cite{P}, Pagano made an important     breakthrough by proving 
that the second moment of $h_3(D)$ is bounded for both real and
imaginary quadratic fields.\footnote{In \cite[\S1.5]{P}, Pagano describes
how he obtained the upper bound with the aid of the Cogentic system
using an internal version of Gemini~4.}. His paper inspired this work. 

The purpose of this article is to determine these second moments exactly.
Specifically, we prove the following two theorems.

\begin{thm}\label{thm:positive}
As $D$ ranges over the discriminants of real quadratic fields, the mean size of $h_3(D)^2$ \linebreak is~$22/9$.
\end{thm}

\begin{thm}\label{thm:negative}
As $D$ ranges over the discriminants of imaginary quadratic fields, the mean size of $h_3(D)^2$ is~$6$.
\end{thm}

Both results agree with the predictions of Cohen and Lenstra
\cite{CL}. More precisely, summing over fundamental quadratic
field discriminants, we obtain
\begin{equation}\label{eq:answers}
  \sum_{0<D\le X}h_3(D)^2=\frac{22}{3\pi^2}X+O(X^{1-\delta}),\qquad
  \sum_{-X\le D<0}h_3(D)^2=\frac{18}{\pi^2}X+O(X^{1-\delta}),
\end{equation}
where $\delta$ is a positive absolute constant.
The averages are unchanged for narrow class groups, since the kernel
of the map to the ordinary class group has order dividing two.
They are also unchanged upon restricting $D$ to any fixed set of
residue classes of positive density among the discriminants in
question (Corollary~\ref{cor:local3}). In fact, for any
set of residue classes modulo $N$ the error in the corresponding
formula, with the appropriate density in the main term, is
$O(N^A X^{1-\delta})$ for an absolute constant $A$.

By the theorem of Davenport and Heilbronn \cite{D}, the average
of $h_3(D)$ is $4/3$ for real quadratic fields and $2$ for imaginary
quadratic fields. Now the number of surjections from the ideal
class group onto $(\Z/3\Z)^2$ is
\[
                         (h_3(D)-1)(h_3(D)-3).
\]
Thus Theorems~\ref{thm:positive} and~\ref{thm:negative} are equivalent
to the assertion that the average number of such surjections is
$1/9$ for real quadratic fields and $1$ for imaginary quadratic
fields. Equivalently, the average numbers of unramified extensions
with Galois group $(\Z/3\Z)^2$ are $1/432$ and $1/48$, respectively.

\begin{cor}\label{cor:third}
The lower density of quadratic fields whose class number is divisible
by $3$ is at least $23/144$ among real quadratic fields and at least
$7/16$ among imaginary quadratic fields. The lower densities of
fields of $3$-rank exactly one are at least $17/108$ and $5/12$,
respectively.
\end{cor}
\begin{proof}
Since $h_3(D)$ is a power of $3$, we have
\[
 \ind_{h_3(D)=1}\le\frac{(h_3(D)-3)(h_3(D)-9)}{16},\qquad
 \ind_{h_3(D)=3}\ge\frac{(h_3(D)-1)(9-h_3(D))}{12}.
\]
Taking averages and using the first two moments gives the result.
\end{proof}

\subsection{From an upper bound to an asymptotic}

To prove his upper bound for negative discriminants
\cite[Theorem~1.1]{P}, Pagano counts subgroups of rank two,
choosing a reduced ideal for each of the four lines of such a
subgroup. The relations among these ideals lead to a count of
points in a family of lattices of rank three. The bound for
positive discriminants \cite[Corollary~1.2]{P} then follows by
Scholz reflection \cite{Sch}. Reflection alone leaves open how often the rank
increases by one, a question to which we return in
Corollary~\ref{cor:jump}.

Pagano points out two difficulties in obtaining a leading constant
by this method \cite[\S1.4]{P}. The application of Shiu's theorem
gives an upper bound for a sum of multiplicative weights. Moreover,
in one of the ranges the volume of the region in a typical fibre
and the covolume of the lattice are of the same order. Thus the expected number of
points is bounded, and the error in estimating it by the volume
can be as large as the main term.

How, then, can one compute the \emph{average} number of points
in a fibre? We pair a nontrivial cubic character of the class
group, taken up to inversion, with an ideal class killed by
three. For a given discriminant we may choose the character
and the class independently. Each admits an interpretation
in terms of binary cubic forms.

\subsection{From two binary cubics to a ternary cubic}\label{s:sections}

Let $K=\Q(\sqrt D)$ be a quadratic field of discriminant $D\ne-3,-4$.
For the first form we take the index form $F(s,t)$ of a cubic field
of discriminant $D$. There are $(h_3(D)-1)/2$ choices up to integral
equivalence. For the second we use the composition law for binary
cubic forms \cite{B}. Let $J$ be a fractional ideal of $K$ and
$\alpha$ a generator of $J^3$. In a basis $e_1,e_2$ of $J^{-1}$,
the associated form is
\[
 G(r,v)=\pi_D\bigl(\alpha(re_1+ve_2)^3\bigr),\qquad
 \pi_D(\beta)=\frac{\beta-\bar\beta}{\sqrt D}.
\]
We orient the basis by $(\Nm\alpha)^{1/3}\pi_D(e_1\bar e_2)=1$,
using the signed real cube root. This is possible since
$|\pi_D(e_1\bar e_2)|=(\Nm J)^{-1}$. Replacing $(J,\alpha)$ by
$(tJ,t^3\alpha)$ and $e_i$ by $e_i/t$ preserves both the condition
and the form. We take $G$ up to $\SL_2(\Z)$, so that conjugate
lifts, when distinct, are counted separately. The form $G$ is
\emph{classically integral}, i.e., its two middle coefficients are
divisible by $3$. The discriminant of $F$ and the \emph{reduced}
discriminant of $G$ are both $D$. Thus $\disc F=D$ and $\disc G=-27D$.

\begin{samepage}
We call the resulting class of $(J,\alpha)$ a \emph{lift} of
the ideal class of $J$. For each ideal class killed by three,
the lifts are parametrized by units modulo cubes. There are
$\nu=\nu_\sigma$ choices, where $\sigma=\mathrm{sgn}(D)$ and
$\nu_+=3$, $\nu_-=1$.
Omitting the single pair $(\OO_K,1)$ up to equivalence, we
are thus led to count
\begin{equation}\label{eq:pairnumber}
                  \frac{(h_3(D)-1)(\nu h_3(D)-1)}2
\end{equation}
pairs consisting of a cubic field and a nonidentity lift
$(J,\alpha)$. We shall show that the average of \eqref{eq:pairnumber}
is $3/2$ in \emph{both} signatures.
\end{samepage}

To see the advantage of counting these pairs, observe that
\[
 \frac{(h_3(D)-1)(\nu h_3(D)-1)}2
    =\frac{\nu}{2}(h_3(D)-1)(h_3(D)-3)+\frac{3\nu-1}{2}(h_3(D)-1).
\]
The first term is $\nu/2$ times the number of surjections
onto $(\Z/3\Z)^2$, and the mean of the second is known by
Davenport--Heilbronn. Thus we need never test two classes for
linear independence. In the real case we retain both nonidentity
unit classes above the principal ideal class.

To bring the two binary cubics together, consider the cubic surface
\[
                         F(s,t)+G(r,v)=0
\]
in $\PP^3$. A primitive vector $z=ae_1+be_2$ of $J^{-1}$ determines
the plane $br=av$. We call $z$, or equivalently the corresponding
vector $w=\alpha^{1/3}z$ in $\alpha^{1/3}J^{-1}$, a \emph{mark}. Since
$\gcd(a,b)=1$, the integral solutions of $br=av$ are precisely
$(r,v)=(au,bu)$ with $u\in\Z$. Thus the equation of the plane
section is $T(s,t,u)=0$, where
\[
                    T(s,t,u)=F(s,t)+cu^3,\qquad c=G(a,b).
\]
We take $c>0$. All these ternary cubics have vanishing Aronhold
invariant, since over $\overline{\Q}$ each is equivalent to
$s^3+t^3+u^3$.

In passing to the plane section we have retained only one value
of $G$. How, then, can we recover $G$? We do so by keeping track
of an integral linear determinantal representation
\begin{equation}\label{eq:ternary}
                  \det(sM+tN+uP)=F(s,t)+c u^3
\end{equation}
subject to the local conditions of Section~\ref{s:matrix}.

\subsection{Recovering the two binary cubics from the matrices}\label{s:outline}

Since $\det P=c$, the left side of \eqref{eq:ternary} is
$c\det(sX+tY+uI)$, where $X=MP^{-1}$ and $Y=NP^{-1}$.
The coefficient of $u^2$ shows that $X,Y$ are traceless.
For a traceless $3\times3$ matrix $Z$ we have
\[
       \det(Z+uI)=u^3-\tfrac12\Tr(Z^2)u+\det Z .
\]
Thus the vanishing of the coefficient of $u$ says precisely
that $X$ and $Y$ span a totally isotropic plane in the
eight-dimensional space $V=\sll_3$ with respect to the
quadratic form $q(Z)=-\Tr(Z^2)/2$ of signature $(3,5)$.
In addition to
the four coefficients of $F$, there are two invariants
\[
               x=-c^2\Tr(X^2Y^2),\qquad
               y=-c^3\det(XY-YX).
\]
These six invariants satisfy the relation
\begin{equation}\label{eq:pre-mark}
                         y^2=4x^3+D c^2 .
\end{equation}
We recognize the norm equation for the cube of an ideal
(cf.\ \cite[Lemma~3.2, (3.2)]{P}). Indeed, if $w=\alpha^{1/3}z$
then $w^3-\bar w^3=c\sqrt D$, so
$(\Tr w^3)^2=4(w\bar w)^3+Dc^2$. In Section~\ref{s:matrix}
we identify $x$ with $w\bar w$ and $y$ with $\Tr w^3$. Thus
the same pair of matrices gives both
\[
           F(s,t)=c\det(sX+tY)
       \quad\hbox{and}\quad
           \beta=\alpha z^3=\frac{y+c\sqrt D}{2}.
\]
Taking the cube root of the ideal generated by the element
on the right recovers $zJ$, hence the pair $(J,\alpha)$ up
to equivalence and the mark in a fixed representative.

In fact, the characteristic polynomial of the commutator gives
the second cubic after an explicit change of variables.
Complete $z$ to an oriented basis $z,z'$ of $J^{-1}$, and write
$G_z$ for $G$ in this basis. Put $w'=\alpha^{1/3}z'$ and
$b_0=\pi_D(w^2w')\in\Z$. Then
\[
 c^2G_z(r,v)=\det\big((cr+b_0v)I+cv[X,Y]\big),
               \qquad [X,Y]=XY-YX.
\]
Indeed, the orientation gives $w\bar w'-\bar w w'=\sqrt D$,
whence $cw'-b_0w=\bar w^2$. Cubing
$c(rw+vw')=(cr+b_0v)w+v\bar w^2$ and applying $\pi_D$ gives
$c^2G_z(r,v)=\lambda^3-3x\lambda v^2-yv^3$ with $\lambda=cr+b_0v$.
This is the displayed determinant by the calculation at the start
of the proof of Lemma~\ref{lem:quotient}. Replacing $z'$ by
$z'+mz$ changes $b_0$ by $mc$, giving the corresponding shear of $G_z$.

For example, let $D=-23$ and take
\[
       F(s,t)=s^3-st^2-t^3,\qquad
       \alpha=\frac{3+\sqrt{-23}}2,\qquad J=(2,\alpha).
\]
Then $J^3=(\alpha)$ and $J^{-1}=\Z+\Z\bar\alpha/2$. In this basis
\[
                         G(r,v)=r^3-6rv^2-3v^3.
\]
The mark $(1,0)$ gives the section $v=0$ and $c=1$. We have
\[
 \det\begin{pmatrix}
 s+u&0&t\\ 0&u-t&-s\\ -t&s-t&u-s+t
 \end{pmatrix}=s^3-st^2-t^3+u^3 .
\]
Here $P=I$, $x=2$, $y=3$ and $b_0=0$. Thus $G(r,v)$ is
simply $\det(rI+v[X,Y])$. The section has the rational
point $(0:1:1)$.

\subsection{The two binary cubics and \texorpdfstring{$3$}{3}-descent}\label{s:descent}

Why should ternary cubics with vanishing Aronhold invariant arise
in a second moment of $3$-torsion? Observe that the elliptic curve
in \eqref{eq:pre-mark} is precisely the Jacobian of our plane section.
Indeed, put $k=Dc^2/4$. In the normalization of \cite{BS}, the quartic and sextic invariants of $T$ are
\[
                         I(T)=0,\qquad J_6(T)=-27k.
\]
To check the constant, we may take $F=s^3+t^3$, since $J_6(T)$
and $\disc F$ transform by the same sixth power of the determinant
under a change of $s,t$. Then $\disc F=-27$ and the determinant
$H(T)$ of the matrix of second derivatives is $216cstu$.
Thus $H(H(T))=2(216c)^2H(T)$, giving the assertion by
\cite[(2)]{BS}. The Jacobian is therefore the curve
\[
            E=E_k:\quad \eta^2=\xi^3+k,
\]
and the representation \eqref{eq:ternary} furnishes the point
$R=(x,y/2)\in E(\Q)$.

By \cite[Proposition~29]{BS}, the $\PGL_3(\Q)$-orbits of everywhere
locally soluble ternary cubics over $\Q$ with invariants $0,-27k$
correspond to the elements of $\Sel_3(E)$. Here a change of variables
is accompanied by division by its determinant. Since the Aronhold
invariant vanishes, we have the $3$-isogeny
$\phi:E\to E'=E_{-27k}$ with kernel generated by $(0,\sqrt{k})$.
Writing $\widehat\phi$ for its dual, we have the exact
sequence of Selmer groups \cite[(22)]{BES}
\[
      0\longrightarrow\Sel_\phi(E)\longrightarrow\Sel_3(E)
           \longrightarrow\Sel_{\widehat\phi}(E').
\]
Here $E'[\widehat\phi](\Q)=0$ since $D\ne-3$, giving the initial
zero. Thus $|\Sel_3(E)|$ is $|\Sel_\phi(E)|$ times the number of
classes in $\Sel_{\widehat\phi}(E')$ that lift to $\Sel_3(E)$.

Both isogenies are already visible in our two binary cubics. The curves
\[
         C_F:\ F(s,t)=-cu^3,\qquad C_G:\ G(r,v)=cu^3
\]
are $\phi$- and $\widehat\phi$-coverings, respectively. Indeed,
writing the equations in the form $u^3=f$, the two forms $f$
may be taken to be $-F(s,3ct)/c$ and $G(r,cv)/c$. Their \emph{reduced}
discriminants are $4(-27k)$ and $4k$, respectively. The assertion
follows from \cite[\S3, (16)]{BES}, identifying $E_{729k}$ with
$E_k$ by $(\xi,\eta)\mapsto(\xi/9,\eta/27)$.

Let $\pi:C_F\to E'$ be the first covering. The fibre above the
origin consists of the three zeros of $F$ on $u=0$. Over $K$
the Galois action on these zeros gives precisely our unramified
cubic character, up to inversion. Moreover, this fibre is a line
section of $C_F$. Hence the $3$-covering associated to $T$ is,
up to sign, $\widehat\phi\circ\pi$. Indeed, for a geometric point
$Q$ of $C_F$ we have, in $\Pic^0(C_F)=E$,
\[
    [3Q-\pi^*(O)]=\pi^*[\pi(Q)-O]=\widehat\phi(\pi(Q)).
\]
The first equality follows since the three translates of $Q$
by $\ker\phi$ have sum $3Q$ in the divisor class group. The
second follows since pullback on the Jacobians is dual to $\phi$.

For $C_G$, put $z_0=(re_1+ve_2)/u$ on $u\ne0$. The covering
map to $E$ is, up to sign,
\[
        \xi=(\Nm\alpha)^{1/3}\Nm z_0,\qquad
        \eta=\tfrac12\Tr(\alpha z_0^3).
\]
Indeed, write $\ell=\alpha^{1/3}(re_1+cv e_2)$ and take conjugate
cube roots with product $(\Nm\alpha)^{1/3}$. Then
$g=G(r,cv)/c=(\ell^3-\bar \ell^3)/(c\sqrt D)$ and the determinant
of $\ell,\bar \ell$ is $c\sqrt D$ by orientation. Thus the covariants
in \cite[(13)--(16)]{BES} are
$h_g=\det(\partial_i\partial_jg)/36=-\ell\bar \ell$ and
$\partial(g,h_g)/\partial(r,v)=-3(\ell^3+\bar \ell^3)$, giving the
map above on returning to the original variables.
In particular $(a:b:1)$ maps to $R$. Choosing the descent map $\eta+\sqrt k$ with
$\sqrt k=c\sqrt D/2$, we obtain
\[
     \delta_{\widehat\phi}(R)
       =\left[\frac{y+c\sqrt D}{2}\right]
       =[\alpha z^3]=[\alpha]\quad\text{in }K^\times/K^{\times3}.
\]
The $3$-Kummer class of $R$ in $\Sel_3(E)$ thus maps to
$[\alpha]\in\Sel_{\widehat\phi}(E')$. If $C_F$ is everywhere
locally soluble, the class of $T$ comes from $\Sel_\phi(E)$,
so adding it to this lift leaves its image $[\alpha]$ unchanged.

We can now see how reflection enters. By Kummer theory the two
isogeny Selmer groups consist of classes $[\beta]\in L^\times/L^{\times3}$
of cube norm satisfying certain local conditions, with
$L=K'=\Q(\sqrt{-3D})$ and $L=K$, respectively \cite[\S3]{BES}.
As a first approximation, replace
these conditions in either field $L$ by the requirement that
$(\beta)=\mathfrak a^3$. Then $[\beta]\mapsto[\mathfrak a]$
gives, upon dividing out by units, precisely $\Cl(L)[3]$
(Section~\ref{s:counts}). The product of the sizes of these
two groups is $h_3(D')h_3(D)$, where $D'=\disc K'$. By Scholz's
reflection theorem \cite{Sch},
\[
           \tfrac13 h_3(D)^2\le h_3(D')h_3(D)\le 3h_3(D)^2.
\]
For $D>0$ we shall see that the mean of $h_3(D')h_3(D)$ is $10/3$
(Corollary~\ref{cor:jump}).

This comparison is heuristic, since the local conditions depend
on $c$ and one must also account for lifting. Our proof counts
the integral representations \eqref{eq:ternary} directly, even
when the section fails to be locally soluble. For $D=-23$, the
mark $(-1,1)$ gives $c=2$ and
\[
 \det\begin{pmatrix}
    s+u&-u&-t\\ t&s&t+u\\ -u&t-u&s-u
 \end{pmatrix}=s^3-st^2-t^3+2u^3 .
\]
Here $x=3$ and $y=-4$, so the Jacobian has the rational point
$(3,-2)$. Yet the section has no $\Q_2$-point. In a primitive solution
over $\Z_2$, reduction modulo $2$ forces $s,t$ to be even, and
then reduction modulo $4$ forces $u$ to be even.

\subsection{Averaging over the lattices of matrices}

For $|D|\asymp B^4$ the lattice $\alpha^{1/3}J^{-1}$ has the
same covolume as $\OO_K$, namely $\sqrt D$ or $\sqrt{|D|}/2$
according as $D>0$ or $D<0$. We therefore count marks $w$ of
length of order $B$. Away from their zeros,
\[
       x=w\bar w,\qquad y=w^3+\bar w^3,\qquad
       c=(w^3-\bar w^3)/\sqrt D
\]
have orders of magnitude $B^2,B^3,B$, respectively. We first
restrict $(D/B^4,c/B,x/B^2)$ to a compact set where these
conditions hold and $c>0$.

In Section~\ref{s:marked} we associate to $c$ a family $\LL(c)$
of rational isometric images of $\sll_3(\Z)$. Section~\ref{s:matrix}
shows that, in addition to the conditions on $F$, we must require
$X,Y$ to span a primitive sublattice of a member of $\LL(c)$.
There is one such lattice for each projective row and each unit
modulo $c$, giving
\[
 \#\LL(c)=\#\PP^2(\Z/c\Z)\,\varphi(c)
         =c^3\prod_{p\mid c}(1-p^{-3}).
\]
Summing over $c\asymp B$ gives order $B^4$ lattices. Yet the
invariants $D/c^4,x/c^2,y/c^3$ of $X\wedge Y$ remain bounded,
and after real conjugation the two-vector lies in a fixed
compact annulus. Thus the region in which we must count
points in each lattice does not grow.

The key observation is that simultaneous conjugation of $X$
and $Y$ preserves \emph{every coefficient} of $F$ as well as
$x$ and $y$, whereas it moves the lattice containing $X$ and
$Y$. We may therefore introduce an average over conjugates
without changing the weight of a single arithmetic orbit.
More precisely, let $H=\PGL_3$ and let $W$ be a smooth weight
on the above compact set. We choose a compactly supported
function $f_{c/B}$ on the cone of isotropic two-vectors so that
\[
  \int_{H(\R)} f_{c/B}\bigl(g\cdot(X\wedge Y)\bigr)\,dg
             = W(D/B^4,c/B,x/B^2).
\]
Unfolding gives the integral over $H(\R)/H(\Z)$ of the
weighted count of primitive isotropic planes in the lattices
$g\lat$, for $\lat\in\LL(c)$. This first averaging is an
identity, with the normalization given in Section~\ref{s:unfold}.

Our principal external analytic input is the effective
equidistribution theorem of Einsiedler, Margulis and Venkatesh
\cite[Theorem~1.3]{EMV}. Indeed, each $\lat$ lies on a closed
$H(\R)$-orbit of volume $\gg_\eps c^{1-\eps}$ in the arithmetic
quotient of $\Spin(q)(\R)$. Since $H(\R)$ is a maximal connected
subgroup with finite centralizer, their theorem allows us, after
smooth truncation, to replace the average over each such orbit
by the average over the whole quotient, with a power saving in $c$.
A general isometry of $q$ need not preserve the determinant.
By this stage, however, the real weight has been incorporated
in $f_{c/B}$ and the congruences in the choice of integral pairs.

Unfolding on the orthogonal group gives a product of local
integrals. For $\disc F$ locally fundamental at $p$, the mark
contributes $1-p^{-2}$ independently of $F$, even at $2$ and
$3$. The full factor is $(1-p^{-2})^4(1-p^{-3})$ in the
normalization of Section~\ref{s:measures}.

\subsection{The two estimates at the cusps}

There are two uniformity questions, concerning lattices of
dimensions eight and two, respectively. First, the number of
primitive planes of bounded covolume in a lattice in $V$ can
be large when the lattice contains three short independent
vectors. To remove the truncation in the preceding argument,
we estimate the contribution of short vectors and of
three-dimensional sublattices of small covolume. For the latter
we use the two half-spin representations of $\Spin(q)$, which
we realize on traceless matrices over $\Q(\sqrt{-3})$.

Second, we must undo the choice of $z$. For this purpose
we scale $\alpha^{1/3}J^{-1}$ by $|D|^{-1/4}$ and count
primitive vectors in $R$ times a fixed region on which $c>0$.
For the identity lattice the only vectors in range for fixed
$R$ and large $|D|$ are rational and so have $c=0$. This
accounts for the subtraction of one in $\nu h_3(D)-1$.

After division by $R^2$ the main term for each nonidentity lift
is the area of the fixed region divided by $\zeta(2)$ and by the
covolume of the scaled lattice.
The error depends on the length of a shortest vector. In summing
these errors we must allow for the $(h_3(D)-1)/2$ choices of the
first cubic \emph{for each} lattice.

We prove that, with this multiplicity, the number of
nonidentity pairs $(J,\alpha)$ for which $B^4\le |D|<2B^4$
and $\alpha^{1/3}J^{-1}$ has a nonzero vector of length at
most $\rho B$ is
\[
                 O\bigl(B^4(\rho^2+B^{-\eta})\bigr)
                    \qquad (0<\rho\le1)
\]
for some $\eta>0$. For smooth weights the total error in the
normalized count is therefore $O(B^4(R^{-1}+B^{-\eta}))$.
We shall first let $B$ tend to infinity and then let $R$ grow.

To prove the short-vector estimate, mark a shortest vector and
choose its sign so that $0<c\ll\rho^3 B$. We must therefore
count planes for which $D/c^4$ may be large. We allow the
covolume of the plane to grow accordingly. When the determinant
is small on its unit circle, the plane is close to a pencil
of nilpotent matrices. We first fix the shorter member of a
reduced basis and then count the possibilities for the longer
one near a variety of dimension three.

This last estimate serves a further purpose. By Minkowski's
theorem every one of the quadratic lattices has a nonzero
vector of length $O(B)$. Taking a sufficiently large constant
in the same count therefore gives
$\sum_{|D|\le X}h_3(D)^2\ll X$ for either sign. We prove this
bound \emph{before} sieving for fundamental discriminants.
In the sieve, on writing $D=df^2$ with $d$ fundamental,
we can consequently use the bound at $X/f^2$.

After sieving and removing the mark, we obtain $9X/(2\pi^2)+o(X)$
pairs with $|D|\le X$ of either given sign.
Dividing by $3X/\pi^2+o(X)$ gives the mean $3/2$ in
\eqref{eq:pairnumber}.

Our proof is independent of Pagano's upper bound and the
analytic estimates of \cite{P}. To obtain the power saving in
\eqref{eq:answers} we need uniformity as the congruence level
grows. In Section~\ref{s:effective} we deduce this from the
equidistribution theorem at level one and the bounds for
matrix coefficients in \cite[\S6.3]{EMV}. We also use class
field theory, strong approximation and the Tamagawa number
theorem. For the first moment we use Davenport--Heilbronn
and give the count with congruence conditions in
Section~\ref{s:effective}.

\subsection{Organization of the paper}

Section~\ref{s:counts} relates the marked count to
\eqref{eq:pairnumber}. Section~\ref{s:marked} states the counting
theorem for pairs of matrices. We parametrize the integral orbits
in Section~\ref{s:matrix} and compute their densities in
Section~\ref{s:measures}.

We apply effective equidistribution in Section~\ref{s:periods}.
Section~\ref{s:heights} reduces the estimate in the cusps to bounds
for short vectors and short three-planes. We count the vectors in
Section~\ref{s:vectors}. For the three-planes we introduce the two
spinors in Section~\ref{s:triality} and count the regular orbits in
Section~\ref{s:planes}. Section~\ref{s:unfold} gives the main term
with finitely many congruence conditions.

Section~\ref{s:uniform} reduces the short-vector estimate in the
quadratic lattices to a count of planes of large covolume. We treat
large and small levels in Sections~\ref{s:growing}
and~\ref{s:close}, respectively. We carry out the sieve in
Section~\ref{s:sieve}. In Section~\ref{s:completion} we evaluate
the two moments and give several applications. In Section~\ref{s:effective}
we obtain the power saving by averaging a unipotent flow
on congruence covers and estimating the errors in the two
sieves. Appendix~\ref{ap:pencil} describes
the correspondence with pencils of ternary cubics.

\section{Pairs of cubic forms and the choice of a primitive vector}\label{s:counts}

\subsection{The ideal classes and their lifts}

Let $D$ be a quadratic field discriminant, $K=\Q(\sqrt D)$, and
$\OO=\OO_K$. We omit $-3,-4$, for which $h_3(D)=1$. Write
\[
 \V_D=\{(J,\alpha)\mid J^3=\alpha\OO\}/\sim,\qquad
 (J,\alpha)\sim(tJ,t^3\alpha),\quad t\in K^\times ,
\]
where $J$ is a fractional ideal and $\alpha\in K^\times$.
Put $\sigma=\mathrm{sgn}(D)$ and $\nu_+=3$, $\nu_-=1$.
The map $(J,\alpha)\mapsto[J]$ gives the exact sequence
\[
 1\longrightarrow\OO^\times/\OO^{\times3}\longrightarrow
 \V_D\longrightarrow\Cl(K)[3]\longrightarrow1 ,
\]
where the first map sends $\epsilon$ to $(\OO,\epsilon)$.
Thus $|\V_D|=\nu_\sigma h_3(D)$ by the unit theorem. The cubic fields
of discriminant $D$ correspond to inverse pairs of nontrivial
cubic characters of $\Cl(K)$ by class field theory
(Appendix~\ref{ap:pencil}), giving $(h_3(D)-1)/2$ choices.

To an element $(J,\alpha)$ of $\V_D$ we associate the lattice
\[
 M=\alpha^{1/3}J^{-1}\subset K_\infty,\qquad
 K_\infty=K\otimes\R=\begin{cases}
 \R\oplus\R&(\sigma=+),\\ \C&(\sigma=-).
 \end{cases}
\]
In the split case we take real cube roots in both factors. In the
complex case $M$ is well defined up to rotation by a cube root of
unity. We also write $M$ for the element of $\V_D$ and $1$ for the
identity, represented by the lattice $\OO$. We measure length by
the maximum of the two absolute values in $\R\oplus\R$ and by
the absolute value in $\C$. Write $\ell(M)$ for the length of a shortest
nonzero vector. Since $|\Nm\alpha|=(\Nm J)^3$, the covolume of $M$
is that of $\OO$, namely $\kappa_\sigma\sqrt{|D|}$, where
$\kappa_+=1$ and $\kappa_-=1/2$.

\subsection{A weighted estimate for short vectors}

We shall count primitive vectors in $M$ in a region whose diameter
is a large multiple of $|D|^{1/4}$. To recover the number of
lattices from this count, we need to bound the contribution of
those lattices having an unusually short vector. In the following
estimate we sum over fundamental discriminants of a given sign.

\begin{thm}\label{t:cusp}
For $B\ge 2$ and $0<\rho\le 1$ we have
\begin{equation}\label{e:cusp}
 \sum_{B^4\le |D|<2B^4} (h_3(D)-1)\,
  \#\{M\in\V_D\setminus\{1\}\mid\ell(M)\le \rho B\}
 \ll B^4(\rho^2+B^{-\eta})
\end{equation}
with an absolute $\eta>0$, for either sign of $D$. Moreover,
for fundamental discriminants of either sign,
\[
                    \sum_{|D|\le X}h_3(D)^2\ll X.
\]
\end{thm}

The weight $h_3(D)-1$ is twice the number of cubic fields of
discriminant $D$. The second assertion is due to Pagano
\cite[Theorem~1.1 and Corollary~1.2]{P}. In
Sections~\ref{s:uniform}--\ref{s:close} we give a proof of both
assertions for each sign, independent of Pagano's analytic
estimates. We shall then use the second assertion in the sieve
of Section~\ref{s:sieve}.

\subsection{Primitive values of the second cubic}

For $w\in M$ let
\[
       x(w)=w\bar w,\qquad
       c(w)=\pi_D(w^3),\qquad
       \pi_D(z)=\frac{z-\bar z}{\sqrt D}.
\]
In the split algebra $\sqrt D$ denotes $(\sqrt D,-\sqrt D)$,
with positive first coordinate. Writing $w=\alpha^{1/3}z$, we have
$x(w)=(\Nm\alpha)^{1/3}\Nm z\in\Q$ and $w^3=\alpha z^3$.
Since $M\bar M=M^3=\OO$, both $x(w)$ and $c(w)$ are rational
integers. Here products of lattices denote additive spans of
products, and $\pi_D$ extracts the coefficient of
$(D+\sqrt D)/2$ in the integral basis $1,(D+\sqrt D)/2$.
For $z=ae_1+be_2$ we thus have $c(w)=G(a,b)$, the coefficient of
$u^3$ in \eqref{eq:ternary}. 

One can also check directly that the $\SL_2(\Z)$-class of $G$
recovers the lift. An equality of two such forms gives a rational
linear map $z\mapsto z'$ of $K$ carrying one oriented basis to
the other. In the coordinates $z,\bar z$ the Hessian determinant
is a nonzero multiple of $z\bar z$, so the map preserves or
interchanges the two axes. Thus either $z'=tz$ and
$\alpha't^3=\alpha$, or $z'=t\bar z$ and $\alpha't^3=-\bar\alpha$,
for $t\in K^\times$. The second case reverses the orientation
of Section~\ref{s:sections}. The first gives equivalent lifts.

Taking trace and norm of $w^3$ gives $(\Tr w^3)^2=4x(w)^3+D c(w)^2$.
Choose nonnegative functions $W_0\in C_c^\infty(\{(x,c)\mid
 x>0,\ c>0,\ 4x^3+\sigma c^2>0\})$ and
$\Phi\in C_c^\infty(\R_{>0})$, neither identically zero. Put
\begin{align}
 A_\sigma(W_0)&=\frac1{\kappa_\sigma\zeta(2)}
        \int W_0(x,c)J_\sigma(x,c)\,dx\,dc,\label{e:A}\\
 J_+(x,c)&=\frac{2}{3\sqrt{4x^3+c^2}},\qquad
 J_-(x,c)=\frac{1}{\sqrt{4x^3-c^2}} .\notag
\end{align}
Write $M_{\pr}$ for the primitive vectors of $M$, i.e., those
outside $mM$ for every integer $m>1$. We call such a vector a
\emph{mark}. Its norm $x(w)$ may have a common factor with $D$.
For $R\ge1$ define the marked sum
\begin{equation}\label{e:marked}
 S_{R}(X)=\sum_{\mathrm{sgn}(D)=\sigma}
 \Phi(|D|/X)\frac{h_3(D)-1}{2}
 \sum_{M\in\V_D}\frac1{R^2}
 \sum_{w\in M_{\pr}}
 W_0\left(\frac{x(w)}{R^2\sqrt{|D|}},
         \frac{c(w)}{R^3 |D|^{1/4}}\right).
\end{equation}
Our task is thus to remove the mark from this sum.

\begin{thm}\label{t:unmark}
For either sign, we have
\begin{equation}\label{e:unmark}
 \lim_{R\to\infty}\limsup_{X\to\infty}
 \frac1X\left|S_R(X)-
 A_\sigma(W_0)\sum_{\mathrm{sgn}(D)=\sigma}
 \Phi(|D|/X)\frac{(h_3(D)-1)(\nu_\sigma h_3(D)-1)}{2}\right|=0.
\end{equation}
Consequently, the stated mean of $h_3(D)^2$, namely $22/9$ in the
real case and $6$ in the imaginary case, holds if and only if
for one such $W_0$ and every such $\Phi$ we have
\begin{equation}\label{e:target}
 \lim_{R\to\infty}\limsup_{X\to\infty}
 \left|\frac{S_R(X)}X-\frac{9}{2\pi^2}A_\sigma(W_0)
                         \int_0^\infty\Phi(t)\,dt\right|=0.
\end{equation}
\end{thm}

\begin{proof}[Proof of Theorem~\ref{t:unmark} from Theorem~\ref{t:cusp}]
The lattice $|D|^{-1/4}M$ has covolume $\kappa_\sigma$.
On this lattice the function summed at scale $R$ is the
pullback of $W_0$ under the respective maps
\[
 (u,v)\longmapsto(uv,u^3-v^3),\qquad
 z\longmapsto(|z|^2,2\Im(z^3))
\]
for $D>0$ and $D<0$. Both pullbacks are smooth and compactly supported.
The first map has two sheets, with absolute Jacobian
$3|u^3+v^3|=3\sqrt{4x^3+c^2}$. For the second map polar coordinates
give area $dx\,d\theta/2$, and the map
$\theta\mapsto 2x^{3/2}\sin(3\theta)$ has six sheets with derivative
of absolute value $3\sqrt{4x^3-c^2}$. This gives exactly the two
integrals in \eqref{e:A}.

Let $s=\min(1,|D|^{-1/4}\ell(M))$. We claim that the
innermost sum in \eqref{e:marked}, divided by $R^2$, is
\[
 A_\sigma(W_0)+O_{W_0}\left(\min\left(1,\frac{1}{Rs^{3/2}}\right)\right).
\]
The bound $O_{W_0}(1)$ follows since a ball of area $A$ about
the origin in a planar lattice of covolume $V$ contains at most
$\max(2,2A/V)$ primitive vectors. Unless they are collinear,
consecutive vectors in angular order form triangles with the
origin of area at least $V/2$ and with disjoint interiors.

For the other bound we may assume $Rs\ge1$. Write $f$ for the
pullback and first sum $f(w/T)$ over all vectors $w$ of the
normalized lattice. For $T\ge1/s$ the
error in replacing this sum by the integral divided by the
covolume is $O_{W_0}(s^{-2})$. Indeed, a reduced fundamental
parallelogram has diameter $O(1/s)$, so only $O_{W_0}(T^2)$
of its translates meet the support. Centre each at its lattice
point. The linear term in Taylor's formula integrates to zero,
leaving an error $O_{W_0}((Ts)^{-2})$ per parallelogram.
For $T<1/s$ the lattice lines parallel to a shortest vector
are spaced $\asymp1/s$ apart. Thus only $O_{W_0}(1)$ meet the
support, giving error $O_{W_0}(1+T/s)$.

Apply M\"obius inversion with $T=R/m$. Since $f$ is compactly
supported and $f(0)=0$, we may stop at $m\le CR/s$ for a fixed $C\ge1$.
The errors for $m\le Rs$ sum to $O_{W_0}(R/s)$ and those for
$Rs<m\le CR/s$ to $O_{W_0}((R/s)\log(2/s))$. Extending the
main term to all $m$ costs $O_{W_0}(Rs)$ and gives the factor
$1/\zeta(2)$. Dividing by $R^2$ and using $\log(2/s)\ll s^{-1/2}$
proves the claim.

On $B^4\le |D|<2B^4$ let $\mathcal N(u)$ be the number of nonidentity
lifts with $s\le u$, counted with weight $(h_3(D)-1)/2$. Then
$\mathcal N(u)\ll B^4(u^2+B^{-\eta})$ for $0<u\le1$, by \eqref{e:cusp}
with $\rho=2^{1/4}u$ when $\rho\le1$, and by the second assertion
of Theorem~\ref{t:cusp} otherwise. Summing the absolute errors
with these weights thus costs at most a constant times
\[
 \frac{\mathcal N(1)}R+\frac{3}{2R}\int_{R^{-2/3}}^1 \mathcal N(u)\,\frac{du}{u^{5/2}}
              \ll B^4(R^{-1}+B^{-\eta}).
\]
Indeed, each lift contributes its weight times
$\min(1,1/(Rs^{3/2}))$ to the expression on the left.

For $R=o(B)$ the identity lattice contributes nothing, since
a nonrational element of $\OO$ has length $\gg\sqrt{|D|}$ by
subtraction of its conjugate, and $c=0$ on the rational line.
This accounts for the subtraction of one in $\nu_\sigma h_3(D)-1$.
Summing over the finitely many dyadic intervals meeting the
support of $\Phi(|D|/X)$ and letting $X$ and then $R$ tend to
infinity proves \eqref{e:unmark}.

By Davenport--Heilbronn \cite{D} the average of $h_3(D)$ is $4/3$ for
$D>0$ and $2$ for $D<0$. Hence in either case the asserted average
of $h_3(D)^2$ is equivalent to the average $3/2$ for
$(h_3(D)-1)(\nu_\sigma h_3(D)-1)/2$. Multiplying by the density $3/\pi^2$
of fundamental discriminants of each sign gives the constant in
\eqref{e:target}.
Smooth test functions suffice, by positivity, approximation of
intervals, and the same $O(X)$ bound for the initial segment.
\end{proof}

\section{A counting theorem for pairs of traceless matrices}\label{s:marked}

\subsection{The lattices of matrices}

To count the terms of \eqref{e:marked}, we introduce a lattice
of matrices. Put $V=\sll_3$ and $L=V(\Z)$, with
\[
        q(X)=-\Tr(X^2)/2,\qquad
        (X,Y)=-\Tr(XY).
\]
The three pairs of opposite off-diagonal entries give three
hyperbolic planes. On the diagonal $q$ is $-(a^2+ab+b^2)$.
Thus $q$ has signature $(3,5)$ and Witt index three, and its
polar form has determinant of absolute value three.
We use $H=\PGL_3$ acting by conjugation. All Haar measures
on arithmetic quotients are probability measures unless a
differential is specified.

For a primitive column $b\in\Z^3$, define a shear on $V$ by
\[
        n_b(t)X=X+t\big((X^t b)\times b\big)b^t
\]
with the ordinary cross product. Replacing the cross product by
its negative only changes the sign convention for $\kappa$.
For each integer $c>0$ let $\LL(c)$ be the family of lattices
\begin{equation}\label{eq:packet}
         \lat=n_b(\kappa/c)L,\qquad
         b\in\PP^2(\Z/c\Z),\quad
         \kappa\in(\Z/c\Z)^\times
\end{equation}
where we choose a primitive lift of each projective row $b^t$.
Rescaling the row by a unit modulo $c$ multiplies $\kappa$ by
the inverse cube of that unit. We verify below that these choices
give the same family. For $c=1$ the family consists of $L$ alone.

For an ordered pair $X,Y\in\lat$ of independent, mutually orthogonal
isotropic vectors put
\[
         F(s,t)=c\det(sX+tY),\qquad D=\discF.
\]
The shear adds a matrix of rank at most one with fixed row $b^t$
to each member of the pencil. Its determinant is therefore
at most linear in $\kappa/c$, so $F$ is integral.
We retain only \emph{primitive pairs}, i.e., pairs for which
$X\wedge Y$ is primitive in $\wedge^2\lat$, or equivalently,
$\Z X+\Z Y$ is saturated in $\lat$. We use $\SL_2(\Z)$ changes
of basis and give each orientation weight $1/2$. Thus a test
distinguishing the two orientations contributes its average over them.
For $D\ne0$, Section~\ref{s:matrix} gives two further invariants
$x,y$ satisfying
\begin{equation}\label{eq:mark}
                       y^2=4x^3+Dc^2 .
\end{equation}

\subsection{The main term}

Let $W$ be smooth with compact support inside
\[
    \{(d,t,u)\in\R^3:t>0,\ d u\ne0,\ 4u^3+d t^2>0\}.
\]
By a local specification at a prime $p$ we mean a set of
congruence conditions on $c$ and the coefficients of $F$ modulo a
fixed power of $p$, invariant under $\SL_2(\Z)$ on the binary
variables. Write $\Phi_p$ for its characteristic function. We take
$\Phi_p=1$ outside a finite set $S$ of primes. By linearity, a
formula for products of local specifications gives one for
arbitrary Boolean combinations.

\begin{thm}\label{thm:marked}
Let $W$ be as above. Consider the $H(\Z)\times\SL_2(\Z)$-orbits
of quadruples $(c,\lat,X,Y)$ satisfying the prescribed local
specifications, with $F$ irreducible over $\Q$ and $D$ nonsquare.
Give each orbit weight $W(D/B^4,c/B,x/B^2)$. As $B\to\infty$,
half the sum of these weights is
\begin{equation}\label{eq:main}
 B^4\sum_{\sigma=\pm}\frac{3}{2 a_\sigma\zeta(2)^2}
 \left(\prod_p\frac{I_p(\Phi_p)}{I_p(\mathrm{fund})}\right)
 \int_{\sigma d>0}
 W(d,t,u)\,\frac{\mathrm{d}d\,\mathrm{d}t\,\mathrm{d}u}{\sqrt{4u^3+d t^2}}+o(B^4),
\end{equation}
where $a_\sigma$ is the order of the stabilizer in $\SL_2(\R)$ of
a real binary cubic of discriminant sign $\sigma$. Thus $a_+=3$
and $a_-=1$ (Section~\ref{s:unfold}). Here $\Phi_p=1$ outside $S$ and
the local integrals are defined in \eqref{eq:local}.
The ratios outside $S$ form an absolutely convergent product.
\end{thm}

\begin{cor}\label{cor:ctail}
For $R\ge1$, the terms for which $p^2\mid c$ for some prime
$p>R$ contribute
$O_W(B^4/R)+o_W(B^4)$ in absolute value, even without finite
local tests.
\end{cor}

In the proof of Theorem~\ref{thm:marked} we first impose two extra
local specifications. An irreducible reduction at one prime and a
separable reduction of splitting type $(1,2)$ at a second odd
prime guarantee irreducibility and nonsquare discriminant over $\Q$. In Section~\ref{s:unfold} we
remove these auxiliary conditions.

To apply the theorem to \eqref{e:marked}, we must identify
the orbits for fundamental $D$.

\begin{prop}\label{prop:ident}
Fix a fundamental discriminant $D$ and impose no auxiliary
conditions. For each $c,x$, half the number of orbits in
Theorem~\ref{thm:marked} with these invariants equals the number
of triples consisting of a cubic field of discriminant
$D$, an element $(J,\alpha)\in\V_D$, and a primitive $z\in J^{-1}$
with
\[
       c=\frac{\alpha z^3-\overline{\alpha z^3}}{\sqrt D}>0,
       \qquad
       x=(\Nm\alpha)^{1/3}\Nm z .
\]
Here we use the signed real cube root. For each virtual unit
$(J,\alpha)$ the cubic field may be chosen in $(h_3(D)-1)/2$ ways,
and we allow the norm $x$ to have common factors with $D$.
\end{prop}

\section{Integral determinantal representations of ternary cubics}\label{s:matrix}

\subsection{The rational quotient}

We first determine which data specify an orbit over an algebraic
closure. Fix $c\ne0$ over a field of characteristic zero. For a
pair $X,Y\in V$ satisfying $q(X)=q(Y)=(X,Y)=0$ and $D\ne0$, put
\[
      x=-c^2\Tr(X^2Y^2),\qquad y=-c^3\det[X,Y]
\]
where $[X,Y]=XY-YX$. Reversing the sign of $y$ replaces
$(y+c\sqrt D)/2$ by the negative of its conjugate.

\begin{lemma}\label{lem:quotient}
The quotient map
\[
        (X,Y)\longmapsto(F,x,y),\qquad
            F=c\det(sX+tY),\quad y^2=4x^3+\discF\,c^2
\]
is an $H$-torsor over the locus $\discF\ne0$ of the indicated
hypersurface. A change of basis $g\in\GL_2$ acts on $F$ by
substitution and multiplies $x,y$ by $(\det g)^2,(\det g)^3$,
respectively.
\end{lemma}
\begin{proof}
Put $Z=-c[X,Y]$. Comparing the coefficients of $s^2t^2$ in
$\Tr((sX+tY)^4)=0$ gives $\Tr((XY)^2)=-2\Tr(X^2Y^2)$.
Thus $\Tr(Z^2)=6x$ and
\[
                     \det(TI-Z)=T^3-3xT-y .
\]
The transformation laws follow since a change of basis
multiplies the commutator by $\det g$.

Over the algebraic closure write $X=MP^{-1}$, $Y=NP^{-1}$.
The two trace conditions and the three isotropy conditions
are equivalent to the vanishing of the five mixed coefficients
in the identity
\begin{equation}\label{eq:mixed}
   \det(sM+tN+uP)=\det(sM+tN)+u^3\det P ,
\end{equation}
as one sees by comparing the trace and second characteristic
coefficient of $sX+tY$. Simultaneous left and right changes of
basis on $M,N,P$ amount to conjugating the pair and choosing
$P$. Choose an invertible member of the pencil spanned by $M,N$
and make it the identity. Since $F$ has three distinct roots,
we can diagonalize a second member, and hence $M$ and $N$.
The three diagonal entries of $sM+tN$ are pairwise independent
linear forms. Their unique relation up to scale has all three
coefficients nonzero. Rescaling the rows by these coefficients
makes $M$ and $N$ traceless.

The coefficients linear in $u$ now force the diagonal
entries of $P$ to vanish. The two coefficients quadratic
in $u$ say that $P_{ij}P_{ji}=d$ is independent of the
unordered pair of unequal indices. Write
\[
  A=P_{12}P_{23}P_{31},\quad
  B'=P_{21}P_{32}P_{13},\qquad A B'=d^3,
      \qquad \det P=A+B'.
\]
For $M=\diag(1,0,-1)$ and $N=\diag(0,1,-1)$, direct
multiplication gives
\[
       D=\frac{c^4}{(A+B')^4},\quad
       x=-\frac{c^2 d}{(A+B')^2},\quad
       y=\frac{c^3(A-B')}{(A+B')^3}.
\]
For arbitrary diagonal trace-zero $M,N$ these expressions
are multiplied by $b^6,b^2,b^3$, respectively, where
$b=M_{11}N_{22}-M_{22}N_{11}$. This proves \eqref{eq:mark}.

Conversely, order the roots of $F$ and choose the three diagonal
forms with sum zero. Then $F$ fixes the ratio $c/\det P$, and
the displayed formulas determine $A,B',d$, with $AB'=d^3$ by
\eqref{eq:mark}. Since $\det P\ne0$, one of $A,B'$ is nonzero.
By diagonal conjugation we may set two entries of that cycle
equal to one. Its product fixes the third entry, and the opposite
products $d$ fix the remaining three. This works also for $x=0$.
The stabilizer in $\PGL_3$ is trivial, since it preserves the
three distinct eigendirections and the entries on a nonzero cycle.
These choices give algebraic charts after ordering the roots.
The residual scalar on the two diagonal matrices and
$P$ changes neither the pair nor its orbit. This gives
local sections and the unique conjugating element in
these charts, proving the torsor assertion.
\end{proof}

\subsection{The local lattices and their defining congruences}

We next describe the lattices \eqref{eq:packet} locally for
arbitrary $D$. Let $p^e\Vert c$. Write $n_b(t)=1+tN_b$.
The vector $(X^tb)\times b$ is perpendicular to both $b$ and
$X^tb$, so $(N_bX)^2=0$ and $\Tr(X(N_bX))=0$. Thus $n_b(t)$ is orthogonal.
Also $N_b^2=0$, so $n_b$ is a one-parameter unipotent group.
The cross-product formula gives
\[
   \Ad(g)N_b\Ad(g)^{-1}=(\det g)N_{g^{-t}b}.
\]
Thus integral conjugation permutes our family. Indeed $N_{ub}=u^3N_b$,
and if $b'\equiv b\bmod p^e$ then $N_{b'}-N_b$ is divisible
by $p^e$ and $N_{b'}N_b$ by $p^{2e}$, by the two cross-product
factors. Hence the lattice depends only on the indicated residue data.

Over $\Z_p$ choose coordinates with $b^t=(1,0,0)$,
absorbing all unit changes into $\kappa$. For $X,Y$
write $X_1=X,X_2=Y$. In block notation the graph is
\begin{equation}\label{eq:graph}
    X_i=\begin{pmatrix} a_i&r_i\\ p^{-e}v_i&B_i\end{pmatrix},
      \quad
    v_i\equiv k J r_i^t\bmod p^e,\qquad
                   J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\end{equation}
for a common unit $k$, with all displayed subblocks
integral before the factor $p^{-e}$. This also shows that
the lattice determines $b,k$. Indeed the rows of the
matrices after multiplication by $p^e$ recover the row
line modulo $p^e$, and \eqref{eq:graph} then recovers $k$. In particular
\[
       \#\LL(c)=c^3\prod_{p\mid c}(1-p^{-3}).
\]

If $F$ is primitive and $e>0$, at least one $v_i$ is
primitive, since otherwise every coefficient of $F$
is divisible by $p$. The same argument recovers the
unique lattice of the family containing the given pair.
Choose an integral $P$ of determinant $c$ with image
the column lattice annihilated by $b^t\bmod p^e$.
Let $M=XP,N=YP$. These are integral and have determinant
pencil $F$. In local bases making $P=\diag(p^e,1,1)$
up to a unit, $v_i$ are the reductions of the first
columns of $M,N$ below the initial entry. Similarly
$r_i$ are the remaining entries of their first rows.
The top left entries vanish modulo $p^e$ by tracelessness.
Conversely, for an integral presentation \eqref{eq:mixed} with
$\det P=c$ and cyclic cokernel, Smith normal form gives these
same blocks. It remains to check the congruence relating $v_i$
and $r_i$ in \eqref{eq:graph}. The three quadratic equations
imply, modulo $p^e$,
\begin{equation}\label{eq:graphcond}
                r_i v_i=0,\qquad r_1v_2+r_2v_1=0 .
\end{equation}
If the columns $v_1,v_2$ are independent modulo $p$, they form
a basis modulo $p^e$. By \eqref{eq:graphcond} the map taking
$v_i$ to $r_i^t$ is alternating, hence a scalar multiple of $J$.
The scalar is a unit by primitivity of $F$, proving the graph
condition. In rank one the graph condition forces the same
kernel modulo $p$ for $sv_1+tv_2$ and $sr_1+tr_2$. Intrinsically
these are the parameter kernels of
$(sM+tN)\xi$ and $\lambda^t(sM+tN)$ for generators $\xi,\lambda$
of the kernels of $P,P^t$ modulo $p$. In Smith coordinates the
top left entry of $sM+tN$ vanishes modulo $p$. Thus the common
linear factor of its first row and first column divides $F$
at least twice modulo $p$.

\subsection{A criterion for the existence of an integral orbit}

We call $D$ \emph{locally fundamental} at $p$ if, up to a
unit square, it is the discriminant of the maximal order in
a quadratic \'etale $\Q_p$-algebra. This includes the split
algebra. At $2$ the test involves both the valuation and the
square class of $D$.

\begin{prop}\label{prop:local}
Let $c\in\Z_p\setminus\{0\}$ and let $F$ be integral
with $D=\discF$ locally fundamental. Let $x,y\in\Q_p$ satisfy
$x\ne0$ and $y^2=4x^3+Dc^2$. In the quadratic algebra $K_p$ of
square class $D$ put
\[
                    \beta=\frac{y+c\sqrt D}{2}.
\]
There is a pair with these invariants in one of the local
lattices \eqref{eq:packet} if and only if
\begin{equation}\label{eq:primitive-j}
       (\beta)=\gb^3,\qquad
       \gb\subseteq\OO_{K_p},\quad
                      \gb\not\subseteq p\OO_{K_p}
\end{equation}
for some integral ideal $\gb$. All such pairs form one
$H(\Z_p)$-orbit. Each pair is primitive and determines its
graph lattice uniquely.
\end{prop}
\begin{proof}
An integral binary cubic with locally fundamental
discriminant is primitive, since otherwise $p^4\mid D$.
If the pair were imprimitive, a change of basis would make $X$
divisible by $p$ in the lattice. Replacing $X$ by $X/p$ would
give an integral cubic of discriminant $D/p^6$, again impossible.

We first put $M,N$ in an integral normal form, leaving only
$P$ to be determined. Write
$F=a s^3+b s^2t+c_0 st^2+d_0t^3$ after a determinant-one
basis change making $a d_0\ne0$ in $\Q_p$. Let $z$
have characteristic polynomial
$T^3-(b/a)T^2+(c_0/a)T-d_0/a$ in the associated
cubic étale algebra $C_p$. Then
\[
    1,\ \omega=az,\ \eta=az^2-bz
\]
span a ring, as follows from
\[
 \omega^2=b\omega+a\eta,\qquad
 \omega\eta=-c_0\omega+ad_0,\qquad
 \eta^2=-c_0\eta+d_0\omega-bd_0 .
\]
Its discriminant is $D$ by the Vandermonde formula.
Thus the ring is the maximal order $R$. Indeed, a proper
overorder would force $p^2\mid D$. This is impossible at odd $p$, and
at $2$ the quotient $D/4$, if integral, is $2$ or $3$ modulo
$4$, which cannot be a discriminant.

Identify the source of $M,N$ with $C_p$ by letting
$M^{-1}N$ act as $z$. The source lattice is an $R$-ideal since
$\omega,\eta$ act respectively by
$\adj(M)N,\ \adj(N)M-c_0 I$. By local principality we may
take this lattice to be $R$.
Let $\delta_1$ be trace dual to $\eta$. Then
$\delta_2=z\delta_1$ is trace dual to $\omega$.
These two elements span the trace-zero plane of the codifferent
$R^\vee$. Since $\Tr(\eta\delta_1)=1$, the three elements
$\delta_1,\delta_2,\eta\delta_1$ form an additive basis of $R^\vee$.
In particular $\delta_1,\delta_2$ generate $R^\vee$ as an ideal.
After a simultaneous change of sign if necessary we have
\[
      F=D\,\Nm(s\delta_1+t\delta_2).
\]
Indeed, before the change of sign,
$\delta_1=(3az^2-2bz+c_0)^{-1}$ has norm $-a/D$.
Identify the target with $C_p$ so that $M,N$ act by multiplication
by $\delta_1,\delta_2$, respectively. Its lattice then contains
$R^\vee$. Both lattices contain $\delta_1R$ with index $|a|_p^{-1}$,
by $\det M=a$ and the norm formula. Hence the target lattice is
$R^\vee$. The remaining changes of basis act by simultaneous
multiplication by an element of $R^\times$, with the common sign
already absorbed in the bases. This argument includes split algebras.

Use the basis $1,\omega,\eta$ on the source and its trace-dual
basis on the target. If $B$ is the embedding matrix of the former,
the latter has embedding matrix $B^{-t}$. Thus passage from
embedding coordinates to these bases multiplies the determinant
of each map by $(\det B)^2=D$. Order the embeddings so that
$\det B=-\sqrt D$. The columns of $\delta_1,\delta_2$ are,
up to a common sign, columns three and two of $B^{-t}$. Their
cross product is therefore $(1,1,1)^t/\sqrt D$. In embedding
coordinates the off-diagonal description of $P$ now gives
\[
          c=D(A+B'),\qquad x=-Dd,\qquad y=D\sqrt D(A-B').
\]
Thus the two components of $\beta$ are
$(\sqrt D)^3 A$ and $-(\sqrt D)^3 B'$.
Multiply the entries on the cycle $(12,23,31)$ by $\sqrt D$
and those on the reverse cycle by $-\sqrt D$. The products on
the two cycles are then $\beta$ and $\bar\beta$, and the product
of each pair of opposite entries is $x$. We determine the possible
valuations of these six scaled entries.

Suppose first $p\nmid D$. Work after unramified splitting,
where $P$ has integral entries. If $p\nmid c$, some
cyclic product is a unit, and on that cycle every
entry is a unit. The entries of the other cycle have
equal valuation by the opposite products. If $p\mid c$
the columns $v_i$ must be independent modulo $p$, since
otherwise $F$ would have a repeated root. If $d$ were a nonunit,
the directed graph of nonzero entries of $P\bmod p$ would have
no two-cycle. Since $p\mid c$, it could have no three-cycle
either, as the reverse cycle would then also be nonzero.
Thus $P$ would have a zero column. The images of the resulting
coordinate vector in the right kernel under the diagonal $M,N$
would be dependent, a contradiction. Hence $d$ is a unit. Conversely,
when $p\mid c$ and $d$ is a unit, $P$ has rank two
modulo $p$ and every coordinate of a nonzero right
kernel vector is nonzero. The two images are independent
and \eqref{eq:graphcond} suffices.

Suppose now $p\mid D$. Locally
$C_p=\Q_p\times K_p$. Indeed a totally ramified cubic
at odd $p$ has discriminant exponent at least two,
and at two it is tame with inertia of order three,
so has unramified quadratic resolvent. Use the
unramified coordinate first and put $r=\sqrt D$,
\[
         A_1=P_{12},\qquad A_2=P_{31},\qquad A_3=P_{23}.
\]
The other entries are their quadratic conjugates and
$A_1\bar A_2=A_3\bar A_3=d$. The bilinear form of
$P:R\to R^\vee$ is
\[
 y_1\Tr(A_1 x_2)+x_1\Tr(\bar A_2 y_2)
                      +\Tr(A_3\bar x_2 y_2).
\]
Consequently integrality means $rA_1,rA_2,rA_3$
are integral, since the local quadratic different
is generated by $r$. Write $i,j,k$ for their
valuations in $K_p$, with a uniformizer of valuation
one. Then $i+j=2k$ and $k=v_p x$.

If $k=0$, all three are units. The quadratic block
is unimodular and any nonzero kernel vector modulo
$p$, if present, is a unit of $R/pR$. Its first
coordinate must be nonzero by unimodularity, and its second
is a unit by the ratio of the two unit coefficients in the
second block. Thus $P$ has cyclic cokernel and the two
images under $M,N$ are independent in the singular
case.

If $k>0$, $P\bmod p$ is singular, since
$\beta$ has valuation $i+j+k=3k$ and so lies
in $p\OO_{K_p}$, forcing $p\mid c$. If $i,j>0$,
each term of the bilinear form modulo $p$ factors through
the residue field in its quadratic arguments. Rank two
requires $i=j=1$, since otherwise one outer map vanishes
entirely. In this case $k=1$.

If $i=0,\ j=2k\ge2$, the right kernel
contains the first coordinate and the left kernel
contains the nilpotent line of the ramified component
modulo $p$. The two corresponding conditions on a functional
in the trace-zero pencil are that it vanish on the first
coordinate and that it vanish on the nilpotent vector,
respectively. These conditions are independent, since the
two vectors remain independent modulo the span of $1$ in $R/pR$.
Thus the two parameter kernels are distinct and the graph
condition fails. The case $j=0,\ i=2k$ is the transpose.

For $i=j=k=1$ both kernels are precisely the
nilpotent line of the ramified component, so the
$v_i,r_i$ have rank one with the same parameter
kernel. Equations \eqref{eq:graphcond} give a unique
unit scalar modulo $p$. This suffices since then
$v_p c=1$. At odd $p$ all $A_i$ are units and
$c=D\Tr(A_1 A_2 A_3)$, where the trace reduces
to twice the nonzero residue. At two, $v_2 x=1$,
$v_2D=2$ or $3$, and $v_2 c\ge2$ would make
$4x^3+Dc^2$ have odd valuation five, contradicting
\eqref{eq:mark}.

Thus the three scaled entries in each cycle generate the same
ideal in the splitting algebra. The two cycles give the conjugates
of a primitive ideal in $K_p$. Indeed, in the unramified case
at least one cycle consists of units, and in the ramified case
the common valuation is $0$ or $1$. Taking products gives
\eqref{eq:primitive-j}. Conversely, these ideal conditions on
the entries imply integrality and the graph condition by the
same calculations.

It remains to construct the entries and check uniqueness.
If $C_p$ is split, choose any three generators of the
first prescribed ideal whose product is the specified
component of $\beta$. The opposite entries are
determined by $x$. Any two choices differ by the
cyclic ratios of three units, hence by integral
diagonal conjugacy. If $C_p$ is an unramified cubic
field, $K_p$ is split. Choose a generator in the
unramified cubic extension having the specified norm,
which is possible by surjectivity of the unit norm.
Its cyclic conjugates give the first three entries,
and the other three are again determined by $x$.
Two generators of the same norm differ by a ratio
of conjugate units, by Hilbert 90 and adjustment by a
power of the rational uniformizer.

Finally let $C_p=\Q_p\times K_p$ with $K_p$ a field,
ramified or unramified. In either case set $r=\sqrt D$ and
$(w_1,w_2,w_3)=r(P_{12},P_{31},P_{23})$, taking the rational
coordinate first. The required equations are
\[
         w_1\bar w_2=w_3\bar w_3=x,\qquad
                       w_1 w_2 w_3=\beta .
\]
Choose any generator $w_1$ of $\gb$, set
$w_2=x/\bar w_1$ and $w_3=\beta/(w_1 w_2)$.
All generate $\gb$, and the equations hold since
$\Nm\beta=x^3$. Replacing $w_1$ by a unit multiple
is accomplished by conjugating by a unit of
$\Q_p\times K_p$, and the other two entries follow.
This finishes existence and uniqueness. In the two bases just
specified the determinant pencil is $D\Nm(s\delta_1+t\delta_2)=F$
and the determinant of $P$ is $D(A+B')=c$.
\end{proof}

\subsection{Passage from local to global orbits}

For an irreducible $F$ of fundamental discriminant, the
Delone--Faddeev construction \cite{BST} identifies its
$\GL_2(\Z)$-class with a cubic field of discriminant
$D$. This holds also with ordinary substitution
because the determinant sign is absorbed by $-I_2$.

Fix such a representative $F$ and a marked virtual unit as in
Proposition~\ref{prop:ident}. Put $y=\Tr(\alpha z^3)$.
Then $\beta=(y+c\sqrt D)/2=\alpha z^3$ generates $(zJ)^3$, and
$zJ$ is a primitive integral ideal since $z$ is primitive in
$J^{-1}$. Thus Proposition~\ref{prop:local} supplies a point
of the torsor of Lemma~\ref{lem:quotient} over every $\Q_p$.
There is a real point since the real Brauer group has no
three-torsion. The torsor consequently has a rational
point by the Brauer--Hasse--Noether theorem and the
injection $H^1(\Q,\PGL_3)\hookrightarrow\operatorname{Br}(\Q)$.
One rational conjugation makes it integral with
the stated graph conditions everywhere. This is just
class number one of $\PGL_3$ over $\Q$, obtained by
taking a basis of the rank-three lattice specified
by the local lattices. Uniqueness of the integral
orbit follows from local uniqueness and triviality
of the rational stabilizer, since an everywhere
integral rational projective matrix belongs to
$H(\Z)$.

Conversely, suppose \eqref{eq:primitive-j} holds at every prime.
Then the global
$\beta=(y+c\sqrt D)/2$ determines the integral
ideal $\gb$ with $\gb^3=(\beta)$, and
$(\gb,\beta)=(zJ,z^3\alpha)$ for a unique nonzero
$z$ once representatives have been fixed. The primitivity of
$\gb$ gives the primitivity of $z$ in $J^{-1}$. The only
possible nontrivial cube roots of unity occur for
$D=-3$, which has no cubic fields of that discriminant.

A fixed representative $F$ has trivial $\GL_2(\Z)$
stabilizer, since its field is non-Galois and the
remaining rational scalars would have cube one.
Thus the $\GL_2(\Z)$-class consists of two $\SL_2(\Z)$-classes.
The preceding argument gives the full set of marks for each.
A change of determinant $-1$ interchanges the two orientations
and reverses the sign of $y$. This proves
Proposition~\ref{prop:ident}.
\hfill$\square$

\section{The local densities}\label{s:measures}

\subsection{The invariant differential and the fundamental discriminant condition}

We compute the local factors in Theorem~\ref{thm:marked}.
Let $dX$ be the coordinate differential on $V$ given by the six
off-diagonal entries and the first two diagonal entries. At each
place we use the absolute value of the rational residue differential
\[
       d\mu(X,Y)=\frac{dX\,dY}{dq(X)\,d(X,Y)\,dq(Y)}
\]
on independent orthogonal isotropic pairs. For a local
test $\Phi_p$ define
\begin{equation}\label{eq:local}
 I_p(\Phi_p)=\int_{c\in\Z_p}|c|_p^3
     \sum_{\lat_p\in\LL_p(c)}
     \int_{\substack{X,Y\in\lat_p\\X\wedge Y\ {\rm primitive}}}
         \Phi_p(c,F)\,d\mu_p(X,Y)\,dc .
\end{equation}
Here $dc$ gives $\Z_p$ volume one, and $\LL_p(c)$ is the local
family of Section~\ref{s:matrix} with $e=v_p c$. The single
value $c=0$ may be omitted. Give $H$ the invariant differential
$dh$ defined at the identity by the elementary matrices other
than $E_{33}$, taken modulo scalar matrices. Then
\[
    \vol H(\Z_p)=(1-p^{-2})(1-p^{-3}),\qquad
    \vol H(\R)/H(\Z)=3\zeta(2)\zeta(3).
\]
The first formula follows by dividing $\#H(\F_p)$ by $p^8$.
For the second, $\SL_3(\R)\to H(\R)$ is an isomorphism, also
on integral points, and in the indicated coordinates its
differential has determinant of absolute value three.
The standard determinant-one residue differential
on $\SL_3$ gives covolume $\zeta(2)\zeta(3)$ by
strong approximation and Tamagawa number one.
We use the analogous convention on $\SL_2$, of
covolume $\zeta(2)$.

\begin{lemma}\label{lem:density}
Write $dF$ for the coordinate differential on the four coefficients
of the binary cubic. At every place, on the torsor of
Lemma~\ref{lem:quotient}, we have
\begin{equation}\label{eq:torsor-measure}
     d\mu=|c|^{-3}\,dh\,dF\,\frac{dx}{|y|}.
\end{equation}
At a finite place the fundamental local factor is
\[
       I_p(\mathrm{fund})
           = (1-p^{-2})^4(1-p^{-3}).
\]
\end{lemma}
\begin{proof}
First take $c=1$ and compare the rational differentials on
the smooth torsor. Their ratio descends by $H$-invariance
to a regular unit on the base. Indeed $dx/y$ extends across
$y=0$ as a relative differential, since there $x\ne0$ and
$dx/y=dy/(6x^2)$ for fixed $F$. The ratio is also
$\SL_2$-invariant. At fixed $x,y$ we may therefore evaluate it on
$F=s^2t-(D/4)t^3$, where $D=y^2-4x^3$. Indeed this cubic has
discriminant $D$, and the real cubics of any given nonzero
discriminant form a single orbit, as recalled in
Section~\ref{s:unfold}. The resulting identity holds algebraically
by density. Thus the ratio is a unit of $\Q[x,y,1/D]$, hence
a constant times a power of $D$. Here we use that
Lemma~\ref{lem:quotient} applies also at $x=0$.
Under dilation of $X,Y$ both differentials have degree ten,
since $F,x,y$ have weights $3,4,6$. The power of $D$ is
therefore zero. Scaling $F,x,y$ by $c,c^2,c^3$, respectively,
multiplies $dF\,dx/y$ by $c^3$, giving \eqref{eq:torsor-measure}
up to a constant.

To determine the constant we may use the example of discriminant
$-23$ in Section~\ref{s:outline}. Order the eight entries of each
traceless matrix by rows, omitting the last entry. The minor of the
orbit tangent map $A\mapsto([A,X],[A,Y])$ on the coordinates
\[
       X_{12},X_{21},X_{22},X_{23},Y_{11},Y_{12},Y_{13},Y_{21}
\]
has determinant $-1$ in the indicated basis for $dh$. On the
complementary coordinates the Jacobian of
$(q(X),(X,Y),q(Y),F_0,F_1,F_2,F_3,x)$ has determinant $3$, where
$F_i$ is the coefficient of $s^{3-i}t^i$. Both determinants follow
by differentiating the traces, using $\det Z=\Tr(Z^3)/3$ for
traceless $Z$. Since $y=3$, the ratio of the two rational
differentials is $\pm1$.

We now evaluate $I_p(\mathrm{fund})$. The factor $|c|_p^3$
in \eqref{eq:local} cancels the factor $|c|_p^{-3}$ in
\eqref{eq:torsor-measure}. We may omit $xy=0$, a finite
set on each smooth curve with $F,c$ fixed and $c\ne0$.
By Proposition~\ref{prop:local}, each admissible fibre has volume $\vol H(\Z_p)$, since
each pair determines its graph lattice. For fixed $F$ of
locally fundamental discriminant we are left with the measure
$dc\,dx/|y|_p$, summed over the two sheets. In an integral basis of the quadratic
ring the coordinates of $\beta=(y+c\sqrt D)/2$
satisfy $d\beta=|1/2|_p\,dy\,dc$. Thus the measure
is the residue
\[
              \frac{d\beta\,dx}{d(\Nm\beta-x^3)}
\]
also at two. For a primitive integral ideal $\gb=(j)$ write
$\beta=j^3u$ and $x=(\Nm j)v$, where $u,v$ are units.
This contributes a factor $|\Nm j|_p$ to the measure.
Now put $u=vt$. Since $du\,dv=|v|_p^2\,dt\,dv$ and
$\Nm u-v^3=v^2(\Nm t-v)$, the remaining residue measure is
simply $dt$ on $v=\Nm t$. Thus the contribution of $\gb$ is
the additive volume of $j\OO_{K_p}^\times$. These sets partition
$\OO_{K_p}\setminus p\OO_{K_p}$ up to a null set, giving
$1-p^{-2}$ at every prime, independently of $F$.

Finally we compute the density of binary cubics of locally
fundamental discriminant. Squarefree divisors of degree three
on $\PP^1_{\F_p}$ of types $111$, $12$, and $3$ number
$\binom{p+1}{3}$, $(p+1)(p^2-p)/2$, and $(p^3-p)/3$,
respectively. Thus the types occur in the ratio $1:3:2$.
Allowing $p-1$ scalars, the separable reductions contribute
$(1-p^{-1})(1-p^{-2})$. There are $(p+1)p(p-1)$ reductions
with a double root and
a simple root. Move the roots to the coordinate axes and lift
the relatively prime linear and quadratic factors by Hensel's
lemma. In a monic chart centred at the double root, the quadratic
factor is
$T^2+bT+d$ with $p\mid b,d$. It gives a maximal
ramified ring precisely when $p^2\nmid d$,
of conditional probability $1-p^{-1}$.
Indeed, the polynomial is then Eisenstein. If $p^2\mid d$,
dividing a root by $p$ gives an integral element of a larger
order. The change to factor coordinates preserves Haar measure
on the residue class since the resultant is a unit, also at two.
A triple root cannot occur for a maximal cubic
algebra of locally fundamental discriminant,
and content divisible by $p$ is excluded.
Thus the second contribution is
$p^{-1}(1-p^{-1})(1-p^{-2})$.
Multiplying the density $(1-p^{-2})^2$ by the factor $1-p^{-2}$
for the mark and by $\vol H(\Z_p)$ proves the lemma.
\end{proof}

\subsection{The unrestricted local mass}

It remains to check convergence when no local conditions are
imposed. Write $J_p$ for the $d\mu_p$-volume of all primitive
pairs in $L_p$. By orthogonality of the shears and the count
of lattices in \eqref{eq:packet},
\[
 I_p(1)=J_p(1-p^{-1})
                \left(1+(1-p^{-3})\sum_{e\ge1}p^{-e}\right)
        =J_p(1-p^{-4}).
\]
The value of $J_p$ can be given explicitly at every prime. Write
$\chi_p$ for the Kronecker symbol $\bigl(\frac{-3}{p}\bigr)$.
We claim that
\begin{equation}\label{eq:pairmass}
       J_p=\frac{(1-p^{-6})(1-p^{-4})(1-\chi_p p^{-4})}
                      {1-\chi_p p^{-2}} .
\end{equation}

For $p\ne3$ the quadratic space modulo $p$ is the orthogonal sum
of three hyperbolic planes and the binary form $-(a^2+ab+b^2)$.
The latter is split precisely when $\chi_p=1$, a criterion valid
also at $2$. In dimension $2m$ the number of nonzero isotropic
vectors of this type is
$(p^m-\chi_p)(p^{m-1}+\chi_p)$. Indeed adjoining a hyperbolic
plane to a form in $n$ variables with $M$ zeros, including zero,
gives $pM+(p-1)p^n$ zeros. We choose the first vector in dimension
eight, and the second in the six-dimensional orthogonal quotient,
where each nonzero isotropic vector has $p$ lifts. The resulting
number of ordered pairs modulo $p$ is
\[
             p(p^4-\chi_p)(p^3+\chi_p)(p^3-\chi_p)(p^2+\chi_p).
\]
Each such pair is a smooth point of the three equations defining
$d\mu$, since its two vectors remain independent under polar duality.
Dividing by $p^{16-3}$ therefore gives \eqref{eq:pairmass}.

At $3$ the polar radical is the line of scalar matrices. The span
of a primitive pair cannot meet this line nontrivially on reduction.
Indeed if $Z=aI+3Z'$ is traceless with $3\nmid a$, then
$2q(Z)=3a^2-9\Tr((Z')^2)$ is nonzero modulo $9$. Conversely,
every pair which remains independent modulo the radical is a smooth
point. There are $3^3(3^6-1)(3^4-1)$ such reductions, by counting
in the nondegenerate spaces of dimensions seven and five and
including the lifts along the first vector and the two radical
coordinates. Division by $3^{13}$ again gives \eqref{eq:pairmass}.
In particular $I_p(1)/I_p(\mathrm{fund})=1+O(p^{-2})$, as
required for absolute convergence in Theorem~\ref{thm:marked}.

\section{Equidistribution of the closed orbits}\label{s:periods}

\subsection{The volume of a closed orbit}

For each $c$ we wish to average a count of planes over the
lattices \eqref{eq:packet} and their $H(\R)$-translates.
We first show that the associated closed orbits have large volume.

Let $G=\Spin(q)$, and at each finite place let $K_p^0$ be the
stabilizer of $L_p$ in $G(\Q_p)$. For a fixed positive integer
$N$ let $K_p(N)$ be the subgroup of $K_p^0$ acting trivially
on $L_p/NL_p$ and put $\Gamma(N)=G(\Q)\cap\prod_p K_p(N)$. Strong approximation away from infinity
applies since the rational quadratic space contains
three hyperbolic planes. Thus the corresponding adelic
quotients modulo the finite compact subgroups are
the real congruence quotients $G(\R)/\Gamma(N)$. Both $H$ and the
unipotent shears lift to $G$. For $H$, the central
kernel $\mu_3$ of $\SL_3\to\PGL_3$ maps trivially to
the degree-two spin kernel.

The subgroup $H(\R)$ is connected with no compact
factor and is maximal connected in $G(\R)$. Indeed
over the complex numbers the decomposition of the
Lie algebra under $H$ is
\[
        \so(V)=\wedge^2 V
                   =\sll_3\oplus\Sym^3(\C^3)
                            \oplus\Sym^3((\C^3)^\vee).
\]
The operators $N_b$ of Section~\ref{s:matrix} and their conjugates
by $X\mapsto X^t$ give the two summands of dimension ten.
Indeed, they depend cubically on $b$, and the resulting maps
from the two symmetric cubes are nonzero, hence injective by
irreducibility. The dimensions now give the decomposition.
The bracket of either summand with itself projects nontrivially
to the other. Indeed $[N_{e_1},N_{e_2}]X=X_{23}E_{31}-X_{13}E_{32}$
has torus weight $-3(\varepsilon_1+\varepsilon_2)=3\varepsilon_3$,
which occurs only in the opposite summand. Transposition gives
the other case.
Thus a Lie subalgebra properly containing $\sll_3$ contains
both summands, proving maximality. The absence of a trivial
summand also gives triviality of the Lie centralizer.

\begin{lemma}\label{lem:volume}
Each $H(\R)$-orbit through a point
$n_b(\kappa/c)\Gamma(N)$ is closed. Its volume, for
any fixed Haar normalization, is
$\gg_\eps c^{1-\eps}$ uniformly in $b$ and $\kappa$.
\end{lemma}
\begin{proof}
Since $n_b(\kappa/c)$ is rational and $H$ is semisimple and
defined over $\Q$, the orbit is closed and has finite volume
by arithmeticity. Passing to a cover can only increase the
volume, so we work at level one. The integral stabilizer of $\lat$
has index $\gg_\eps c^{3-\eps}$ in $H(\Z)$.
Indeed $\SL_3(\Z)$ is transitive on the projective
rows modulo $c$ by elementary matrices, and its
row stabilizer produces at least the cubes among
the unit multipliers. The cube index is bounded
by a constant times $3^{\#\{p:p\mid c\}}$.
This uses the distinctness of lattices shown above.

We must compare the integral stabilizer with the
full rational one. At $p^e\Vert c$ write $K'$ for
the stabilizer of $\lat_p$ in $H(\Q_p)$. It is
compact and contains in coordinates $b^t=(1,0,0)$
the determinant-one matrices
\[
      \begin{pmatrix}1&0\\ v&A\end{pmatrix},
       \qquad v\in\Z_p^2,\quad A\in\SL_2(\Z_p).
\]
It also contains the elementary transvections
in the upper right block of level $p^e$.
All these inclusions follow from the row description
of \eqref{eq:packet}. The subgroup of $K'$ with
determinant valuation zero modulo three has index
at most three and fixes a full lattice in $\Q_p^3$.
To obtain one, take the sum of the translates of a fixed
lattice by the compact group of lifts having unit determinant.
The displayed subgroups force the fixed lattice, up to homothety,
to be
$p^j\Z_p\oplus\Z_p^2$ for $0\le j\le e$.
Indeed the elementary lower two-by-two block
operations isolate both lower coordinates, and the
two directions of transvections give the inequalities
for $j$. Its stabilizer intersects $H(\Z_p)$ with
index $O(p^{2j})$ in that stabilizer, by the count
of projective rows. Outside $c$ an element preserving
$L_p$ belongs to $H(\Z_p)$, as is seen on elementary
divisors. The cosets of the integral stabilizer in the rational
stabilizer inject into the product of the corresponding local
coset spaces. Thus the index is $\ll_\eps c^{2+\eps}$.
Dividing the first index by this one proves the lemma, after
adjusting $\eps$.
\end{proof}

By the theorem of Einsiedler, Margulis and Venkatesh
\cite[Theorem~1.3]{EMV}, the probability
measure on each of these closed orbits converges
to Haar probability with error
\begin{equation}\label{eq:emv}
                     O_N(c^{-\delta}\mathcal S(f))
\end{equation}
on compactly supported smooth tests $f$, for a
fixed $\delta>0$ and a fixed weighted Sobolev norm.
Indeed, take the volume parameter in that theorem to be $c^{1/2}$,
using inversion to pass to its quotient convention. The hypotheses
hold by the preceding discussion. By maximality, an intermediate
group has identity component $H$ or $G$. In the former case its
orbit contains the $H$-orbit, whose volume exceeds $c^{1/2}$ for
large $c$ by Lemma~\ref{lem:volume}, even allowing for fixed
normalization factors. Thus the theorem gives Haar probability
on the whole quotient, since $G(\R)$ is connected.

\subsection{The theta integral on the orthogonal quotient}

For a smooth function $f$ supported on a compact
annulus in the cone of nonzero decomposable
isotropic two-vectors, sum
$f(g(X\wedge Y))$ over primitive ordered pairs in
$L$ modulo $\SL_2(\Z)$, with any fixed
$\SL_2(\Z)$-invariant congruence weight on the pair.
This defines a theta function on $G(\R)/\Gamma(N)$
at sufficiently divisible fixed level $N$.
We call the sum over oriented primitive planes the
plane sum. One can instead use compactly supported
tests on ordered independent pairs for the pair sum.

It suffices by the Chinese remainder theorem and surjectivity
of $\SL_2(\Z)\to\SL_2(\Z/N\Z)$ to treat products of local tests.
For the pair sum, Haar probability then integrates the test to
the product of the real and finite residue integrals for $d\mu$.
The local tests include primitivity. To verify the normalization, $G$ is
transitive on rational independent isotropic pairs,
and likewise on local pairs. This follows from
Witt's extension theorem, since we can adjust the
determinant and spinor norm on the complementary
four-space, which contains a hyperbolic plane. For $p>3$
the same assertion holds integrally for primitive pairs. Each
extends to two hyperbolic planes over $\Z_p$, with isometric
unimodular complements by reduction and lifting. A remaining
hyperbolic plane allows both adjustments by unit reflections.
The pointwise stabilizer of the pair is an extension of the spin group of
this four-space by a split unipotent group. Both $G$ and the
stabilizer have Tamagawa number one, by the theorem for simply
connected semisimple groups \cite{Ta} and the formula for
unipotent groups.
Unfolding the rational pair orbit in
$G(\Adele)/G(\Q)$ therefore gives the product of
local invariant differentials. These agree with
$d\mu$ up to an overall rational constant whose
absolute values multiply to one. At the chosen finite level,
strong approximation identifies the adelic probability integral
with the real one. This proves the formula first for nonnegative
tests by unfolding and then for general tests by domination. In particular the
Haar integrals are finite. No transitivity assertion
about integral pairs at two or three is required.

For the plane sum, disintegrate the ordered-pair
measure by the free $\SL_2(\R)$ action. The result
is the corresponding quotient residue measure on
the two-vectors, multiplied by $\zeta(2)$.
Indeed, use a partition of unity to work in a local section of
the space of ordered bases over the two-vectors. In the resulting
$\SL_2(\R)$ coordinate multiply the plane test by the indicator
of a measurable fundamental domain for the right action of
$\SL_2(\Z)$. Each oriented primitive plane then contributes once,
since the finite tests are unchanged by integral changes of basis.
The ordered-pair formula applies to nonnegative Borel tests by
equality of measures. Exhausting the fundamental domain by bounded
pieces and using monotone convergence gives its volume $\zeta(2)$
in the normalization of Section~\ref{s:measures}.

\subsection{Equidistribution after truncation}

For the orbit through $n_b(\kappa/c)$ the finite tests
are those on $F=c\det(sX+tY)$ after the shear of
the original integral pair. These tests have level
bounded independently of $c$. Indeed
\[
  c\det(n_b(\kappa/c)Z)
    =c\det Z+\kappa\, b^t\adj(Z)\big((Z^tb)\times b\big)
\]
has integral polynomial coefficients depending only
on the indicated parameters modulo the test level.
Within an $H(\Z)$-orbit of the lattices the finite
tests are transported by the change of basis, since
conjugation preserves determinants. Thus integrating
over $H(\R)/H(\Z)$ and summing over the finite family
is a sum of closed-orbit probability integrals with
multiplicity equal to the size of each finite orbit.
Indeed, for each finite orbit, combine the translates of
a fundamental domain by representatives for the cosets of
the integral stabilizer.
The resulting integrand on $H$ is unchanged under
the full stabilizer of the lattice, since it tests
only the conjugacy invariant $F$ at finite places.
It is also the restriction of the stated congruence
theta function to the lifted orbit, so passing to
the level cover does not change the probability
average.

Let $A$ denote the inverse shortest length of the
lattice in $V(\R)$, truncated below by one. Cutting
the theta function off at $A\le T$ costs at most
$O(T^M)$ in the Sobolev norm in \eqref{eq:emv} for
a fixed $M$. To see this, convolve the indicator of
$A\le 3T/2$ with a fixed smooth probability density supported
sufficiently near the identity. The resulting cutoff equals one
on $A\le T$ and vanishes for $A>2T$. The height
set is compact by arithmetic reduction, and all
entries of a reduced basis and its inverse are
polynomially bounded in $T$ by the fixed covolume.
In particular the height used in the weighted
Sobolev norm of the cited theorem is polynomially
bounded. Indeed the adjoint lattice is commensurable
with $\wedge^2 L$ under $\so(V)\simeq\wedge^2 V$,
and the same basis bounds apply to exterior squares.
Thus even in the full exterior-square lattice the number of
two-vectors in a fixed compact set is bounded by a polynomial in $T$.
Derivatives of each archimedean summand on its
support are bounded. The same argument works on
the fixed finite cover. This proves the asserted
bound, also uniformly for tests in a bounded smooth
family.

For $C<c\le2C$ take $T=C^\eta$ with $0<\eta M<\delta/2$.
The error in \eqref{eq:emv} is then $O_N(C^{-\delta/2})$
and the discarded Haar integral tends to zero by integrability.
It remains to bound the contribution from $A>C^\eta$ on the
closed orbits, averaged over $C<c\le2C$. We need this absolute bound
only for pairs whose determinant is irreducible with nonsquare
discriminant. This restriction is
automatic when we impose the two auxiliary splitting
conditions of Section~\ref{s:marked}. Without them, the
same estimate bounds the tail of the required sum.

\section{Bounding the contribution from the cusps}\label{s:heights}

\subsection{Reduction to short vectors and short three-planes}

We shall bound the contribution of the cusp to the count of
Section~\ref{s:marked}. We retain only two-planes on which the
determinant is irreducible over $\Q$ and has nonsquare discriminant.
We integrate $h$ over a fixed reduced fundamental domain for
$H(\R)/H(\Z)$ with Haar probability measure and average uniformly
over $\lat\in\LL(c)$, then over the integers $C<c\le2C$.
The sum over $\LL(c)$ is well defined on the quotient since
$H(\Z)$ permutes this family. Since $\#\LL(c)\asymp C^3$, weighting the
last average by $\#\LL(c)$ gives equivalent bounds for nonnegative
summands.

We use Euclidean lengths at infinity and may round thresholds
to powers of two. Write $A\ge B_1\ge E\ge1$ for the reciprocals
of the first three successive minima, truncated below by one, of
$\Ad(h)\lat$. A plane contributing to a test in
a fixed compact annulus has covolume $\asymp1$. It therefore has
a reduced oriented basis of lengths $\asymp J^{-1},\asymp J$
for some $J\ge1$. The shorter vector has nonzero determinant by
irreducibility. Since $c$ times this determinant is integral,
$1/c\ll J^{-3}$, whence $J\ll C^{1/3}$.

We need only a polynomial height truncation. Write a contributing
$h$ in a reduced domain as $k a n$, with $k$ orthogonal, $a$
diagonal with ascending entries up to constant factors and $n$
bounded upper unipotent. Across a diagonal gap of ratio $r$ the
lower left block of each original matrix is $O(J/r)$, since
upper unipotent conjugation acts on this block with bounded
inverse. Its entries have denominators dividing $c$. Thus
$r\ll cJ$, for otherwise both blocks would vanish, giving a
common rational invariant subspace and a reducible pencil.
Hence $h,h^{-1}$ and, since $\lat\subset c^{-1}L$, also $A$
have polynomial size in $C$. Below, bounded height refers
to this fixed truncation.

One short vector suffices to control most of the cusp. When
three independent vectors are very short, we shall also need
to count the three-spaces they span. For the first estimate,
proved in Section~\ref{s:vectors}, put
$c_{\ge3}=\prod_{p^e\Vert c,\ e\ge3}p^e$.

\begin{prop}\label{prop:vectors}
Let $N_R$ count the nonzero isotropic vectors of length
$\le R^{-1}$ in $\Ad(h)\lat$, and set $N_R=0$ outside the
bounded height range. Then
\[
        \mathbf E N_R\ll_\eps C^\eps
               \big(R^{-6}+C^{-1}R^{-2}\big)
                      \qquad(R\ge1).
\]
For vectors of nonzero determinant the first term
alone suffices. Restricting the average by the
indicator of $c_{\ge3}>T$ gives the same bounds
times $T^{-\delta_1}$ for some absolute
$\delta_1>0$.
\end{prop}

For the second estimate, proved in Sections~\ref{s:triality}
and~\ref{s:planes}, let $X,Y,Z$ be an oriented basis of
$\lat\cap U$ for a rational totally isotropic three-space $U$.
For its primitive three-vector $w=X\wedge Y\wedge Z$, put
\begin{align*}
   \theta(w)&=\Tr([X,Y]Z),\\
   A_w&=[X,Y]Z+[Y,Z]X+[Z,X]Y-\theta(w)I,\\
   d(w)&=\det A_w,\qquad
   \Delta(w)=27d(w)-8\theta(w)^3 .
\end{align*}
The quantities $\theta,d,\Delta$ are invariant under simultaneous
conjugation, and $A_w$ transforms by conjugation. We call $w$ and
$U$ regular if $d(w)\Delta(w)\ne0$.

\begin{prop}\label{prop:planes}
At bounded height the expected number of oriented regular
totally isotropic three-spaces $U$ with $\|\Ad(h)w\|\le R^{-1}$
is $\ll_\eps C^\eps R^{-3}$ for $R\ge1$. If a nonregular $U$
satisfying this same bound on $\|\Ad(h)w\|$ contains a rational
two-plane on which the determinant is irreducible with nonsquare
discriminant, then
\[
             R\ll C^{2/3},\qquad c_{\ge3}\gg R.
\]
\end{prop}

\subsection{Elementary lattice bounds}

Each lattice $\Ad(h)\lat$ is isometric to $L$ for $q$.
Its successive minima in the Euclidean metric are comparable,
in increasing order, to
\[
          A^{-1},B_1^{-1},E^{-1},1,1,E,B_1,A.
\]
Indeed the polar form identifies the lattice with a sublattice
of index three in its dual, so the minima in complementary
positions have product $\asymp1$ by transference. Four sufficiently
short independent vectors would span a totally isotropic
four-space by integrality, contradicting the Witt index.

We shall use the same observations on the orthogonal quotients
by primitive totally isotropic sublattices.
Each such sublattice
extends to a sum of integral hyperbolic planes.
The polar pairings with a primitive isotropic vector
generate the unit ideal. Indeed, only three can divide all the
pairings, and we saw in Section~\ref{s:measures} that no primitive
isotropic vector reduces into the polar radical at three.
Given the primitive vector $e$,
choose $f$ with $(e,f)=1$ and replace $f$ by $f-q(f)e$.
This splits off an integral hyperbolic plane. Repeating the
construction gives the asserted extension.
The remaining orthogonal quotients have determinant
of absolute value three and rational Witt index
decreased by the number of split planes.
By compactness of the real isotropic Grassmannian, the induced
polar forms in orthonormal coordinates for the quotient metrics
are uniformly bounded with uniformly bounded inverses.

Suppose now that the first $k$ inverse minima exceed a large
constant times $J$ and the others are $O(J)$. In a reduced
basis the projections of the remaining vectors modulo the
first $k$ have lengths comparable to the remaining minima,
by bounded orthogonality defect. Thus the first minimum of the
projected lattice is $\gg1/J$. Restricting
to the orthogonal complement only raises the
projected minimum. The span of the first $k$
basis vectors is primitive and is totally isotropic
by integrality when the vectors are sufficiently short.

\begin{lemma}\label{lem:qcount}
Let $J\ge1$. In any of the preceding lattices of rank $n=4,6,8$ with
inverse shortest length $a\ll J$, the number of isotropic
vectors of length $O(J)$ is
\[
                     O\big(J^{n-2}\log^2(2J)\big).
\]
\end{lemma}
\begin{proof}
Write $\Lambda_0$ for the lattice and take $a\ge1$ by
truncation. Choose a primitive isotropic vector $e$ of
length $\asymp1/a$. When $a$ is sufficiently large a
shortest vector works by integrality. For bounded $a$
a reduced basis has bounded lengths by the covolume
bound. The integral Gram matrices then range over a
finite set, each admitting a nonzero integral isotropic
vector by the rational Witt index. This gives the
same assertion in that case.

Split off $e$ and an integral isotropic partner $f$
with $(e,f)=1$. Equip the rank $m=n-2$ lattice
\[
             \Lambda'=(\Lambda_0\cap e^\perp)/\Z e
\]
with the quotient metric and identify it algebraically
with the orthogonal complement of $e,f$. Its covolume
is bounded above and below. Its first minimum is
$\gg1/a$, since for shortest $e$ one can reduce a lift
along $e$ to leave a component of length at most
$\|e\|/2$ in that direction. The projected length
of a nonzero class is then at least $\sqrt3\|e\|/2$.
For bounded $a$ use the
same finite choice of basis and primitive vector, with
uniformly bounded basis and inverse. By duality the
last minimum of $\Lambda'$ is $\ll a$.

For $M\ge1$ let $N(M)$ count the zeros of $q$ in
$\Lambda'/M\Lambda'$. We claim
\[
                    N(M)\le \tau(M)M^{m-1},
\]
where $\tau$ is the divisor function. Indeed
$N(p)\le2p^{m-1}$ by the polynomial zero bound,
since the polar form has determinant of absolute
value three and the quadratic polynomial is nonzero
modulo every prime. A primitive solution modulo
$p^k$, $k\ge2$, reduces to a smooth point modulo
$p$. The only possible exception is at three,
where a primitive radical vector cannot be isotropic
modulo nine by the calculation in Section~\ref{s:measures}. This applies
in the quotient as well, since the split hyperbolic
planes are unimodular. Each smooth lifting step
has $p^{m-1}$ choices. The vectors divisible by
$p$ contribute $p^m N(p^{k-2})$, by homogeneity.
Thus
\[
         N(p^k)\le 2p^{k(m-1)}+p^mN(p^{k-2})
                     \le(k+1)p^{k(m-1)}
\]
by induction from $N(1)=1$, since $m\ge2$.
The claim follows by the Chinese remainder theorem.

Write a vector being counted as $x=u e+v f+z$ with
$z\in\Lambda'$. Then
\[
                 |v|=|(x,e)|\ll J/a,\qquad uv=-q(z).
\]
For fixed $v\ne0$ the possible $z$ lie in a translate
of a ball of radius $O(J)$ in the quotient metric.
Indeed fix one such $x$ and project the differences to
$\Lambda'$. We therefore need no bound on $f$. Put $M=|v|$.
There are at most $N(M)$ residue classes for $z$
modulo $M$, and $z$ determines $u$. Each class
contributes $O((J/M)^m)$ points, since the last
minimum of $M\Lambda'$ is $O(Ma)=O(J)$ and its
covolume is $\asymp M^m$. The total for $v\ne0$
is therefore
\[
         \ll J^m\sum_{M\ll J}\frac{\tau(M)}M
                         \ll J^m\log^2(2J).
\]

For $v=0$ the projection $z$ is isotropic of length
$O(J)$ and each $z$ gives $O(aJ)$ choices along $e$.
When $m=2$ the quotient is definite, so only $z=0$
occurs. Otherwise apply the lemma by induction in
rank $m$, since the inverse first minimum there is
$\ll a\ll J$. In both cases the bound follows
from $aJ\ll J^2$.
\end{proof}

\subsection{Planes in a lattice with small first minimum}

We return to the primitive two-planes in the support of our test.
Fix dyadic ranges for $A,B_1,E,J$, and let $k$ be the number of
inverse minima exceeding $KJ$, with $K$ a sufficiently large
absolute constant. Both vectors of the reduced pair are
orthogonal to these $k$ short directions, since their pairings
are integers of absolute value less than one.

If $k=3$, the short directions span a totally
isotropic space $U$. Each vector of the pair lies in $U$,
since adjoining it to $U$ would otherwise contradict the Witt
index. Write $R=AB_1 E$.
The covolume of $U$ is comparable to $1/R$.
In a reduced basis the three coordinates of a bounded
two-vector in the exterior square of this lattice are
$O(AB_1),O(AE),O(B_1E)$, giving $O(R^2)$ possibilities.
For regular $U$ the expected contribution is therefore
$O_\eps(C^\eps/R)$ by Proposition~\ref{prop:planes}. Otherwise the same
proposition forces $R\ll C^{2/3}$ and
$c_{\ge3}\gg R$. Use Proposition~\ref{prop:vectors}
on the shortest vector. The two resulting
contributions are bounded by
\[
 C^\eps R^{-\delta_1}R^2 A^{-6}
    + C^\eps (B_1 E)^2/C
          \ll C^\eps(R^{-\delta_1}+C^{-1/9}),
\]
since $B_1 E\le R^{2/3}$.

If $k\le2$, let $P_k$ be the product of these
first $k$ inverse minima. There are
$O(P_k/J^k)$ choices for the shorter vector.
Indeed each of the remaining basis directions
has length $\gg1/J$. For the longer vector
project to the rank $8-2k$ quotient and use
Lemma~\ref{lem:qcount}. Each projected vector
has $O(P_k J^k)$ lifts of length $O(J)$.
Adding integer multiples of the shorter vector to
the longer gives $\gg J^2$ choices within a fixed
enlargement of the length bounds. We may therefore
divide by $J^2$, obtaining
\[
          \#\{\text{planes in this range}\}
              \ll P_k^2 J^{4-2k}\log^2(2J).
\]
We claim that $P_k J^{2-k}\ll A\min(A,C^{1/3})$.
For $k=0,1$ this follows from $J\ll A$ and $J\ll C^{1/3}$.
For $k=2$ the two short directions span a rational isotropic
plane orthogonal to our pair. The planes meet nontrivially by
the Witt index, so by irreducibility the determinant on the short
plane is a nonzero binary cubic. Among four fixed distinct rational
directions in a reduced basis, one therefore gives a vector of
length $O(1/B_1)$ with nonzero determinant. Thus
$B_1\ll C^{1/3}$, proving the claim.

For large $A$ a shortest vector is isotropic. Applying
Proposition~\ref{prop:vectors} to this vector and absorbing
logarithms into $C^\eps$, we see that the expected contribution is
\[
 \ll_\eps C^\eps A^2\min(A^2,C^{2/3})(A^{-6}+C^{-1}A^{-2})
         \ll_\eps C^\eps(A^{-2}+C^{-1/3}).
\]
Fixed changes in the length bounds shift the dyadic indices
by $O(1)$. Since the height is polynomial in $C$, there are
only $O(\log^4(2C))$ ranges to sum. In the case $k=3$ we have
$R\ge A$. Thus for each fixed $\eta>0$ we obtain a power saving
on $A>C^\eta$ by taking $\eps$ sufficiently small. This proves
the tail estimate required in Section~\ref{s:periods}, subject
to Propositions~\ref{prop:vectors} and~\ref{prop:planes}.

\section{Short vectors in the lattices of matrices}\label{s:vectors}

We now prove Proposition~\ref{prop:vectors}. Identify
$H(\R)$ with $\SL_3(\R)$ and put $\Gamma=\SL_3(\Z)$.
We integrate over a reduced fundamental domain for the right
action of $\Gamma$, with Haar probability measure, retaining
only $h$ for which $h$ and $h^{-1}$ have norms $\le C^K$ for
a fixed $K>0$. We allow the additional
restriction $c_{\ge3}\ge T$ for $T\ge1$ and shall obtain the
estimate for any $0<\delta_1<1/4$.

We first estimate the proportion of lattices containing a
fixed rational matrix. A useful consequence of the defining
congruences is that if the matrix has denominator $d$ and
primitive integral part $A$, then $d\mid A^2$. When $\det A\ne0$,
adjoining $A^2/d$ to $\Z[A]$ lowers the discriminant by a
factor of $d^2$. This will save a factor of $d$ in the
count of integral conjugacy classes.

\subsection{The proportion of lattices containing a given vector}

Write a nonzero rational vector in the form
\[
          Z=(u/d)A,\qquad u,d>0,\quad\gcd(u,d)=1,\quad
             A\in L\ \text{primitive}.
\]
If $Z\in\lat$ and $\|\Ad(h)Z\|\le R^{-1}$, then $d\mid c$,
$c\det Z\in\Z$, and $A$ and $u$ have size $\ll C^{O_K(1)}$
by the height bound. At $p^e\Vert c$ choose coordinates taking
$b^\top$ to $(1,0,0)$. Absorbing units in $\kappa_p$, we may
write \eqref{eq:graph} as
\begin{equation}\label{e:block}
       Z=\begin{pmatrix}a&r\\ v/p^e&D_0\end{pmatrix},
       \qquad v\equiv \kappa_p\mat{0}{-1}{1}{0}r^\top\bmod p^e ,
\end{equation}
with all blocks $a,r,v,D_0$ integral. The change of row
coordinates permutes the graph parameters. In particular
$A\bmod p^{v_p(d)}$ has rank at most one in the sense that
all two-by-two minors vanish. As $q(A)=\Tr A=0$, the adjugate
of $A$ is $A^2$, so
\begin{equation}\label{e:square}
                            d\mid A^2 .
\end{equation}

\begin{lemma}\label{l:prob}
For fixed $Z=(u/d)A$ as above with $q(A)=0$ and fixed $c$,
the proportion of $\lat\in\LL(c)$ containing $Z$ is
\begin{equation}\label{e:P}
   \ll_\eps C^\eps\, d^{-2} u\,
                         P(c),\qquad
           P(c)=\prod_{p^e\Vert c} p^{-\lceil e/2\rceil}.
\end{equation}
\end{lemma}
\begin{proof}
We use the following elementary fact. A polynomial of degree
at most two in two variables with some unit coefficient over
$\Z_p$ vanishes modulo $p^j$ on a subset of measure
$O(p^{-\lceil j/2\rceil})$. If its quadratic part is nonzero
modulo $p$, use a primitive direction with unit quadratic
coefficient (the two coordinate directions and their sum
suffice). If only a linear coefficient is a unit among
nonconstant terms, use that direction. In one variable the
quadratic claim follows by factoring over the algebraic
closure and taking the two root balls of radius $p^{-j/2}$.
The linear case follows by simple lifting. A polynomial with
constant unit reduction never vanishes.

Suppose first that $p^f\Vert d$ with $f>0$.
By \eqref{e:block}, the rows of $A\bmod p^f$ generate the
line of $b^\top$ since $A$ is primitive. Specifying this
line costs a factor $O(p^{-2f})$. For any lift of the line
the congruence fixes $\kappa_p$ modulo $p^f$, since $v$ has
content exactly $p^{e-f}$, and hence
so does $r$. In particular it is necessary that $b^\top A$
be proportional to $b^\top$ modulo $p^e$, since the entries
of the top right block of $A$ are divisible by $p^e$ in
adapted coordinates. Having fixed the row to precision $p^f$,
write the possible lifts as
\[
                       (1,p^f z_1,p^f z_2)
\]
in coordinates with the first row fixed modulo $p^f$.
The first column of $A$ below the top entry is primitive.
The condition on the $(i+1)$st entry of $b^\top A$ after
subtracting $p^f z_i$ times the first contains the term
$-p^{2f}A_{i+1,1}z_i^2$. Choose $i$ with $A_{i+1,1}$ a unit.
The common power of $p$ dividing the coefficients is then
at most $p^{2f}$. Applying the polynomial bound to the lifts
and including the preceding two factors gives a probability
bounded by
\[
     \ll p^{-3f-\lceil(e-2f)_+/2\rceil}
                       \le p^{-2f-\lceil e/2\rceil}.
\]

If $p\nmid d$ put $j=v_p(u)$. The graph requires $b^\top$
to be a left eigenrow of $A$ modulo $p^{(e-j)_+}$.
The reduction of $A$ is nonscalar. Indeed the only possible
exception by trace and primitivity is $p=3$ and
$A=aI+3B$ with $a$ a unit, when
$2q(A)=3a^2-9\Tr(B^2)$ cannot vanish. On every affine chart
of the row, at least one of the two eigenrow equations is
a primitive polynomial of degree at most two. Otherwise
every row in that chart over the algebraic closure would
be an eigenrow. Thus the probability is
$\ll p^{-\lceil(e-j)_+/2\rceil}\le p^{j-\lceil e/2\rceil}$.
Multiplication gives the result by the divisor bound.
\end{proof}

\subsection{Regular matrices with nonzero determinant}

For $N\in\Z\setminus\{0\}$, consider the primitive matrices
$A\in L$ with $q(A)=0$, $\det A=N$ and \eqref{e:square}.
Their characteristic polynomial is $T^3-N$, so they are regular
semisimple. We keep the same truncation on $h$ and allow the
exponents in polynomial bounds in $C$ to depend on $K$.

\begin{prop}\label{p:ss}
Suppose $L_0,|N|\ll C^{O_K(1)}$. Let $N_h(L_0)$ count the
above matrices with $\|\Ad(h)A\|\le L_0$. Then
\begin{equation}\label{e:ss}
             \int N_h(L_0)\,dh\ll_{\eps,K} C^\eps L_0^3/d ,
\end{equation}
where the integral is over the truncated domain.
\end{prop}

\subsubsection{A count of cubic lattices}

Let $E=\Q[z]/(z^3-N)$, and $S$ its maximal order.
If there is a matrix as in Proposition~\ref{p:ss}, we have
$d^2\mid N$ since the first elementary divisor of $A$ is one
and the second is divisible by $d$. Hence
\[
             \mathcal R=\Z+\Z z+\Z z^2/d
\]
is an order, with discriminant $-27N^2/d^2$.
The action of $A$ identifies $\Q^3$ with a free $E$-module
of rank one, with $z$ acting as $A$. The image of $\Z^3$
is a lattice $T$ in $E$, determined up to multiplication by
$E^\times$ and stable under $\mathcal R$ by \eqref{e:square}.
Thus the integral conjugacy classes inject into the classes
of full $\mathcal R$-stable lattices modulo $E^\times$.
Conjugacy by $\GL_3(\Z)$ and by $\Gamma$ agree since $-I$
is central.

\begin{lemma}\label{l:sub}
Let $S_p$ be the maximal order of a cubic \'etale $\Q_p$-algebra
and $\mathcal R_p\subset S_p$ an order of index $p^a$. For each
fractional $S_p$-ideal $I_p$, the number of $\mathcal R_p$-stable
lattices $T_p$ with $S_p T_p=I_p$ is $O((1+a)p^a)$, with
absolute implied constant. For $a=0$ the number is one.
Consequently for the global orders above and fixed fractional
$S$-ideal $I$ the number of $\mathcal R$-stable lattices $T$
with $ST=I$ is $\ll_\eps [S:\mathcal R]^{1+\eps}$.
\end{lemma}
\begin{proof}
Work locally, scale $I_p$ to $S_p$, and write $p^j=[S_p:T_p]$.
Since $p^aS_p\subset\mathcal R_p$ and $S_pT_p=S_p$, we have
$p^a S_p=p^a S_p T_p\subset T_p$,
so $0\le j\le3a$. In each field factor the projection of $T_p$
contains a unit. For $p\ge5$ a proportion at least $1-3/p$ of
$u\in T_p$ are therefore units in $S_p$. For $p=2,3$ require
only that no component lie in $p^2$ times its ring of integers.
This holds with probability at least $1-3/p^2$, since in each
factor some integral coordinate maps $T_p$ onto $\Z_p$.
Thus $p^bu^{-1}\in S_p$ with $b=2$ at $2,3$ and $b=0$ elsewhere.

For such $u$ we have $\mathcal R_p\subset u^{-1}T_p\subset p^{-b}S_p$,
with $[u^{-1}T_p:\mathcal R_p]=p^n$, where
$n=a-j+v_p(\Nm u)$ and $v_p(\Nm u)\le3b$. Since $1$ is
primitive, $p^{-b}S_p/\mathcal R_p$ is a product of two cyclic
groups and a cyclic group of order at most $p^b$. In the first
two factors there are at most $\sum_{r=0}^n p^r\le2p^n$ subgroups
of order $p^n$. Indeed a projection of order $p^r$ on the first
factor determines the kernel in the second by its order, leaving
at most $p^r$ homomorphisms into the quotient by this kernel.
The third factor changes the bound by only a constant. Once
the projection onto the first two factors and the intersection
with the third are fixed, we need only a homomorphism from a
group on at most two generators to a group of bounded order.

Thus for fixed $u$ there are $O(p^{a-j})$ possibilities.
Integrating over $S_p$ with volume one, each lattice contributes
$\gg p^{-j}$, giving $O(p^a)$ lattices for each $j$. Summing gives
$O((1+a)p^a)$, with only $T_p=S_p$ for $a=0$. Multiplication
over $p$ and the divisor bound give the global assertion.
\end{proof}

\subsubsection{Real volume}\label{s:realvolume}

For use here and in Section~\ref{s:planes}, we estimate the
volume of a regular semisimple conjugacy class of traceless
matrices for arbitrary $q_0$.
On the orbit $q(A)=q_0$, $\det A=N$, let $d\omega_{q_0,N}$ be
the absolute residue of $dA/(dq\,d\det)$ on the space of traceless
matrices. Uniformly in $q_0$ and $N$ we have
\begin{equation}\label{e:realvolume}
        \int_{\|A\|\le L_0}d\omega_{q_0,N}(A)\ll L_0^3 .
\end{equation}
Indeed the residue measure is homogeneous of degree $8-2-3=3$,
the parameters being scaled also. Thus it suffices to bound the
volume on a unit annulus and sum a geometric series.

Cover the annulus by finitely many charts on each of which
there are fixed vectors $e,e'$ such that the basis $Ae,e,e'$
has determinant bounded away from zero. This is possible by
compactness since the annulus contains no scalar matrix.
First fix the three coordinates of $Ae$. In the resulting
basis the five free entries of the other columns give the
remaining coordinates. Both Jacobians are bounded since
the basis and its inverse are bounded. The matrix and equations
are now
\[
 \begin{pmatrix} a&1&b\\ d_0&0&f_0\\ g&0&-a\end{pmatrix},
 \qquad d_0=-a^2-bg-q_0,\qquad g(f_0-ab)=N+a^3+a q_0 .
\]
The first equation eliminates $d_0$ with derivative of absolute
value one. For fixed $a,b$ put $P(a)=N+a^3+a q_0$.
When $P(a)\ne0$, eliminating $f_0-ab$ leaves $dg/|g|$ in
absolute value, with $|P(a)|\ll |g|\ll1$. The integral is
$O(1+\log^+(1/|P(a)|))$. Factoring the monic cubic $P$
over $\C$ shows that the integral of this bound over a bounded
interval of $a$ is uniformly bounded. The finitely many fibres
with $P(a)=0$ have measure zero. This proves \eqref{e:realvolume}.

Use logarithmic and angular Haar coordinates on the centralizer
of $A$ in $H(\R)$. The quotient measure on the orbit is a
constant depending only on the real type times
\[
        |\disc(\operatorname{char} A)|^{-1/2}\,d\omega_{q_0,N}.
\]
Indeed, in an eigenbasis the map $X\mapsto[X,A]$ on off-diagonal
entries has absolute determinant the square of the absolute
Vandermonde, while the derivative of $(q,\det)$ on traceless
diagonals contributes one absolute Vandermonde. Passing from
a conjugate pair to real coordinates costs only a fixed factor.
For $q_0=0$ the discriminant is $-27N^2$ and the centralizer
acts on $\R\oplus\C$ by $(e^{2s},e^{-s+i\theta})$ with measure
$ds\,d\theta$. We write $d\omega_N=d\omega_{0,N}$.

\subsubsection{The sum over integral conjugacy classes}

Suppose $N$ is not a rational cube. Then $E$ is a cubic field
of signature $(1,1)$. Let $h_E=|\Cl(E)|$ be its class number.
Normalize $ST$ to one of the $h_E$ ideal class representatives
of $S$. The remaining identifications
come from the unit group $S^\times$. For a fixed $I$, each
orbit of this group on the finite set of lattices of
Lemma~\ref{l:sub} gives a conjugacy class, and the covolume of
the stabilizer in the real centralizer is
\[
         \ll \Reg(E)\,[S^\times:\{u\in S^\times:uT=T\}].
\]
The index is precisely the number of lattices in the orbit.
Passing to determinant one costs at most a bounded factor
since $-1$ preserves every lattice. Thus summing the stabilizer
covolumes amounts to counting the lattices of Lemma~\ref{l:sub}.
Unfolding, then dropping the height restriction, gives
\begin{equation}\label{e:class}
      \ll_\eps \frac{L_0^3}{|N|}\,
              h_E\Reg(E)\,[S:\mathcal R]^{1+\eps}.
\end{equation}

We recall a short proof of
$h_E\Reg(E)\ll_\eps|\disc E|^{1/2+\eps}$ by
Minkowski's theorem. In an ideal $I$ of each class let $s$
vary through a full unit period. In the lattice of covolume
$\frac12\sqrt{|\disc E|}\Nm I$ in $\R\oplus\C$, scaled by
$(e^{2s},e^{-s})$, there is always a nonzero $\alpha\in I$
whose scaled coordinates are bounded by a fixed multiple of
the cube root of that covolume. The integral ideal
$(\alpha)I^{-1}$ has norm $\ll\sqrt{|\disc E|}$, and each
such ideal accounts for a set of $s$ of measure
$O(1+\log|\disc E|)$ modulo the unit period. Indeed, writing
$M$ for the bound on the scaled coordinates, the two inequalities
$e^{2s}|\alpha_{\R}|\le M$ and $e^{-s}|\alpha_{\C}|\le M$
give an interval of length
$\frac12\log(M^3/|\Nm\alpha|)$ when nonempty. Use
$|\Nm\alpha|\ge\Nm I$. Changing the generator translates
the interval by a unit period.
Different classes of $I$ give different ideal classes here.
The number of ideals of norm $n$ is bounded by the ternary
divisor function. Summation proves the estimate.
Finally
\[
       \sqrt{|\disc E|}\,[S:\mathcal R]
                    =\sqrt{27}\,|N|/d ,
\]
so \eqref{e:class} gives \eqref{e:ss}.

If $N$ is a rational cube, $E=\Q\times\Q(\sqrt{-3})$ has
bounded class number and finite unit group. The split length
in the centralizer must now be truncated. Fix an integral
matrix $A_0$ in a given orbit, and take a primitive integral
eigenvector $v$ for its rational eigenvalue. After unfolding
write the conjugating element as $h\gamma$, with $h$ in the
truncated domain and $\gamma\in\Gamma$. The entries of
$\gamma A_0\gamma^{-1}$ have polynomial height since its
$h$-conjugate is in the prescribed ball. Subtracting its rational
eigenvalue, we get a matrix of rank two, so the cross product
of two independent rows bounds the length of its primitive
eigenvector $\gamma v$ by a polynomial. Hence
\[
              C^{-O_K(1)}\ll\|h\gamma v\|\ll C^{O_K(1)} .
\]
Along each centralizer fibre this restricts $s$ to an interval
of length $O_K(1+\log C)$ since the vector is multiplied by
$e^{2s}$. We can now use \eqref{e:class} with this logarithm
in place of the regulator. This completes the proof of
Proposition~\ref{p:ss}.

\subsection{The nilpotent orbits}

\begin{prop}\label{p:nil}
For $\det A=q(A)=0$ with $A$ primitive in $L$ and $d\mid A^2$,
the integral of the count in the same ball and truncated
domain as in Proposition~\ref{p:ss} is
\[
     \ll_{\eps,K} C^\eps
       \begin{cases}
             L_0^3/d & (\operatorname{rank} A=2),\\
             L_0^2 & (\operatorname{rank} A=1).
       \end{cases}
\]
\end{prop}
\begin{proof}
First suppose the rank is two. The flag given by the kernels
of $A$ and $A^2$ is unique and rational. Unfolding this flag
uses transitivity of $\Gamma$ on complete primitive flags.
With the standard flag the matrix is
\[
                   A=\begin{pmatrix}
                      0&a&b\\0&0&j\\0&0&0
                    \end{pmatrix},\qquad aj\ne0 .
\]
We require $d\mid aj$. Moreover $|aj|\ll C^{O_K(1)}$ since
$|aj|$ is the content of $A^2$ in \emph{any} integral basis,
and before unfolding $A$ has polynomial height. Retain this
cutoff and discard the other restrictions on height and
primitivity.

For the right quotient by the integral stabilizer of the flag
write $h=k_0 a_0 n$, where $k_0$ is orthogonal,
$a_0=\diag(t_1,t_2,t_3)$ positive, and $n$ upper unipotent
with entries in the unit cube (up to boundary). Put
$r=t_1/t_2$ and $s=t_2/t_3$. Haar density is a constant
times $r^2s^2\,d^\times r\,d^\times s\,dn\,dk_0$. In an
orthogonally invariant norm the three bounds are
\[
     r|a|,\quad s|j|,\quad rs|b+n_{12}j-n_{23}a|\ll L_0.
\]
Summing over $b$ and integrating over $n_{12}$ gives
$O(L_0/(rs))$ by periodicity, since $j$ is a nonzero integer.
Integrating the remaining density over
$r\ll L_0/|a|$, $s\ll L_0/|j|$ gives $O(L_0^3/|aj|)$.
The sum over $0<|aj|\ll C^{O_K(1)}$ with $d\mid aj$
is $O_{\eps,K}(C^\eps L_0^3/d)$ by the divisor bound.

In rank one unfold the flag $\operatorname{im} A\subset\ker A$
in the same way. For the standard flag, primitivity gives
$A=\pm E_{13}$. Since $n$ centralizes $E_{13}$, the length
bound is $z=t_1/t_3=rs\ll L_0$. Moreover $t_1$ and $t_3^{-1}$
are the lengths of the primitive generator of the image line
and the primitive dual normal to the kernel in the transformed
lattices, taking $t_1t_2t_3=1$. Both are $\gg C^{-K}$ by the
original truncation. Thus at fixed $z$ we have
$C^{-K}\ll t_1\ll zC^K$, an interval of logarithmic length
$O_K(1+\log C)$. The change from $(r,s)$ to $(z,t_1)$ has
constant logarithmic Jacobian, so the integral is
\[
 \ll_K (1+\log C)\int_{0<z\ll L_0} z^2\,d^\times z
        \ll_K L_0^2(1+\log C).
\]
\end{proof}

\subsection{Summation}

\begin{proof}[Proof of Proposition~\ref{prop:vectors}]
Fix $c,d,u$ and put $L_0=d/(uR)$, so that
$\|\Ad(h)Z\|\le R^{-1}$ is equivalent to
$\|\Ad(h)A\|\le L_0$.
There are
$O(cR^{-3})$ choices for a nonzero determinant of $Z$,
since $c\det Z$ is integral and of absolute value
$O(cR^{-3})$. Each choice fixes $N=(d/u)^3\det Z$,
which must be an integer. By Proposition~\ref{p:ss} and
Lemma~\ref{l:prob}, for fixed $c,d,u$ the integral from
nonzero determinants is
\[
  \ll C^\eps P(c)\frac{u}{d^2}
       \cdot cR^{-3}\cdot\frac{d^2}{u^3R^3}
             = C^\eps P(c)cR^{-6}u^{-2},
\]
with $\eps$ adjusted. In rank two the same estimate without
$cR^{-3}$ applies by Proposition~\ref{p:nil}. In rank one
the bound is $O(C^\eps P(c)R^{-2}u^{-1})$. Sum over
$d\mid c$ and $u\ll C^{O_K(1)}$ to obtain
\[
                      \ll C^\eps P(c)(c R^{-6}+R^{-2}).
\]
For $0<\delta_1<1/4$ we have
\[
    \sum_{C<c\le2C} c_{\ge3}^{\delta_1} P(c)
     \le (2C)^\eps\prod_p\left(1+
        \sum_{e\ge1}p^{-\lceil e/2\rceil-e\eps+
                                     e\delta_1\ind_{e\ge3}}\right)
     \ll_{\eps,\delta_1} C^\eps .
\]
Indeed the exponents of decay for $e=1,2$ exceed one,
and for $e\ge3$ we have $\lceil e/2\rceil-e\delta_1>1$,
with linear growth for large $e$. Restriction to $c_{\ge3}\ge T$
and division by $C$ give the stated bound.
\end{proof}

\section{Triality and totally isotropic three-planes}\label{s:triality}

\subsection{The two spinors of a three-plane}

To prove Proposition~\ref{prop:planes} we associate to the
three-vector $w$ two traceless matrices $u,v$, determined up to
reciprocal scaling. The point of this construction is that the
shear on $w$ induces a shear on each of $u,v$. We can then use
the same divisibility arguments as for a single short vector.
We derive the required identities of triality directly.

Let $r$ be a primitive cube root of unity and put
$\delta=r-r^2$. On traceless matrices over $\Q(r)$ use
the Okubo multiplication
\[
       u*v=r u v-r^2v u-\frac{\delta}{3}\Tr(uv)I.
\]
Denote left and right multiplication by $L_u,R_u$.
They are adjoint to one another under the trace
pairing. Direct expansion gives
\[
        L_u R_u=R_u L_u=q(u)\mathrm{Id}.
\]
Indeed the traceless part of $u*(v*u)$ is the negative
of the traceless part of $u^2v+uvu+vu^2-\Tr(uv)u$.
The coefficient of $t$ in the characteristic equation of
$u+tv$ identifies this negative with $q(u)v$. Interchanging
left and right gives the other equality.

Polarizing these identities shows that $L_XR_YL_Z$ alternates
on a totally isotropic space $U$. Its antisymmetrization
on arbitrary triples, with factor $1/6$, therefore defines
a linear map from $\wedge^3 V$ to operators taking
$X\wedge Y\wedge Z$ to $L_XR_YL_Z$ for $X,Y,Z\in U$.
We identify a rank-one
operator $T$ with $u\otimes v$ by
$T(B)=u\Tr(vB)$.

\begin{lemma}\label{lem:spinor}
The operator attached to each nonzero decomposable totally
isotropic three-vector $w$ has rank one. Writing it as
$u\otimes v$ as above, we have
\begin{align}
     q(u)=q(v)&=0,\qquad
          u*R=R*v=0\quad(R\in U),\label{eq:incident}\\
     \Tr(uv)&=\theta,\qquad
     uv=\frac{\theta}3 I-\frac r2 A_w,\qquad
     vu=\frac{\theta}3 I-\frac{r^2}2 A_w,\label{eq:spinprod}\\
     (\det u)(\det v)&=-\Delta/216 .
\end{align}
Here $\theta=\theta(w)$ and $\Delta=\Delta(w)$.
The conjugation $r\leftrightarrow r^2$ exchanges
the tensor factors of a rational $w$. Under the
shear $n_b(t)$ acting on $w$ they transform by
\[
                  u\mapsto n_b(rt)u,\qquad
                  v\mapsto n_b(r^2t)v
\]
for one ordering of the roots. Either ordering gives
the same estimates below.
The linear map from three-vectors to operators
has a linear left inverse over $\Q(r)$.
\end{lemma}

\begin{proof}
Use indices $i=0,1,2$ modulo three and $x_i=r^i$.
Consider the triples
\begin{equation}\label{eq:cycle}
 X=\diag(x_i),\qquad
 Y_{i+1,i+2}=a_i,\qquad Z_{i+2,i+1}=b_i,\qquad
 a_i b_i=\alpha x_i+\beta x_i^2,
\end{equation}
with every unlisted entry zero. These are totally
isotropic since $\sum a_i b_i=0$. Direct multiplication
gives
\[
 \theta=3\delta\beta,\quad A_w=-2\delta\alpha X^2,
 \qquad \Delta=-216\delta^3 \prod a_i b_i ,
\]
\[
        \det(tX+sY+zZ)
          =t^3+s^3\prod a_i+z^3\prod b_i-3\beta tsz .
\]
The triples \eqref{eq:cycle} and their conjugates give a dense
set of three-vectors in the isotropic cone. Indeed, when
$\alpha\prod a_i b_i\ne0$, any stabilizer of $w$ centralizes
$A_w$, which has distinct eigenvalues. Such a stabilizer is
diagonal and must preserve the line of $Y$, so its three
successive diagonal ratios agree.
Conversely the resulting cyclic
group of order three generated by the class of
$A_w$ fixes the three-vector. The two invariants
$\theta,d(w)$ are independent, giving dimension
$8+2=10$, the dimension of the cone. The cone is
irreducible, since over an algebraic closure the
orthogonal group of determinant one is transitive
on the underlying isotropic three-spaces by Witt
extension and determinant adjustment on the
two-dimensional quotient.

For \eqref{eq:cycle} the two factors of the operator are
\[
          u_{i+1,i+2}=a_i/x_i,\qquad
          v_{i+2,i+1}=\delta b_i/x_i ,
\]
with all other entries zero. To verify this, apply
$L_XR_YL_Z$ to a diagonal matrix and to the two kinds
of matrix units $E_{j+2,j+1}$ and $E_{j+1,j+2}$.
Substitution in the multiplication rule gives zero in the
first two cases and
$(\delta b_j/x_j)\sum_i(a_i/x_i)E_{i+1,i+2}$ in the third,
using $x_{i+1}=rx_i$ and $\sum_i a_i b_i=0$.
The formulas of the lemma for the products and the incidence
relations follow by substitution. The vanishing of the
two-by-two minors and these identities extend by density.
Here an identity homogeneous in just one factor, such as
$q(u)=0$, can be tested on all columns of the operator.
Conjugation of $r$ exchanges $L$ and $-R$, so it transposes
the operator by alternation and trace adjointness.

We next prove injectivity, which also shows that the operator
never vanishes on a nonzero three-vector. Put
$C_u=\mat{0}{L_u}{R_u}{0}$ on $V\oplus V$. Then
$C_u C_v+C_v C_u=(u,v)\mathrm{Id}$. For an orthogonal basis
$e_1,\ldots,e_8$ write $C_i=C_{e_i}$ and $C_I=\prod_{i\in I} C_i$
in increasing order. The $C_i$ anticommute in pairs and their
squares are nonzero scalars.

For distinct triples $I,J$, choose $i\in I\triangle J$ and
$j\notin I\triangle J$. Conjugation by $C_iC_j$ preserves each
summand of $V\oplus V$ and negates $C_I C_J$. Thus this product
has trace zero on each summand, whereas $C_I^2$ is a nonzero
scalar. Pairing the upper right blocks of the $C_I$ with the
lower left blocks of the $C_J$ now proves their linear
independence. The former are precisely the images of the basis
three-vectors, so the map has a linear left inverse.

It remains to check the intertwining identities
\[
 L_{n_b(t)X}
      =n_b(rt)L_X n_b(-r^2t),\qquad
 R_{n_b(t)X}
      =n_b(r^2t)R_X n_b(-rt).
\]
By conjugation it suffices to take $b=e_1$.
Write $X,B$ in blocks of sizes $1,2$ with upper right rows
$\xi,\beta$, respectively. Put $J_0=\mat{0}{1}{-1}{0}$.
The only nonzero block of $N_b X$ is then the lower left
column $J_0\xi^t$. In particular $L_X(N_b B)$ has zero
upper right row, so $N_b L_X N_b=0$. For the coefficient
of $t$, substitution gives
$L_{N_b X}=r N_b L_X-r^2 L_X N_b$.
In comparing the lower left blocks use
$DJ_0+J_0D^t=(\Tr D)J_0$ for each lower right block $D$.
For the diagonal blocks use
$J_0\xi^t\beta-J_0\beta^t\xi=(\beta J_0\xi^t)I_2$.
This proves the first identity, and adjointness gives the
second. Multiplying the identities for $L_X,R_Y,L_Z$
cancels the two interior pairs of shears. Since the shears
are orthogonal, the two outer factors act on $u,v$ as asserted.
\end{proof}

\subsection{Exceptional three-vectors}

We first dispose of the nonregular three-spaces in
Proposition~\ref{prop:planes}. Throughout this subsection $w$
is rational and $U$ contains a rational two-plane on which the
determinant is irreducible with nonsquare discriminant.
By density, \eqref{eq:cycle} gives the further identities
\begin{equation}\label{eq:extra}
  q(A_w)=0,\qquad A_w^2\in U,\qquad
       \Ad(A_w)w=w\quad\text{if }d(w)\ne0 .
\end{equation}
The inclusion is the polynomial condition $A_w^2\wedge w=0$.
In the last identity we may clear denominators by multiplying
by $d(w)^3$. For the restriction $G(R)=\det R$ on $U$,
computed in a basis of wedge $w$, put
$H_G=6^{-3}\det(\partial_i\partial_jG)$. Then
\begin{equation}\label{eq:hesstr}
  108H_G(R)=\theta^2 G(R)
             +\Tr(A_w R)\Tr(A_w R^2).
\end{equation}
Indeed on \eqref{eq:cycle} its Hessian equals
$-\beta^2 G/4+\alpha^3 tsz$, giving the identity
directly. All these computations use density over
the algebraic closure.

Suppose first $d(w)\ne0$. In eigen-coordinates
for $A_w$ the order-three action in
\eqref{eq:extra} has eigenspaces the diagonal
traceless matrices and the two cyclic triples.
The fixed space in $U$ is the line of $A_w^2$,
since the diagonal space is nondegenerate of
dimension two. The other two eigencharacters each
occur once since the action on the wedge is trivial.
Thus we may choose a basis as in \eqref{eq:cycle} with wedge $w$.
Since we are in the nonregular case, $\Delta=0$. Hence
at least one of the cyclic lines consists of singular
matrices. Since $w$ is rational the two lines are
exchanged under conjugation of the two nontrivial
characters, so both consist of singular matrices.
The displayed formula for $G$ then has a rational
linear factor, the coordinate of the fixed line.
This precludes an irreducible binary restriction.

It remains to consider $d(w)=0$, so that $A_w$ is nilpotent by
\eqref{eq:extra}. If $A_w=0$ or $\theta=0$, we claim that
$\Tr(A_wR)=0$ for all $R\in U$.
Indeed, if $\theta=0$, the two spinors have determinant zero
since $\Delta=0$ and conjugation exchanges them up to
scalars. Thus they are nilpotent and $uv=r^2vu$ by
\eqref{eq:incident} and \eqref{eq:spinprod}. They are simultaneously
strictly upper triangular, since $\ker u$ is stable under $v$,
giving a common null vector, and we may repeat on the quotient.
If $uv\ne0$, then $uv=u_{12}v_{23}E_{13}$ and the $(3,2)$
entry of $u*R=0$ gives $R_{31}=0$. This proves the assertion
since $A_w$ is a multiple of $uv$.

By \eqref{eq:hesstr} the Hessian is proportional to $G$.
Over the algebraic closure put our separable binary restriction
in the form $s^3+t^3$. Translating $s,t$ by multiples of the
third variable $z$ gives
\[
             G=s^3+t^3+a stz+(bs+ct)z^2+d_1z^3 .
\]
At $z=0$ the unnormalized Hessian is
$-6a^2(s^3+t^3)+72st(bs+ct)$, so $b=c=0$. Now
\[
       \det(\partial_i\partial_jG)
               =-6a^2 G+8(a^3+27d_1)stz .
\]
Thus $d_1=-a^3/27$. Writing $z'=-az/3$ gives
$G=s^3+t^3+{z'}^3-3stz'$. If $a\ne0$, this factors into three
independent linear forms. In the original basis of wedge $w$
the square of their coefficient determinant is
$108H_G/G=\theta^2$, as one sees by taking the Hessian of
a product of three coordinates. Galois therefore permutes
the factors evenly, since their scaling factors have product
one. Every separable rational binary restriction would then
have square discriminant, a contradiction.

Hence $a=0$, and $\theta=0$ by \eqref{eq:hesstr}.
The unique vertex of the resulting singular
cubic is rational, say the line of $Z\in U$.
We have $\Tr(Z^2 R)=\Tr(Z R^2)=0$ for every
$R\in U$. Since $Z$ is nilpotent, $Z^2$ is
isotropic, and orthogonality to $U$ implies
$Z^2\in U$ by the Witt index over $\Q$.
If nonzero, $Z^2$ has rank one and would supply a
second singular point. Hence $Z^2=0$ and
$Z=u_0 v_0^t$ has rank one. For a rational basis
$X,Y$ of the binary restriction,
$\Tr([X,Y]Z)=0$ and the mixed derivative identities
show that $v_0^t$ kills
\[
 u_0,\ Xu_0,\ Yu_0,\ X^2u_0,\ XYu_0,\ YXu_0,\ Y^2u_0 .
\]
If the first three vectors span a plane, it is $\ker v_0^t$
and the remaining four show that $X,Y$ preserve it. If they
span a line, it is already invariant. In either case the
determinant pencil factors over $\Q$, a contradiction.

We are left with $A_w$ nonzero nilpotent and $\theta\ne0$.
Both spinors are invertible. By \eqref{eq:spinprod} we have
$u A_w=r^2 A_w u$ and $v A_w=r A_w v$.
Thus both preserve the line $\operatorname{im} A_w$ if $A_w$
has rank one, and $\operatorname{im} A_w^2$ otherwise.
Each has an eigenvalue over $\Q(r)$, whose cube equals the
determinant by the characteristic equation.
At each prime $p^e\Vert c$
start with the primitive three-vector before
the shear, so its spinors can be taken integral
and primitive in each local component by the fixed
linear embedding and its left inverse, up to
bounded denominator changes at finitely many
fixed primes. To see this last assertion directly,
a primitive rank-one tensor over a discrete
valuation ring decomposes as a product of
primitive vectors by elementary divisors. The
determinants of the two transformed spinors have
denominator exponents at most $e$ by the rank-one
updates. Thus $\Delta=-8\theta^3$ has denominator
dividing a constant times $c^2$. Moreover for
$e=1,2$ both determinants are integral by the
cube property, outside the fixed exceptional
places. At these places the loss for $e=1,2$
is bounded. Hence the denominator of $\theta$
is bounded both by $O(c^{2/3})$ and by
$O(c_{\ge3})$. Since $|\theta|\ll R^{-1}$
and $\theta\ne0$ this proves the exceptional
assertion of Proposition~\ref{prop:planes}.

\section{Counting regular three-planes}\label{s:planes}

\subsection{Rational and integral conjugacy classes}

We now count regular three-spaces. Our first step is to bound
the number of integral orbits for given invariants. The finiteness
of the geometric stabilizer controls the number of rational orbits.
To pass from rational to integral orbits we shall again use
lattices in cubic algebras.

For $d\Delta\ne0$, the two invariants $\theta,d$ determine a
single geometric $H$-orbit. Indeed, the eigenbasis argument
following \eqref{eq:hesstr} puts the triple in the form
\eqref{eq:cycle}. The choice of a cube root of $d$
fixes $\alpha$ and $\theta$ fixes $\beta$, hence
the products $a_i b_i$. The three entries of one
cycle up to common scale can be prescribed by
diagonal conjugation upon taking a cube root. The
three opposite entries are then determined. Changing the
chosen cube root of $d$ only changes the cyclic
labeling and the allowed basis scales. The
stabilizer is the constant cyclic group of order
three generated by the class of $A_w$, which
is rational for rational $w$.

For a fixed integral primitive three-vector $w_0$
write $\theta_0,d_0,\Delta_0$ for its invariants.
If their absolute values are bounded by a fixed
power of $C$, the number of rational orbits meeting
the integral primitive locus with those same
invariants is $O_\eps(C^\eps)$. Indeed write a second rational
point as $h w_0$ over $\overline{\Q}$. Then
$\tau\mapsto h^{-1}\tau(h)$ is a character of
$\Gal(\overline{\Q}/\Q)$ into the constant stabilizer, independent
of the choice of $h$. Equal characters give rationally conjugate
points by taking the quotient of the two conjugating elements.
Such a character is unramified outside the primes
dividing $6d_0\Delta_0$. To check this, at every
other prime the distinct eigenvalues of $A_{w_0}$
split over the unramified integers and have unit
differences. Its projective conjugation decomposes
the saturated integral plane by the three
eigencharacters, since three is a unit. Choose
the basis \eqref{eq:cycle} integrally with its
given wedge, using $A_{w_0}^2$ for the diagonal
line up to a unit. Every cyclic entry is a unit
by the formula for $\Delta_0$. Hence an integral
conjugation between two such points is available
over the maximal unramified extension, taking
only cube roots of units. This proves the inertia assertion.
By Kronecker--Weber these characters are Dirichlet characters
of order dividing three. At each allowed prime there are at
most three choices, since the local unit group modulo cubes has
order at most three, including at $3$. Hence the number is at
most $3^{\#\{p:p\mid 6d_0\Delta_0\}}$, giving the bound.

We next count integral representatives of a rational orbit
locally. At primes dividing $c$ we can impose an additional
condition on the spinors. We say they have a common row factor
modulo $p^g$ if both are outer products modulo $p^g$ with the
same primitive row. For $p$ split in $\Q(r)$ take either
embedding into $\Q_p$. Otherwise
work in the quadratic extension $\Q_p(r)$, using
valuation normalized by $v_p(p)=1$. Write $\chi(w')$ for
the minimum entry valuation of the tensor in $V\otimes V$
of a primitive integral isotropic three-vector $w'$. By
Lemma~\ref{lem:spinor} and its linear left inverse, $\chi(w')$
is bounded and is zero away from finitely many fixed primes.
This valuation is integral even at $3$. Indeed in the nonsplit
case the tensor coefficients $(t_{ij})$ in an integral basis
form a rank-one Hermitian matrix by Lemma~\ref{lem:spinor}.
Thus $t_{ij}\bar t_{ij}=t_{ii}t_{jj}$, so the minimum valuation
occurs on the diagonal, whose entries lie in $\Q_p$.
Removing a scalar of this valuation leaves two primitive
integral factors.

We shall use the lower bound $\chi(w')\ge-v_p(3)$. Indeed,
extend the multiplication formula to arbitrary matrices in the
argument acted upon. For integral traceless multipliers it
preserves $M_3(\OO)+(\delta/3)\OO I$, where $\OO$ is the
local ring of integers, since $\delta^2=-3$. In particular
$T=L_XR_YL_Z$ for an integral basis of wedge $w'$ sends
$I$ to an integral matrix, since $L_Z(I)=\delta Z$.
Applying $T$ to $B-\Tr(B)I/3$ for matrix units $B$ recovers
the tensor entries and proves the bound.

\begin{lemma}\label{lem:classes}
Fix a decomposable totally isotropic three-vector $w_0$ over
$\Q_p$ with $d_0\Delta_0\ne0$ whose orbit contains a primitive
integral representative.
Count the left $H(\Z_p)$-cosets of elements carrying it to
a primitive integral three-vector whose two primitive spinors
have a common row factor modulo $p^g$, for an integer $g\ge0$.
Their number is at most
\begin{equation}\label{eq:classes}
  O\big((1+v_p(d_0\Delta_0))^{O(1)}\big)\,
        p^{\lfloor\min(3v_p\theta_0,v_p\Delta_0)/2\rfloor-g}.
\end{equation}
Take $v_p(0)=+\infty$. At all but fixed exceptional
primes the upper bound is exactly one when
$d_0\Delta_0$ is a unit and $g=0$.
\end{lemma}
\begin{proof}
Group the admissible conjugators $h$ by $m=\chi(hw_0)$.
Write the tensor of $w_0$ as $p^m u\otimes v$ and put
$\theta'=p^{-m}\theta_0$, $\Delta'=p^{-3m}\Delta_0$.
For each such $h$, the transported tensor divided by $p^m$
is primitive. Hence we may make both transported factors
primitive and integral by replacing $u,v$ by $\lambda u,\lambda^{-1}v$.
Since $(\det u)(\det v)=-\Delta'/216$, there are
$O(1+v_p\Delta_0)$ possible valuations of $\lambda$.
Multiplication by units does not affect the conditions.
Fix one such scaling and continue to write $u,v$ for the
resulting factors. In the nonsplit case $v$ is a unit multiple
of $\bar u$, since both are primitive after transport by $h$.

We can find a single matrix $Z=a u+b v$
defined over $\Q_p$, integral in every admissible lattice
for this scaling, and satisfying
\begin{equation}\label{eq:projection}
      v_p(\disc(\operatorname{char} Z))
         \le \min(3v_p\theta_0,v_p\Delta_0)+O(1).
\end{equation}
Indeed, by \eqref{eq:spinprod} and trace cyclicity,
$\Tr(u^2v)=\Tr(uv^2)=0$. Hence $q(Z)=-ab\theta'$ and
$\det Z=a^3\det u+b^3\det v$. The characteristic discriminant is
\[
       4a^3b^3(\theta')^3-27(a^3\det u+b^3\det v)^2 .
\]
If all coefficients have valuation at least $j$, the two pure
coefficients give $v_p(27\det u\det v)=v_p(\Delta'/8)\ge j$.
The mixed coefficient then gives $v_p(4(\theta')^3)\ge j$.
Thus the minimum coefficient valuation satisfies the bound in
\eqref{eq:projection}, with no loss outside the fixed exceptional
primes. In the nonsplit case use $Z=a u+\bar a\bar u$ with
$a=a_1+a_2r$, $a_i\in\Z_p$. This integral change of variables
has determinant a unit times $r-r^2$, so its inverse has bounded
denominators. Interpolation on $\{0,\ldots,6\}^2$ in the two
rational parameters now gives \eqref{eq:projection} in either
case, with bounded loss at only finitely many primes.

A left $H(\Z_p)$-coset of a conjugating element $h$ corresponds
to the homothety class of $T=h^{-1}\Z_p^3$. On this lattice $Z$
is integral, as are the spinors after scalar extension. The common
row property makes $Z$ rank at most one modulo
$p^g$. Hence $\adj Z$ and $q(Z)$ are divisible by
$p^g$, and $Z^2/p^g$ is integral on $T$.
Let $S$ be the maximal order of the separable
cubic algebra generated by $Z$. The order
\[
          R=\Z_p[Z,Z^2/p^g]\subset S
\]
has index $p^j$ with
\[
          j\le \lfloor v_p(\disc(\operatorname{char}Z))/2\rfloor-g,
\]
by the three independent elements $1,Z,Z^2/p^g$.
Here we may assume that an admissible $T$ exists, so the
displayed ring is indeed an order. Since $Z$ is regular
semisimple, the space is free of rank one over the cubic algebra.

We claim that the number of possible fractional ideals $I=ST$
up to homothety is polynomial in $1+v_p(d_0\Delta_0)$.
To see this, the nine matrices $u^i A_{w_0}^j$, $0\le i,j\le2$,
form a basis of the full matrix algebra over the coefficient
field of the spinors. Their determinant is a nonzero constant
times $(\det u)^3 d_0^3$. Indeed in an eigenbasis
for $A_{w_0}$ the matrix $u$ is invertible cyclic,
and the three blocks give three Vandermondes
and the indicated powers of $\det u$.
This determinant calculation is unaffected by
conjugation. In every admissible lattice the
nine elements are integral up to bounded factors.
Consequently, fixing any one such $T_0$, the
endomorphism orders of $T_0,T$ contain the same
full lattice of index of valuation
$O(1+v_p(d_0\Delta_0))$, after the scalar extension.
In a basis giving elementary divisors $p^{a_i}$ for $T$
relative to $T_0$, the $(i,j)$ entry of an endomorphism of
$T$ lies in $p^{a_i-a_j}\Z_p$. Thus the index bound gives
$|a_i-a_j|\ll 1+v_p(d_0\Delta_0)$, also after scalar
extension with our normalized valuation. Scaling $T$ by an
integral power of $p$, we can take
$\min_i a_i=0$. Then $p^{\max_i a_i}ST_0\subset ST\subset ST_0$.
The exponents of the at most three prime ideals of $S$ now
give the polynomial bound. If
the determinant is a unit and all nine elements are integral,
the endomorphism orders
coincide, giving one homothety class.

For fixed $I$, Lemma~\ref{l:sub} gives $O((1+j)p^j)$
possibilities for $T$, including at two and three. Combining this
with the bound for $j$ and the preceding count of ideals and
scalings proves \eqref{eq:classes}.
\end{proof}

\subsection{Local cancellation at the level}

We must relate the primitive three-vector $w$ of the sheared
lattice to the primitive three-vector on the same ray in
$\wedge^3 L$. Write the latter as $w_0=m w$ with $m>0$
rational. At $p^e\Vert c$ put $\ell=v_p m$. Thus
$-2e\le \ell\le2e$, since the image of the shear
increment is a two-space and the same holds for
the inverse shear. Outside the level $\ell=0$.
In all formulas $\Delta=\Delta(w)$ and
$\Delta_0=m^3\Delta$ and $\theta_0=m\theta$.

Put $w_-=(\wedge^3 n_b(-\kappa/c))w$ and write
$\chi_-=\chi(w_-)$, $\chi_+=\chi(w_0)$. Shear the two primitive
factors of $w_-$ as in Lemma~\ref{lem:spinor}, leaving the scalar
of valuation $\chi_-$ outside. Let $-\ell_i$ be the minimum entry
valuation in the $i$th transformed factor. Comparing contents gives
\[
        -e\le \ell_i\le e,\qquad \ell_1+\ell_2=\ell+\chi_- -\chi_+ .
\]
The bounds follow by applying the shear and its inverse.
At inert primes the two exponents agree. Each transformed
determinant has valuation at least $-\ell_i$. For $\ell_i\ge0$
the rank-one increment has entries of valuation at least
$-\ell_i$ and enters the determinant at most linearly. For
$\ell_i<0$ we have the stronger bound $-3\ell_i$. Thus
\[
 v_p\Delta\ge v_p(216)+3\chi_--\ell_1-\ell_2
       =-\ell+v_p(216)+2\chi_-+\chi_+\ge-\ell ,
\]
by the lower bound on the two contents. In particular
\begin{equation}\label{eq:disc-den}
                           -v_p\Delta\le \ell .
\end{equation}

Suppose $\ell>0$. Put $M_0=\max(0,\lfloor\max(\ell_1,\ell_2)\rfloor)$
and $g=\max(0,\lfloor\min(\ell_1,\ell_2)\rfloor)$, rounding only to
specify integral congruence precisions. The two primitive
spinors of $w_0$ have a common row factor
modulo $p^g$. Furthermore, for fixed $w_0$
the fraction of choices of the graph with these
exponents is
\begin{equation}\label{eq:graph-save}
                                 \ll p^{-3M_0}.
\end{equation}
For $M_0=0$ this is immediate. Otherwise the primitive
spinor with the larger denominator is a primitive rank-one
matrix modulo $p^{M_0}$, with row $b^t$. Thus it determines
the projective row to this precision by any unit coordinate.
Fix a lift of each projective row modulo $p^e$. The primitive
spinor $V_0$ is fixed by $w_0$ up to a unit. Undoing the shear shows that
\[
         V_0-\frac{\kappa'}{p^e}N_b V_0
                            \equiv0\bmod p^{M_0}
\]
holds with $\kappa'$ equal to $\kappa$ times a
fixed unit. Here $p^{-e}N_b V_0$ is primitive
integral since $\kappa'$ is a unit and $V_0$
is primitive. Thus $\kappa$ is unique modulo $p^{M_0}$,
and the fraction is at most $p^{-3M_0}/(1-p^{-3})$.
For $\ell\le0$ we will not
need a probability saving. The common row
condition and the probability are invariant
under the local integral action, since changes
of basis permute the graph parameters.

For a fixed rational orbit we can multiply the bounds of
Lemma~\ref{lem:classes}. Indeed, we counted conjugators before
dividing by the stabilizer. Two rational conjugators in the
same left cosets everywhere differ on the left by an element
of $H(\Z)$, so there is no additional stabilizer factor. The
probabilities in \eqref{eq:graph-save} multiply
over finite primes for every such integral class.

\subsection{Archimedean orbital integral}

For the real orbit through a counted regular $w$,
the integral over $H(\R)$ of the indicator
$\|h w\|\le1/R$ is
\begin{equation}\label{eq:arch-orb}
        \ll (\log C)^{O(1)}(R^3|\Delta|)^{-1/2}.
\end{equation}
By the height truncation we may choose a representative of
polynomial height in $C$. Thus $|d|,|\Delta|$ and their
reciprocals are polynomially bounded. Since the tensor is
fixed by conjugation followed by transposition, we can write
it as $\pm u\otimes\bar u$, absorbing the absolute value of
the real scalar into $u$. For $\|h w\|\le1/R$, the linearity
of the tensor map therefore bounds the Euclidean norm of
each conjugated spinor by $O(R^{-1/2})$.
As in \eqref{eq:projection}, a real combination
$Z$ with bounded coefficients has
$|\disc(\operatorname{char} Z)|\gg|\Delta|$
by interpolation and the two pure sixth powers.
The portion of its orbit in a ball of radius
$O(R^{-1/2})$ has residue measure $O(R^{-3/2})$ by
\eqref{e:realvolume}. This is where we use the uniformity in
the value of $q(Z)$.

It remains to bound the measure along the centralizer of $Z$.
There are two noncompact logarithmic parameters in the split
case and one otherwise. Each ranges over a set of diameter
$O(\log C)$. Indeed for two points $h_1,h_2$ in a fibre,
$\Ad(h_2h_1^{-1})$ takes one conjugate of the basis
$u^iA_w^j$ to the other. Both bases have polynomial norm and
determinant bounded below by an inverse polynomial. Hence this
map and its inverse have polynomial norm. Its eigenvalues are
the eigenvalue ratios of the centralizer element $h_1^{-1}h_2$.
The disintegration in Section~\ref{s:realvolume} now gives
\eqref{eq:arch-orb}, since the discriminant factor is
$O(|\Delta|^{-1/2})$.

\subsection{Summing the invariants}

After decomposing into $H(\Z)$-classes the integral
over $H(\R)/H(\Z)$ for each class is bounded above
by the real group integral \eqref{eq:arch-orb},
up to the fixed Haar normalization. For each
$p^e\Vert c$ set $t=-v_p\theta$, $u=-v_p\Delta$,
omitting $t$ if $\theta=0$. For a fixed set of
these values put
\[
             D_1=\prod_{p\mid c}p^t,\qquad
             D_2=\prod_{p\mid c}p^u ,
\]
using $D_1=1$ if $\theta=0$. These positive rational numbers may involve negative
exponents, which record divisibility of the numerator. The nonzero values of
$\theta$ have spacing at least $1/D_1$, and
those of $\Delta$ at least $1/D_2$. Indeed outside
$c$ both invariants are integral. Their absolute
values are $O(1/R),O(1/R^3)$ respectively.

Away from $c$, Lemma~\ref{lem:classes} costs at most
the largest $j$ with $j^2\mid |D_2\Delta|$, apart from
divisor powers absorbed in $C^\eps$. The sum of these
weights for $1\le n=|D_2\Delta|\le N$ is
$O(N\log(2N))$, by summing $\sum_{j^2\mid n}j$.
Thus even with \eqref{eq:arch-orb} the total in $\Delta$ is
$O_\eps(C^\eps D_2/R^3)$ by partial summation
of $n^{-1/2}$ times this weight. The $\theta$
choices contribute $O(D_1/R)$ for $\theta\ne0$,
and one otherwise.

At each $p^e\Vert c$ with $\ell>0$, the exponent of
$p$ arising from these spacing counts,
\eqref{eq:classes} and \eqref{eq:graph-save}
is at most
\begin{align*}
 t+u+\left\lfloor\frac{3\ell-\max(3t,u)}2\right\rfloor
              -3M_0-g
 &\le t+u-\frac{\ell+\max(3t,u)}{2}\\
 &\le \frac{\ell}{3}\le \frac{2e}{3}.
\end{align*}
Here $3M_0+g\ge2\ell$ outside the exceptional primes. At the
exceptional primes the same inequality holds up to a bounded additive loss. The second inequality follows by
maximizing at $t=u/3$ and using
\eqref{eq:disc-den}. When $\theta=0$ drop $t$
from the sum and use $u$ in the maximum, giving
at most zero. When $\ell\le0$ we have $t\le \ell$ by integrality
of $\theta_0$, and $u\le \ell$ by \eqref{eq:disc-den}.
Even without the graph saving the exponent is at most
$t+(3\ell+u)/2\le0$, with the $t$ omitted if $\theta=0$.
Bounded losses at finitely many primes do not affect the estimate.

All choices of exponent data and divisor powers
cost $O_\eps(C^\eps)$. In detail, positive exponents
are bounded by fixed multiples of $e$ and the
product of their ranges is bounded by a divisor
power. For the negative exponents the product of the
corresponding prime powers, taken with absolute exponents,
is polynomially bounded in
$C$, by the rational height bound. Their number
is subpolynomial by inserting a small fixed
negative power of each such product and using
$\prod_{p\mid c}(1-p^{-\eps})^{-1}\ll_\eps C^\eps$.
The same height bound controls the orbit
multiplicities, the polynomial valuation factors
and the finitely many exceptional primes.

Away from the fixed exceptional primes the local exponents
are integers, so we may replace $2e/3$ by $\lfloor 2e/3\rfloor$.
At each exceptional prime the exponent is at most
$\lfloor 2e/3\rfloor+O(1)$, costing a bounded factor in all.
Finally,
\[
       \frac1C\sum_{C<c\le2C}
                  \prod_{p^e\Vert c}p^{\lfloor 2e/3\rfloor}
                        \ll_\eps C^\eps
\]
by absolute convergence of the Dirichlet series to the right
of one. Indeed the terms for $e=1,2,3$ have exponent of decay
greater than one there, and the subsequent terms decrease
geometrically in each residue class modulo three.
Having accounted for $D_1,D_2$ in the local exponents,
we are left with $R^{-3}$ and an extra factor $R^{-1}$
when $\theta\ne0$. Thus the expectation is
$O_\eps(C^\eps/R^3)$, proving Proposition~\ref{prop:planes}.
\hfill$\square$

\section{Unfolding and the main term}\label{s:unfold}

\subsection{From the theta sum to integral orbits}

We prove Theorem~\ref{thm:marked} first with the two auxiliary
splitting conditions of Section~\ref{s:marked}. On the cone of
decomposable isotropic two-vectors put
\[
 D_*=D/c^4,\qquad x_*=x/c^2,\qquad y_*=y/c^3 ,
                 \qquad y_*^2=4x_*^3+D_* .
\]
These are the invariants for $c=1$, smooth off the vertex by
$\SL_2$-invariance. The real cubics of fixed discriminant
$D_*\ne0$ form one $\SL_2(\R)$-orbit. Indeed match their roots
preserving cyclic order and use the central sign to adjust the
scalar. The stabilizer has order $a_\sigma$, three for $D_*>0$
and one for $D_*<0$. By Lemma~\ref{lem:quotient} and the absence
of real $3$-torsion in the Brauer group, the oriented two-vectors
with given $D_*,x_*,y_*$ likewise form one $H(\R)$-orbit with
stabilizer of order $a_\sigma$.

Choose a smooth family of compactly supported
tests $f_t$ on the cone with
\begin{equation}\label{eq:partition}
      \int_{H(\R)} f_t(h\cdot(X\wedge Y))\,dh
                  =W(t^4D_*,t,t^2x_*).
\end{equation}
Here $t=c/B$ ranges over a compact subinterval of the positive
axis. To construct $f_t$, take local sections of the orbit map
over the invariant surface. Such sections are smooth by the
reconstruction in Lemma~\ref{lem:quotient} and that of a
binary cubic from its roots. In each chart choose a nonnegative
smooth function of compact support on $H(\R)$ of integral one
for $dh$. Average it on the right over the stabilizer of the
section point, so that it descends to the orbit. Multiplying
by $W(t^4D_*,t,t^2x_*)$ and using a partition of unity on the
compact invariant support gives \eqref{eq:partition}.
The supports lie in a common compact annulus, and the tests
are nonnegative if $W$ is nonnegative.

Sum the plane tests over the finite families and integrate over
$H(\R)/H(\Z)$ with Haar probability measure. Multiplying by
$3\zeta(2)\zeta(3)$ to restore $dh$ and dividing by two for
orientation gives the desired count. Indeed the integral
stabilizer of an oriented plane is trivial. Its action on a
basis preserves an irreducible binary cubic of nonsquare
discriminant, whose rational stabilizer is trivial. The
centralizer of the ordered pair is trivial as well, by
Lemma~\ref{lem:quotient}. Unfolding over the integral $H$-orbits
therefore gives precisely the group integral \eqref{eq:partition}.

\subsection{The real integral and finite product}

By \eqref{eq:emv} and the tail estimate of
Section~\ref{s:heights}, we may replace the closed-orbit
averages by the Haar plane average of Section~\ref{s:periods}
at total cost $o(B^4)$. Indeed the auxiliary conditions ensure
that every plane counted satisfies the hypotheses of the tail
estimate, and $\sum_{c\asymp B}\#\LL(c)\ll B^4$.
For fixed $c$ and $\lat\in\LL(c)$ the shear preserves the
residue measure. Thus the real integral is independent of the
lattice, and at each finite place the pair integral is over
$\lat_p$ with the prescribed congruence conditions. The sum
over $\LL(c)$ factors into local sums by the Chinese remainder
theorem.

At infinity put $F_*=F/c$. In local group coordinates we have
$dF_*=d\SL_2\,dD_*/2$ in absolute value. To compute the
constant, use $s^3+d't^3$ and differentiate in the three
standard trace-zero directions and in $d'$. The determinant
is $27d'$ up to sign, while the discriminant derivative is
$-54d'$. By invariance the identity holds throughout the
negative-discriminant locus, and hence algebraically in both
signatures. Integrating over the full group requires division
by the order $a_\sigma$ of the stabilizer. The two signs of
$y_*$ contribute equally, canceling the factor $1/2$.
Thus \eqref{eq:torsor-measure}, \eqref{eq:partition} and the
plane integral of Section~\ref{s:periods} give the real factor
\[
 \zeta(2)\sum_{\sigma=\pm}
       \frac1{a_\sigma}
        \int_{\sigma D_*>0}
    W(t^4D_*,t,t^2x_*)
       \frac{dD_*\,dx_*}{\sqrt{4x_*^3+D_*}} .
\]
Write $g(t)$ for this real factor. At the finite places, let
$A(c)$ be the product of the integrands in \eqref{eq:local},
so the product of local sums is $c^3A(c)$ by the product formula.
If $M$ is the product of the prescribed prime power moduli, then
\[
 A(c)=A_M(c)\prod_{\substack{p\mid c\\p\nmid M}}(1-p^{-3}),
\]
where $A_M$ is bounded by $\prod_p J_p$ and periodic modulo $M$.
Indeed at $p\nmid M$ the factor is $J_p$ or $J_p(1-p^{-3})$
according as $p\nmid c$ or $p\mid c$. At $p^i\Vert M$ put
$e=v_p c$. For $e=0$ the lattice is $L_p$. For $0<e<i$
we may use the same lifts of the rows and units modulo $p^e$
for all $c$ in the given class
modulo $p^i$, and apply the integral polynomial formula of
Section~\ref{s:periods}. For $e\ge i$ the parameters reduce
uniformly modulo $p^i$ and $|c|_p^3\#\LL_p(c)=1-p^{-3}$.

We record the error in the summation for use in
Section~\ref{s:effective}. For $C\ge1$ we have
\[
 \sum_{c\ge1} c^3 A(c)g(c/C)
 = C^4\bigg(\prod_p I_p(\Phi_p)\bigg)
       \int_0^\infty t^3g(t)\,dt+O(M C^3\|g\|_{C^1}),
\]
with the implied constant depending only on a fixed compact
interval containing the support of $g$. Indeed, expand the
product over $p\mid c$, $p\nmid M$ as
$\sum_{\ell\mid c,\,\gcd(\ell,M)=1}\mu(\ell)/\ell^3$. For each $\ell$ and each
residue class modulo $M$, the multiples of $\ell$ in the class
form a progression of step $lM$. The error in its Riemann
sum is $O(C^3\|g\|_{C^1})$ by total variation. The errors
are summable with weights $\ell^{-3}$, and the mean of $A_M$
times $\prod_{p\nmid M}(1-p^{-4})$ is precisely
$\prod_p I_p(\Phi_p)$ by the Chinese remainder theorem.

We apply this formula with $C=B$.
Set $d=t^4D_*$ and $u=t^2x_*$. Then
$\mathrm{d}D_*\,\mathrm{d}x_*=t^{-6}\,\mathrm{d}d\,\mathrm{d}u$, and the radical becomes
$t^{-3}\sqrt{4u^3+d t^2}$. The net factor $t^{-3}$
cancels the $t^3$ from the sum over $c$.
Finally, Lemma~\ref{lem:density} gives for the constant
outside the normalized local factors
\[
       \frac{3\zeta(2)\zeta(3)}2\,
             \zeta(2)\,
             \zeta(2)^{-4}\zeta(3)^{-1}
                =\frac{3}{2\zeta(2)^2}.
\]
This proves \eqref{eq:main} under the two auxiliary
splitting conditions.

\subsection{Removing the auxiliary splitting conditions}

We now retain only the two global conditions of irreducibility
and nonsquare discriminant. Suppose $W$ is nonnegative.
For an upper bound, unfold the admissible orbits as above.
In the resulting theta integral drop the global conditions
on the compact part. In the cusp retain both conditions so
the tail estimate still applies.

For a lower bound, require irreducible reduction at some prime
of a finite set and splitting type $(1,2)$ at some prime of a
second, disjoint set. Take both sets of odd primes outside $S$.
Inclusion-exclusion expresses this count in terms of the
counts just evaluated. On the locally fundamental part the
mass in the norm equation is independent of the cubic.
By the proof of Lemma~\ref{lem:density} the relative mass
of separable reductions there is $p/(p+1)$, and among these
the proportions of types $(3)$ and $(1,2)$ are $1/3$ and $1/2$.
Since $I_p(\mathrm{fund})/I_p(1)$ tends to one, the product
measure of the set failing either requirement tends to zero
as the two sets of primes grow. This gives the matching lower
bound, proving the theorem first for nonnegative tests and then
by subtraction for arbitrary tests.

For Corollary~\ref{cor:ctail} use the same upper
bound method, dropping all local tests and the
global restrictions on the compact part only.
The equidistribution error is uniform in $\lat$ and
the tail is bounded by the unrestricted absolute
tail already proved. Each Haar main term before
the $c$-summation is $O_W(c^3)$, so
\[
        \sum_{\substack{c\asymp B\\
                    p^2\mid c\text{ for some }p>R}}
                   O_W(c^3)
             \ll_W B^4\sum_{p>R}p^{-2}
             \ll_W B^4/R .
\]
This proves the corollary.
\hfill$\square$

\section{A uniform upper bound for marked orbits}\label{s:uniform}

To bound the contribution of quadratic lattices having a short
vector, we count marked orbits with small $c$ before sieving.
We retain the conventions of Section~\ref{s:marked}, including
irreducibility and nonsquare discriminant.

\begin{thm}\label{t:uniform}
Fix $R_0>0$. For $0<R\le R_0$ and $B\ge2$ the number of
orbits satisfying
\[
 B^4\le |D|\le2B^4,\qquad
       0<c\le R^3B,\qquad |x|\le R_0^2 B^2
\]
is $O_{R_0}(B^4(R^2+B^{-\eta}))$ for some absolute $\eta>0$.
\end{thm}

We first deduce Theorem~\ref{t:cusp} from this estimate.
Let $M\ne1$ in $\V_D$ and choose a shortest nonzero vector
$w=\alpha^{1/3}z$ in $M$. Then $c(w)\ne0$. Indeed, otherwise
$w^3$ is rational and $(w^3)^2=x(w)^3$, so $w^3=m^3$ for
some $m\in\Z$. But then $(zJ)^3=\alpha z^3\OO=m^3\OO$,
whence $zJ=m\OO$. Thus $(J,\alpha)$ represents the identity.

The vector $w$ is primitive, and we may choose its sign so
that $c(w)>0$. If $\ell(M)\le\rho B$, then
\[
  c(w)\le 2\ell(M)^3/\sqrt{|D|}\le 2\rho^3 B,\qquad
  |x(w)|\le\ell(M)^2\le\rho^2 B^2.
\]
By Proposition~\ref{prop:ident}, each such choice of $M,w$
may be paired with any of the $(h_3(D)-1)/2$ cubic fields of
discriminant $D$. Applying Theorem~\ref{t:uniform} with
$R=2\rho$ and $R_0=2$ gives \eqref{e:cusp}.

By Minkowski's theorem, every lattice $M$ in this range of
discriminants has $\ell(M)\ll B$. Taking $R=R_0$ a sufficiently
large constant therefore gives
\[
             \sum_{B^4\le |D|\le2B^4}(h_3(D)-1)(\nu_\sigma h_3(D)-1)
                        \ll B^4
\]
for fundamental $D$ of either sign. Since
$h_3(D)^2\le 2+2(h_3(D)-1)(\nu_\sigma h_3(D)-1)$, summing over dyadic
intervals proves the second assertion of Theorem~\ref{t:cusp}.

\subsection{The two real parameters}

Group the values of $c$ into dyadic intervals $c\asymp C$,
treating $c=1$ separately. Recall from Section~\ref{s:unfold}
that the invariants $D/c^4,x/c^2,y/c^3$ have degrees $6,2,3$,
respectively, in the two-vector. We shall choose representatives
whose planes have covolume $\asymp T^2$ and on whose unit
circles the determinant is $O(1/S)$.

Fix a sufficiently large constant $K$. For
$|x|\le K B^{4/3}C^{2/3}$ take $T=(B/C)^{1/3}$ and $S=1$.
Otherwise divide $|x|$ into dyadic intervals $|x|\asymp M$
and put
\[
           T=(M/C^2)^{1/4},\qquad S=T^3 C/B .
\]
Thus, up to fixed constants,
\begin{equation}\label{e:TS}
     1\le S\ll T,\qquad
     C^4 T^{12}/S^4=B^4,\qquad T\ge (B/C)^{1/3}.
\end{equation}
In the second range, $y^2=4x^3+Dc^2$ forces $x>0$, and
$S/T=M^{1/2}/B\ll R_0$. Upon dividing both matrices by $T$,
the absolute discriminant of their determinant becomes
comparable to $S^{-4}$, the invariant $x/(c^2T^4)$ lies
in a fixed compact subinterval of $\R_{>0}$, and the third
invariant is bounded.
Constants in length and determinant inequalities below may be enlarged
by fixed factors. In particular we can use $1\le S\le T$
and $T\ge1$ by changing parameters by bounded factors, with
$\asymp$ in place of equality in \eqref{e:TS}.

For large $S$ we construct the representatives near a
pencil on which the determinant vanishes identically. Let
$E_{ij}$ be the matrix unit in position $(i,j)$ and put
\begin{equation}\label{e:nilpencil}
              X_0=E_{12}+E_{23},\qquad
              Y_0=E_{21}-E_{32}.
\end{equation}
Every member of the pencil is nilpotent. The two
invariants $-\Tr(X_0^2Y_0^2)$ and $-\det[X_0,Y_0]$
are $1$ and $2$. Replacing $Y_0$ by $-Y_0$ changes the
second sign. Near such a pencil, on the variety of
independent orthogonal isotropic pairs, the four
coefficients of the determinant and $-\Tr(X^2Y^2)$
have independent differentials. Indeed for fixed $X=X_0$
the gradients in $Y$ of $q(Y),(X,Y)$ and the last three
determinant coefficients are, up to nonzero scalars,
\[
           Y_0,\quad X_0,\quad X_0^2,\quad
            X_0Y_0+Y_0X_0,\quad Y_0^2 .
\]
These five matrices are linearly independent. We may also
vary $\det X$ on $q(X)=0$, since $X_0^2$ is independent of
$X_0$. Simultaneous dilation fixes the four zero coefficients
and varies $-\Tr(X^2Y^2)$. The argument applies in any
basis of the pencil, since the two linear and three quadratic
products above transform by invertible changes of basis.

Scale a fixed real binary cubic of the appropriate sign
to the prescribed normalized discriminant. Its coefficients
are $O(1/S)$. First dilate \eqref{e:nilpencil} to attain
the prescribed second invariant, and choose the sign of
$Y_0$ to give the desired sign of the third. The dilations
range over a compact subinterval of $\R_{>0}$. For all
sufficiently large $S$ the implicit function theorem now
gives the desired determinant coefficients with the second
invariant fixed. Equation~\eqref{eq:mark} determines the
third invariant up to sign. Lemma~\ref{lem:quotient}
identifies the resulting orbits.

For bounded $S$ the normalized invariants lie in a compact
set with discriminant bounded
away from zero. Use the local sections of
Section~\ref{s:unfold}, which apply also at $x=0$ and
$y=0$ on the smooth invariant surface. In either case,
restoring the scale $T$ gives the asserted covolume and
determinant bounds.

Both bounds persist under the action of a fixed small
neighbourhood of the identity in $H(\R)$. For large $S$
we may also require the planes to lie in a sufficiently
small fixed neighbourhood of the orthogonal conjugates of
\eqref{e:nilpencil}. Thus the orbit integral in the unfolding
of Section~\ref{s:unfold} is bounded below by a positive
constant. It suffices to bound $C^4$ times the mean number
of primitive planes satisfying these restrictions in
$\Ad(h)\lat$, with the probability of Section~\ref{s:heights}.

We may truncate the reduced domain of $h$ at polynomial
height in $B$. Indeed, the shorter reduced length $U$ satisfies
$U^3\gg S/C$ by the nonzero integral determinant multiplied
by $c$. The longer length is $O(T^2/U)$. The gap
argument of Section~\ref{s:heights} applies with these lengths.
All the parameters in use are polynomially bounded in $B$.

\subsection{Planes of moderately large covolume}

There are absolute $\delta,\delta'>0$ such that for
$T\le C^\delta$ the above mean number of planes is
\begin{equation}\label{e:moderate}
                  O(T^{10}/S^4+C^{-\delta'}).
\end{equation}
The factor $S^{-4}$ comes from the four coefficients of
the determinant. To see this uniformly, choose on the cone
at scale one a smooth majorant equal to one on the required
part of the compact annulus. For large $S$ use smooth local
bases near the nilpotent pencils and apply fixed smooth
cutoffs to $S$ times each of the four coefficients. The
coefficients have independent differentials there. Indeed,
since they vanish at the limiting pencils, passage to a
local section for the basis leaves the rank calculation
above unchanged. The support thus has volume
$O(S^{-4})$ for the smooth invariant measure. The measure
on the cone scales by $T^{10}$ under dilation of both
basis vectors by $T$, by the three quadratic equations
in sixteen variables and the quotient by $\SL_2$.
The Haar bound follows from Section~\ref{s:periods}
with no finite specifications.

Cut off the theta function at inverse shortest length
$C^\xi$, for a small fixed $\xi>0$. The Sobolev bound of
Section~\ref{s:periods} increases by at most a power of $T$,
since the exterior-square coordinates have size $O(T^2)$
and each derivative of fixed order of the test is bounded
by a power of $T$. Thus \eqref{eq:emv} gives a power saving for
$\xi$ small and then $\delta$ small. The truncated Haar
integral is bounded by the full one by positivity.

On the closed orbits we need only bound the omitted
admissible planes. We detail the changes of scale in the
argument of Section~\ref{s:heights}. For reduced lengths
$\asymp T/J,TJ$, let $k$ count the inverse minima exceeding
a large constant times $TJ$. For $k\le2$ the shorter vector
costs $O(T^{16-k}P_k/J^k)$, allowing $O(T^2)$ in each of
the remaining $8-k$ directions. Lemma~\ref{lem:qcount}
at $TJ$ for the longer vector and $O(P_k(TJ)^k)$ lifts
then give, after division by $J^2$,
$O(T^{22-2k}P_k^2J^{4-2k}\log^2(2TJ))$ planes.
Now $J\ll T\min(A,C^{1/3})$ and, when $k=2$, the same
determinant argument gives $B_1\ll C^{1/3}$. Thus
$P_kJ^{2-k}\ll T^2 A\min(A,C^{1/3})$, and we again apply
Proposition~\ref{prop:vectors} at $1/A$. For $k=3$ each of
the three exterior coordinates costs at most a further factor
$O(T^2)$.
Consequently the total omitted part is
$O_\xi(T^{O(1)} C^{-\delta_\xi})$ for some
$\delta_\xi>0$, which suffices after decreasing $\delta$.
This proves \eqref{e:moderate}.

\subsection{Reduction to a lattice estimate}

For the remaining range, a saving of any fixed power of
$T$ over $T^{12}/S^4$ suffices. We prove the following
estimate in the next two sections.

\begin{prop}\label{p:large}
For $T\ge2$ and $1\le S\le T$, the mean number of
planes with the real restrictions described above and
irreducible determinant of nonsquare discriminant is
\[
                    \ll_\eps B^\eps T^{12-\gamma}/S^4
\]
for an absolute $\gamma>0$.
\end{prop}

To deduce Theorem~\ref{t:uniform}, first suppose that
$T>C^\delta$. Since $B\ll CT^3$, we have $T\gg B^{\delta/(1+3\delta)}$.
By \eqref{e:TS}, multiplying the bound in Proposition~\ref{p:large}
by $C^4$ gives $O_\eps(B^{4+\eps}T^{-\gamma})$, which saves
a power of $B$ for sufficiently small $\eps$. In the remaining
range use \eqref{e:moderate}. Its error also saves a power
since $C\gg B^{1/(1+3\delta)}$. The main term, divided by
$B^4$, is $O(T^{-2})$ and sums to
\[
          \ll\sum_{C\ll R^3B}^{\rm dyadic}(C/B)^{2/3}
            \ll R^2 ,
\]
as the sum of $T^{-2}$ for each $C$ is dominated by
its first term. There are $O(\log^2(2B))$ boxes, so
the power savings absorb all logarithmic losses.
\hfill$\square$

\section{Counting planes of large covolume}\label{s:growing}

We prove Proposition~\ref{p:large} for $C\ge T^{1/100000}$.
We first cover the possible second vectors for a fixed
first vector. The cover suffices when the second vectors
are well separated. When they cluster, their differences
supply short isotropic directions, which we count using
Section~\ref{s:vectors}. The covering and separation
estimates will also be used for smaller $C$.

\subsection{Pairs of reduced lengths and the number of first vectors}

Write $\Lambda_h=\Ad(h)\lat$. The letter $V$ in this
section and the next will denote a length. For each plane use a
reduced basis $X,Y$ of lengths comparable to
\[
                     U=Q/J,\qquad V=QJ,\qquad J\ge1 .
\]
Here $Q=T$. In Section~\ref{s:close} we shall take $Q=cT$
after multiplying the lattice by $c$. In both applications
$T\le Q\le T^{3/2}$ and $1\le S\le T$. We group $J$ into
dyadic intervals. When counting ordered pairs we divide by
$J^2$, since adding multiples of $X$ to $Y$ gives $\gg J^2$
choices within fixed enlarged length bounds, with angle
bounded away from zero and $\pi$. When counting $Y$ modulo
the line of $X$, we count the primitive two-vectors directly.

We absorb logarithms, including the number of dyadic
intervals, in $B^\eps$ for arbitrarily small $\eps>0$.
All bounds are used in the polynomial height range of
Section~\ref{s:uniform}.

For $Q=T$ we record two consequences of Section~\ref{s:vectors}.
\begin{align}
 \mathbf E\#\{X\in\Lambda_h:q(X)=0,\ \|X\|\ll U,\
          0<|\det X|\ll U^3/S\}
       &\ll_\eps B^\eps U^6/S, \label{e:growX}\\
 \mathbf E\#\{0\ne z\in\Lambda_h:q(z)=0,\ \|z\|\ll1/r\}
       &\ll_\eps B^\eps(r^{-6}+C^{-1}r^{-2})
                      \qquad(r\ge1). \label{e:growz}
\end{align}
Here $\mathbf E$ includes the height restriction on $h$.
For \eqref{e:growX} we sum over the $O(cU^3/S)$ possible
nonzero values of $c\det X$ in the proof of
Proposition~\ref{prop:vectors}, keeping the length bound $U$.
The same proposition gives \eqref{e:growz}. In these estimates
and in Proposition~\ref{prop:planes} the height may be a fixed
power of $B$, since $B\ll CT^3\le C^{300001}$ in the present
range. The divisor bounds therefore cost at most $B^\eps$.

\subsection{Covering the second vectors}

Fix $X$. The three remaining determinant coefficients
allow us to cover the possible $Y$ by $O(S^3)$ balls of radius
$O(V/S)$. Indeed, after normalizing $X,Y$ by $U,V$,
respectively, the five functions
\[
 q(Y),\quad (X,Y),\quad
 \Tr(X^2Y),\quad \Tr(XY^2),\quad \det Y
\]
have independent differentials in $Y$ at the limiting
pencils, by the calculation at \eqref{e:nilpencil} and
invariance under conjugation and change of basis. Their
values lie in intervals of length $O(1/S)$. In bounded
coordinate charts we therefore need only subdivide the
remaining three coordinates into intervals of length $1/S$.
For bounded $S$ the cover is immediate.

We use the following elementary observation. In a ball of radius
$D$ in an affine $n$-space, the zeros of a nonconstant quadratic
can be covered by $O_n((D/\rho)^{n-1})$ balls of radius
$\rho\le D$. Partition the regular points according to a largest
absolute coordinate of the gradient and its sign. For two points
of one part the sum of their gradients is perpendicular to their
difference. Projection omitting the chosen coordinate therefore
preserves distances up to a factor depending only on $n$.
The singular points lie in a proper affine subspace.

Put $D_1=V/S\ge1$. Apply this observation on $X^\perp$, and
also on its slices $(v,Y)=a$ for $v$ independent of $X$.
The restrictions of $q$ are nonconstant by the Witt index.
Each initial ball thus requires $O(D_1^6)$ balls of small
fixed diameter, or $O(D_1^5)$ on any one slice.
For $(v,Y)=0$ this gives
\begin{equation}\label{e:closecover}
                   O(V^5/S^2)
\end{equation}
balls in all.

An integral pairing gives a related saving. Let $z$ be
an isotropic lattice vector independent of $X$ with
$(X,z)=0$ and $\|z\|\ll1/r$. The condition $(Y,z)\in\Z$
permits a cover by
\begin{equation}\label{e:slice}
       O\left(\frac{V^6}{S^3}
           \min\left(1,\frac{S}{V}+\frac{S}{r}\right)\right)
\end{equation}
balls of fixed small diameter. Indeed there are $O(1+V/r)$
possible pairings, so we take the smaller of the unrestricted
cover and the $O((1+V/r)V^5/S^2)$ balls for these slices.

\subsection{When the second vectors are separated}

In Section~\ref{s:close} our vectors will be primitive
in a sublattice of $\Ad(h)L$. We therefore state the
lemma in terms of the length of the primitive divisor of
$X$ in the ambient lattice.

\begin{lemma}\label{l:separated}
Put $L_1=T^{1/200}$ and $\eta=T^{-1/4000}$.
Suppose the ambient lattice has fixed covolume, is integral
for $q$, and has polar determinant of absolute value three.
Suppose \eqref{e:growX} holds for the first vectors counted.
When $J<L_1$ suppose also that their primitive divisors
have length $\gg T^{1/2}/J$.
For each $X$ consider any set of $\eta$-separated
second vectors with the above restrictions.
Let $A$ denote the inverse first minimum of the
ambient lattice, truncated below by one. Omit for
the moment the case
\begin{equation}\label{e:omitted}
 J<L_1,\qquad D_1<L_1,\qquad A\ge D_1 L_1,
 \qquad (X,z)=0
\end{equation}
where $z$ is a chosen shortest nonzero vector of
the ambient lattice. Then the expected count of
ordered pairs, divided by $J^2$, is
\[
                \ll_\eps B^\eps T^{-1/400}
                                       Q^{12}/S^4 .
\]
\end{lemma}

\begin{proof}
The initial cover gives
\begin{equation}\label{e:basicsep}
                       O(V^6/(S^3\eta^6))
\end{equation}
choices of $Y$. By \eqref{e:growX}, after division by
$J^2$ the ratio to $Q^{12}/S^4$ is
$O_\eps(B^\eps\eta^{-6}J^{-2})$. This suffices for
$J\ge L_1$. Henceforth suppose $J<L_1$.

\lead{The case $D_1\ge L_1$.}
Subdivide the cover into $O(S^3(D_1/L_1)^6)$
balls of radius $O(L_1)$ using the exact quadratic
and linear equations. In each ball the differences
lie in $X^\perp$. They cannot span this seven-dimensional
space. Indeed, the polar form maps the lattice onto a
sublattice of index three in its dual. Thus the covector
corresponding to the primitive divisor of $X$ has content
dividing three. The primitive normal covector of $X^\perp$
therefore has norm comparable to that of the primitive vector
on the line of $X$. The covolume in $X^\perp$ is
bounded below by a constant times $T^{1/2}/J$,
whereas seven independent differences would give an
upper bound $O(L_1^7)$, impossible for large $T$.

The points therefore lie in an affine space of
dimension at most six. In dimension six use the
quadratic covering argument for \eqref{e:slice}.
In all cases there are $O((L_1/\eta)^5)$ separated
points in the ball. The total for $Y$ is
$O(V^6/(S^3L_1\eta^5))$. This suffices since
$L_1^{-1}\eta^{-5}=T^{-3/800}$.

\lead{The case $D_1<L_1$, $A\ge D_1 L_1$.}
By hypothesis $(X,z)\ne0$. Use the Euclidean
orthogonal decomposition
\[
                   Y/V=Y_0+tX/U,\qquad |t|\ll1 .
\]
The possible $Y_0$ are covered by $O(S^2)$ balls of radius
$O(1/S)$. Indeed, above each $Y_0$ the entire segment
$Y_0+tX/U$ for $0\le t\le1$ satisfies the normalized bounds
up to fixed factors, since a bounded shear preserves them.
Apply the initial covering argument to the real region with
these enlarged bounds. Each segment meets $\gg S$ balls of
this cover, and no ball meets two segments
whose projections are farther apart than its diameter.
Taking a maximal set of projections so separated proves the claim.

For each centre $Y_*$ the integrality of $(Y,z)$
requires
\[
 \operatorname{dist}\big(V(z,Y_*)+t(V/U)(z,X),\,\Z\big)
                                      \ll D_1/A .
\]
Partition the bounded $t$-interval into intervals of
length $1/S$. On each interval meeting the permitted set,
the same bound holds with an enlarged constant, since
$(V/U)|(z,X)|/S\ll D_1/A$. The absolute slope
$(V/U)|(z,X)|$ is at least one by integrality. Summing
over the consecutive integers in range, we obtain total
length $O(D_1/A)$, hence $O(SD_1/A)$ intervals per centre.
The number of balls, and therefore \eqref{e:basicsep},
gains the factor $D_1/A\le1/L_1$.

\lead{The case $D_1<L_1$, $A<D_1L_1$.}
Use the same three free coordinates at the coarser
scale $L_1/V$. They give $O((V/L_1)^3)$ balls of
radius $O(L_1)$. If the differences in each ball
span a space of dimension at most two, we obtain
$O(V^3/(L_1\eta^2))$ choices of $Y$, which suffices.
Otherwise $X$ is perpendicular to three independent
integral vectors of lengths $O(L_1)$. The number
of triples is $O((A L_1)^{24})$ by packing. For
each triple the first vector lies in a space of
dimension five on which $q$ is nonzero by the
Witt index. The same covering by projections as
above and separation by $1/A$ bound the number
of such $X$ by $O((AU)^4)$. In all there are
$O(L_1^{80}U^4)$ exceptional first vectors.
On applying \eqref{e:basicsep} their contribution
as a proportion of $Q^{12}/S^4$ is
\[
                   \ll L_1^{80}\eta^{-6} S/Q^2
                           \ll T^{-1/400}.
\]
These bounds prove the lemma.
\end{proof}

\subsection{Short directions perpendicular to the first vector}

We return to $Q=T$. Assume $C\ge T^{1/100000}$.
Let $W$ be the rational span of the integral vectors
in $X^\perp$ of length at most $\tau$, for a sufficiently
small absolute constant $\tau>0$. By integrality, $W$ is
totally isotropic of dimension $k\le3$. Write
$r\ge s\ge t$ for the inverse successive minima of the
saturated lattice in $W$, retaining only $k$ entries. We
also use $A\ge B_1\ge E$ as in Section~\ref{s:heights}
for the inverse minima of the full lattice and set
$P=A B_1 E$. All comparisons of these quantities
can be made on dyadic intervals.

If $k=0$ or $r\le\eta^{-1}$, the second vectors are
$\eta$-separated. In case \eqref{e:omitted} one
would have $r\ge A\ge L_1$, which is impossible.
Thus Lemma~\ref{l:separated} suffices for these
vectors, since $X$ itself is primitive. We now
suppose $r>\eta^{-1}$. We begin with
$U\ge u_0$, where $u_0>0$ is a small absolute
constant, chosen much smaller than $\tau$.

\lead{The number of first vectors for $k=1,2$.}
Fix a shortest nonzero vector $z$ in $W\cap\Lambda_h$. In the
rank-six lattice $(z^\perp\cap\Lambda_h)/\Z z$, the number of isotropic
projections of possible $X$ is
\[
         \ll_\eps B^\eps U^4(1+s/U)
\]
with $s=0$ for $k=1$. Let $a'$ be the inverse shortest
length in the quotient. For $a'\le K_1U$, with $K_1$ a
sufficiently large fixed constant, Lemma~\ref{lem:qcount}
gives the assertion. Otherwise $a'>K_1U$. By integrality,
the shortest projected vector is isotropic and perpendicular
to the projection of $X$.
It lifts, by reducing along $z$, to a vector of
length at most $\sqrt{(a')^{-2}+\|z\|^2/4}\le\tau$.
Since $z$ is shortest in $W$, this inequality also yields
$\|z\|\ll1/a'$. Thus $k=2$ and $a'\ll s$. In the next
orthogonal quotient the inverse first minimum is $O(U)$.
Indeed a vector of length $\le1/(K_1U)$ there lifts, by
successive reductions along the first projection and $z$, to a
third independent vector of length $O(1/(K_1U))$, perpendicular
to $X$ by integrality. This contradicts $k\le2$ for large $K_1$.
Every projection being counted is perpendicular to
that direction. Applying Lemma~\ref{lem:qcount} in
rank four and using $O(a'U)$ possible lifts gives
the assertion. Here all metric comparison constants
are uniform as in Section~\ref{s:heights}.
Finally there are $O(rU)$ lifts along $z$.
By \eqref{e:growz} the expected number of first
vectors in these ranges is consequently
\begin{equation}\label{e:shortperp}
       \ll_\eps B^\eps
          (r^{-6}+C^{-1}r^{-2})\,r U^5(1+s/U).
\end{equation}

We now count the second vectors. Two in the same ball
of diameter $\tau$ differ by a vector in $W$, perpendicular
to both since the difference is isotropic. For $k=1$ the
multiplicity in a ball is therefore $O(r)$. The basic
cover uses $O(V^6/S^3)$ balls. Applying
\eqref{e:shortperp} and dividing by $J^2$, the
ratio to $T^{12}/S^4$ is bounded, up to $B^\eps$,
by
\begin{equation}\label{e:ratio1}
                   (r^{-4}+C^{-1})\, S/(TJ).
\end{equation}
This saves the required power.

For $k=2$ and $s\ll C^{1/3}$ the multiplicity in
a ball is $O(rs)$. Thus we multiply
\eqref{e:ratio1} by $O(s(1+s/U))$. This gives
$O(r^{-2}+C^{-1/3})$ since $s\le r$ and $U\ge u_0$.

If $s$ exceeds a sufficiently large constant times
$C^{1/3}$, the determinant vanishes on $W$, by
evaluating $c$ times that cubic on its two short
basis vectors and their sums and differences.
In particular $X\notin W$. Also $Y$ cannot be
perpendicular to $W$. Otherwise $W$ and the plane
of $X,Y$ would intersect in a nonzero rational
vector by the Witt index, contradicting
irreducibility. Consequently $s\ll V$ and the
multiplicity in a ball is $O(r)$, since the
differences lie on a line. Apply \eqref{e:slice}
with $z$. As compared with \eqref{e:ratio1} the
extra factor is now
\[
           \ll (1+s/U)\min(1,S/V+S/r).
\]
Since $s\le r$, $s\ll V$ and $UJ=T$, the product
of this factor with $S/(TJ)$ is
$O(S/(TJ)+S^2/T^2)=O(1)$. This completes the
cases $k=1,2$. In particular these estimates save a fixed
power even for $S=T$, since $r>T^{1/4000}$ and
$C\ge T^{1/100000}$.

\subsection{Three short directions}

Suppose $k=3$. Since $X$ is isotropic and perpendicular
to $W$, the Witt index forces $X\in W$. By integrality
every lattice vector of length at most $\tau$ is also
perpendicular to $W$ and hence lies in $W$. Thus
$(r,s,t)=(A,B_1,E)$. Since $\det X\ne0$, we have
\[
                          E\ll C^{1/3}.
\]
Indeed otherwise the determinant vanishes on
$W$ by testing the cubic on a bounded grid in a
short basis. We shall use
\begin{equation}\label{e:heightprob}
 \mathbf P(\lambda_1(\Lambda_h)\asymp A^{-1})
               \ll_\eps B^\eps(A^{-6}+C^{-1}A^{-2}),
\end{equation}
which follows from \eqref{e:growz}.

If $Y\perp W$, the plane lies in $W$. The number
of possible two-vectors is $O(T^6P^2)$, by the coordinate
bounds $O(T^2AB_1),O(T^2AE),O(T^2B_1E)$ in the exterior
square of the lattice in $W$. For $W$ containing such an
admissible plane we have
\begin{equation}\label{e:short3}
              \mathbf E\big[P^2\ind_{W\ {\rm admissible}}\big]
                                    \ll_\eps B^\eps.
\end{equation}
Indeed the full lattice determines $W$ by its three short
directions. In the regular case Proposition~\ref{prop:planes}
bounds the probability by $O_\eps(B^\eps P^{-3})$. In the
nonregular case that proposition gives $P\ll C^{2/3}$.
Multiplying \eqref{e:heightprob} by $P^2$ gives
the result since $P\le A^3$ and
$(B_1 E)^2/C\le P^{4/3}/C\ll1$.
This settles the case $Y\perp W$, even without
the division by $J^2$.

Suppose $Y$ is not perpendicular to $W$. Then
$Z=W\cap Y^\perp$ is a rational plane containing
$X$, and all differences within a ball belong to
$Z$. If $Z$ has two independent vectors of length
$\ll C^{-1/3}$ with a sufficiently small implied
constant then its determinant vanishes, which is
impossible. Thus the multiplicity in a ball is
\[
                \ll A\min(B_1,C^{1/3}) .
\]
There are $O(PU^3)$ first vectors since $U\ge u_0$.
Of the first two short directions of $W$, one is independent
of $X$, so we can apply \eqref{e:slice} with $r=B_1$.
If $B_1$ exceeds a sufficiently
large constant times $V$, the first two short
directions are both perpendicular to $Y$ and
span $Z$, so $B_1\ll C^{1/3}$.

Multiplying $P$ from the first-vector count by the
multiplicity bound and the probability in
\eqref{e:heightprob}, and including the saving from
\eqref{e:slice}, we obtain, up to $O_\eps(B^\eps)$,
\begin{align*}
 \big(1+C^{-1}B_1 E\min(B_1,C^{1/3})\big)
             \min(1,S/V+S/B_1)
                 &\ll 1+C^{-1/3}S .
\end{align*}
For $B_1\ll V$ use $E\ll C^{1/3}$ and for larger
$B_1$ use $B_1\ll C^{1/3}$. It follows that the
ratio of the resulting estimate to $T^{12}/S^4$
is
\[
       \ll_\eps B^\eps\frac{S J}{T^3}(1+C^{-1/3}S)
                \ll_\eps B^\eps(T^{-1}+C^{-1/3}),
\]
using $U\ge u_0$. This finishes the proof for
$U\ge u_0$.

\subsection{A very short first vector}

It remains to treat $U<u_0$. Take $u_0$ so small that
$\|X\|<\tau/10$ and the lifts of length $O(U)$ below
are shorter than $\tau$. Since $X$ is primitive, counting
the images of $Y$ in the rank-six lattice
$(X^\perp\cap\Lambda_h)/\Z X$ counts the planes directly,
up to a bounded factor. Let $a\ge b$ be the first two
inverse minima of this quotient, truncated below by one.
If $a\ll V$,
Lemma~\ref{lem:qcount} bounds the number of
choices by $O_\eps(B^\eps V^4)$. By
\eqref{e:growX} this contributes
\[
              \ll_\eps B^\eps U^6V^4/S
                     = B^\eps U^2 T^8/S ,
\]
which saves a power since $S\le T$.

Suppose $a>K_2 V$ with $K_2$ a sufficiently large
constant. A shortest projected vector lifts to
a vector $Z'$ of length $O(U)$ by reduction along
$X$, since $1/V=U/T^2$. It is isotropic by integrality.
It is also perpendicular to $Y$, since the pairing depends
only on the projections and is $O(V/a)$. If $b>K_2V$,
the two independent lifts together with $X$ span a totally
isotropic three-space perpendicular to the pair. This case
was bounded in \eqref{e:short3}. Otherwise the projection of $Y$
is orthogonal to the shortest projected direction.
The next orthogonal quotient has rank four and
inverse first minimum $O(V)$. Hence by
Lemma~\ref{lem:qcount} and the $O(aV)$ possible
lifts the count for fixed $X$ is
\begin{equation}\label{e:veryshort}
                       \ll_\eps B^\eps a V^3 .
\end{equation}

The plane of $X,Z'$ has covolume comparable to
$U/a$, and the determinant does not vanish on
it. Consequently
\[
             a\ll U A\min(B_1,C^{1/3}).
\]
In fact its first two inverse minima are at most
$A,B_1$ and its second is $O(C^{1/3})$ by the same
determinant argument as above. All vectors of
length $O(U)$, with a fixed sufficiently large
constant, span a totally isotropic space of rank
two or three containing this plane.

In rank two $B_1\ll C^{1/3}$ and there are
$O(U^2 A B_1)$ choices for $X$. Thus
\eqref{e:veryshort} and \eqref{e:heightprob}
give a total
\[
 \ll_\eps B^\eps T^6 A^2 B_1^2(A^{-6}+C^{-1}A^{-2})
                         \ll_\eps B^\eps T^6 .
\]
In rank three denote the short space again by $W$.
If $Y\perp W$ use \eqref{e:short3}. Otherwise
$B_1\ll V$ or $B_1\ll C^{1/3}$ as in the previous
subsection, since $X\in W\cap Y^\perp$.
There are $O(U^3P)$ choices of $X$. Inserting
the bound for $a$ in \eqref{e:veryshort} and
applying \eqref{e:heightprob} gives
\[
   \ll_\eps B^\eps U T^6(1+C^{-1/3}V)
             \ll_\eps B^\eps(T^6+C^{-1/3}T^8).
\]
This proves Proposition~\ref{p:large} when
$C\ge T^{1/100000}$.

\section{A small-level estimate by unfolding nilpotent differences}
\label{s:close}

When $C$ is small we can afford a polynomial loss in the
level $c$. This allows us to work in the ordinary lattice
of integral matrices, where a sufficiently short difference
of two second vectors is nilpotent. We shall unfold the
rational flag associated to this difference.

Retain the real conditions of Section~\ref{s:uniform},
including the neighbourhood of \eqref{e:nilpencil} for large
$S$. Thus $1\le S\le T$, $T\ge2$, the reduced lengths are
$\asymp T/J,TJ$, and the determinant on the unit circle
is $O(1/S)$. Fix $c$ and use probability Haar measure
on $H(\R)/H(\Z)$.

Multiply both matrices by $c$ and enlarge the resulting lattice
to $\Ad(h)L$, retaining the condition that the content of $X$
in this lattice divides $c^2$. Indeed
$c^2\Ad(h)L\subset c\Lambda_h\subset\Ad(h)L$ by the inverse
shear formula. The assertion follows on intersecting with $\Q X$, since
$X$ is primitive in $c\Lambda_h$. Write the new lengths
\[
                   U=cT/J,\qquad V=cTJ .
\]
Since the determinant of the new first vector is a nonzero
integer, $U\gg S^{1/3}$. Write $E_\eps=(2cT)^\eps$,
allowing the exponent to change by a constant factor.
We count ordered bases $X,Y$ with the enlarged length bounds,
the same angular restrictions, and
\[
                         |\det X|\ll U^3/S .
\]
We retain irreducibility, so every nonzero rational
combination of $X,Y$ has nonzero determinant. As before,
we divide by $J^2$ to account for the $\gg J^2$ choices
obtained by adding multiples of $X$ to $Y$.

\subsection{Close neighbours}
Fix $X$ and consider the second vectors $Y$ in a ball of
sufficiently small fixed diameter. Each difference $v$ has
$q(v)=\det v=0$ by integrality, so it is nilpotent and is
perpendicular to $X$ and to both second vectors. All such
differences are collinear. Indeed, two independent differences
from one base point would span a totally isotropic plane
orthogonal to the original plane. The determinant vanishes
identically on the new plane, since its coefficients in the
two short integral vectors are integers of absolute value
less than one. By the Witt index the two planes intersect
in a nonzero rational vector, contradicting irreducibility.

Take $\eta>0$ sufficiently small. If $Y$ has a distinct
neighbour at distance at
most $\eta$, the primitive divisor $v$ of their difference
is a nilpotent perpendicular to $X,Y$. We count all pairs
admitting such a primitive integral $v$ of length
$\asymp\tau\le2\eta$, grouping $\tau$ dyadically. Here
integrality after conjugation means membership in $\Ad(h)L$.

For fixed $v$, the multiplicity in each small ball is
$O(1/\tau)$. Indeed, a difference independent of $v$ would
again give two short perpendicular directions and the same
contradiction. Thus \eqref{e:closecover} reduces the problem
to counting $X$ with weight $1/\tau$ and integrating the
sum over $v$.

\begin{prop}\label{p:close}
The contribution from these close neighbours, after division by
$J^2$, is
\[
 \ll_\eps (2cT)^\eps c^{12}
        \frac{T^{12}}{S^4}\left(T^{-1/3}+\eta\right).
\]
\end{prop}

\begin{proof}
Unfold the sum over $v$ according to its rational flag.
Write
\[
 h=k\diag(1/r,1,s)n,\qquad P=rs .
\]
Here $k$ is orthogonal, $n$ upper unipotent with entries
bounded by one, and Haar measure on the unfolded domain is
a constant times $P^{-2}\,d^\times r\,d^\times s\,dn\,dk$.
There is initially no lower bound on $r,s$. The integral
group acts transitively on rational full flags, and the
stabilizer of the standard flag is the integral upper
unipotent group up to signs. In rank one take the image
and kernel of $v$ as flag, so its representative is
$\pm E_{13}$. In rank two take the kernels of $v,v^2$.
Using $x,y,D$ for matrix entries in this calculation, write before conjugation
\[
 v=\begin{pmatrix}0&\ell&b\\0&0&j\\0&0&0\end{pmatrix},
 \qquad
 X=\begin{pmatrix}A&u&w\\x&D&z_1\\y&z&E\end{pmatrix},
 \qquad E=-A-D .
\]
Thus
\begin{align}
 \ell x+by+jz&=0, \label{e:closeperp}\\
 xu+yw+zz_1&=-Q_0(A,D),\qquad Q_0(A,D)=A^2+AD+D^2 . \label{e:closeq}
\end{align}
In rank one we have $P\asymp1/\tau$ and $y=0$, and the
lower left entry of $Y$ also vanishes. Across each of the
two diagonal gaps at least one adjacent lower entry of $X,Y$
must then be nonzero. Otherwise the pair would preserve a
common rational line or plane. Thus $r,s\ll V$.

In rank two we have $\ell j\ne0$, whence $r,s\gg1/\tau$.
If $P$ exceeded a sufficiently large multiple of $V$,
both lower left entries would vanish. Then $E_{13}$ would
give a second independent short nilpotent perpendicular to
$X,Y,v$, which is impossible as above. We have proved
\[
 r,s\ll V,\qquad
 P\ll V^2\quad(\text{rank one}),\qquad
 P\ll V\quad(\text{rank two}).
\]
All dyadic parameters have logarithmically many ranges, since also
$P\gg1$ and $1/\tau\ll P$. At rank two the last inequality
follows from $r,s\gg 1/\tau$.

For each dyadic choice of $r,s,\tau$, let $\mathcal B$
be the count of $v,X$ integrated over $n$ and weighted by
$P^{-2}\tau^{-1}$. Multiplying by \eqref{e:closecover},
dividing by $J^2$, and comparing with
$c^{12}T^{12}/S^4=U^6V^6/S^4$, we obtain the ratio, up to
a constant,
\begin{equation}\label{e:closeratio}
                      \frac{\mathcal B S^2}{U^6 V J^2}.
\end{equation}

\lead{Rank one.}
We have $y=0$, $|x|\ll U/r$, $|z|\ll U/s$.
For fixed lower entries the two diagonal variables range
over intervals of length $O(U)$. After these are fixed
$u,z_1$ range over intervals of lengths $O(Ur),O(Us)$.
Finally $w$ ranges over an interval of length $O(UP)$.
These assertions follow successively by upper unipotent
conjugation and hold even when $r$ or $s$ is small.
If $xz\ne0$ put
$\xi\asymp r|x|/U$, $\zeta\asymp s|z|/U$ on dyadic
intervals. There are
\[
       O\left(\frac{P \gcd(x,z)}{\max(\xi,\zeta)}\right)
\]
choices for $(u,z_1)$, since the solutions of
\eqref{e:closeq} have step $(z,-x)/\gcd(x,z)$ and $P\gg1$.
The determinant is linear in $w$ with coefficient
$xz$, so the number of $w$ is
\[
       O\left(1+UP\min(1,(S\xi\zeta)^{-1})\right).
\]
Summing common divisors gives
$\sum \gcd(x,z)\ll E_\eps\,\xi\zeta U^2/P$
on these ranges. Thus the number of $X$ is
\[
 \ll E_\eps\,U^4\min(\xi,\zeta)
             \big(1+UP\min(1,(S\xi\zeta)^{-1})\big)
 \ll E_\eps\,U^4(1+UP/\sqrt S).
\]
Thus $\mathcal B\ll E_\eps(U^4/P+U^5/\sqrt S)$.
In \eqref{e:closeratio} this suffices since $S\le T\le V$
and $UJ=cT$.

If $x=0$ then $z\ne0$, since otherwise \eqref{e:closeq}
forces $A=D=0$ and $\det X=0$. Now $A$ is an eigenvalue
of $X$, so $\det X=A^3$ and $0<|A|\ll U/S^{1/3}$.
For each $A$ there are $O(E_\eps U)$ choices of $(D,z)$
on average over $n_{23}$. Indeed
$z\mid Q_0(A,D)\ne0$ and $|D+n_{23}z|\ll U$.
For $|z|\asymp Z_1$ there are $O(U+Z_1)$ integers $D$,
a divisor bound for $z$ at each $D$, and the measure in
$n_{23}$ is $O(\min(1,U/Z_1))$.
The equation fixes $z_1$, leaving
$O((1+Ur)UP)$ choices of $u,w$. Hence
\[
           \mathcal B\ll E_\eps U^3(1+UV)/S^{1/3}.
\]
The case $z=0$ follows on transposing and reversing the
order of the basis.
These bounds in \eqref{e:closeratio} cost at most
$O(E_\eps S^{5/3}/(U^2J^2))\ll E_\eps T^{-1/3}$.

\lead{Rank two and $y\ne0$.}
Now $r,s\gg1/\tau$ and the raw integral entries themselves
satisfy the bounds from the diagonal scaling, up to constants,
since $n$ and its inverse are bounded upper triangular. Thus
\[
 |\ell|\ll r\tau,\quad |j|\ll s\tau,\quad |b|\ll P\tau,\qquad
 |x|\ll U/r,\quad |y|\ll U/P,\quad |z|\ll U/s .
\]
Put $\lambda\asymp P|y|/U$ on a dyadic interval. For fixed
$\ell,j,y,z$ the equation \eqref{e:closeperp} gives
\[
             \#(x,b)\ll 1+\frac{P\tau \gcd(\ell,y)}{|\ell|}.
\]
Indeed $\ell x\equiv-jz\bmod y$ and $|\ell x+jz|\ll P\tau|y|$.
Summing first over $\ell\ne0$ costs
$O(E_\eps P\tau)$ by the divisor bound.
There are $O(s\tau)$ choices of $j$, $O(U/s)$ of $z$
and $O(\lambda U/P)$ of $y$, since $U/P\gg1$.
The total number of lower entries and $v$ is
$O(E_\eps\lambda U^2\tau^2)$.

Choose the diagonal in $O(U^2)$ ways and solve
\eqref{e:closeq} for $w$ over the rationals.
The determinant becomes affine in $z_1$ with coefficient
\[
                     yu+z(D-A)-xz^2/y .
\]
As $u$ varies, these coefficients form an arithmetic
progression of step $|y|$. For the coefficient closest
to zero allow all $O(Us)$ choices of $z_1$. For the others
sum the bound $O(1+U^3/(S|yu+z(D-A)-xz^2/y|))$. We obtain
\[
           \#(u,z_1,w)\ll
          E_\eps\left(U(r+s)+U^2P/(S\lambda)\right),
\]
even without requiring the rational $w$ to be integral.
Including the weights gives
\[
 \mathcal B\ll
       E_\eps\tau\left(\frac{U^5(r+s)}{P^2}
                                   +\frac{U^6}{SP}\right).
\]
Since $r,s\gg1$, $UJ^2=V$ and $S\le V$, the ratio
\eqref{e:closeratio} is $O(E_\eps\tau)$.

\lead{Rank two and $y=0$.}
Since $\ell x+jz=0$ and $\det X\ne0$, we have $xz\ne0$.
Write $g=\gcd(\ell,j)$ and $(x,z)=(j,-\ell)t/g$ with $0<|t|\ll U$.
By \eqref{e:closeq}, $t\mid Q_0(A,D)$. Thus there are
$O(E_\eps U^2)$ triples $(A,D,t)$. Indeed each nonzero
$Q_0(A,D)$ has $O(E_\eps)$ divisors, while $A=D=0$
allows only $O(U)$ choices of $t$.
Writing
\[
                 \delta=\max(|\ell|/(r\tau),|j|/(s\tau)),
\]
the solutions of \eqref{e:closeq} in $(u,z_1)$ number
\[
               O\left(1+\frac{Ug}{\tau\delta}\right)
                      \ll\frac{Ug}{\tau\delta}.
\]
Use the full $O(UP)$ bound for $w$.
By summing common divisors in dyadic rectangles,
\[
         \sum_{\substack{0<|\ell|\ll r\tau\\0<|j|\ll s\tau}}
                           \frac{\gcd(\ell,j)}{\delta}
                     \ll E_\eps P\tau^2 .
\]
There are $O(P\tau)$ choices of $b$. This proves
$\mathcal B\ll E_\eps U^4P\tau$.
The ratio in \eqref{e:closeratio} is
$O(E_\eps\tau S^2P/(U^2J^2V))\ll E_\eps\tau$,
using $P\ll V$. Summing all dyadic ranges proves
Proposition~\ref{p:close}.
\end{proof}

\subsection{Completion of the estimate at small levels}

Assume $C<T^{1/100000}$ and take $T$ sufficiently large
that $Q=cT\le T^{3/2}$. Set $\eta=T^{-1/4000}$ and
$L_1=T^{1/200}$ as in Lemma~\ref{l:separated}.
After Proposition~\ref{p:close} we may exclude pairs
admitting a short perpendicular nilpotent. The remaining
second vectors are $\eta$-separated for fixed $X$.

We verify the hypotheses of Lemma~\ref{l:separated}
in $\Ad(h)L$. Use a reduced domain
$h=k\diag(1/r,1,s)n$ where $r,s\gg1$, $n$ is bounded
and $r,s\ll V$ by the argument of
Section~\ref{s:heights}. To prove \eqref{e:growX}, divide
$X$ by its content $j_0$ in the enlarged lattice. The
resulting primitive matrix has $O(U^3/(S j_0^3))$ possible
nonzero determinants. For each one, Proposition~\ref{p:ss}
with $d=1$ and height parameter $2cT$ bounds the integrated
count by $O(E_\eps U^3/j_0^3)$. Summing over $j_0$
gives \eqref{e:growX}.
By the content condition retained at the start of the section,
the primitive divisor of $X$ has length $\gg U/c^2\gg T^{1/2}/J$.

It remains to treat \eqref{e:omitted}. In the large cusp
we may use $z=\Ad(h)E_{13}$ in place of a shortest vector.
Its Frobenius norm is $1/(rs)$, comparable to the shortest
length since $r,s\gg1$ and $n$ is bounded. If $(X,z)\ne0$,
the shear argument of Lemma~\ref{l:separated} applies
unchanged up to constant factors. If $(X,z)=0$,
write $P=rs$ and use the calculation for $X$
alone in the rank-one case of
Proposition~\ref{p:close}, omitting the factor
$1/\tau$. The condition on the lower left entry
is precisely $y=0$. Including Haar measure,
the count on each dyadic range of $r,s$ is
\[
       \ll E_\eps\left(
       \frac{U^4}{P^2}+\frac{U^5}{P\sqrt S}
            +\frac{U^3(1+U(r+s))}{P S^{1/3}}\right).
\]
For the last term we used the two cases of a
vanishing adjacent lower entry, for which the
bound before Haar measure was
$O(E_\eps U^3P(1+U(r+s))/S^{1/3})$.
Applying \eqref{e:basicsep} and dividing by $J^2$
gives a ratio to $Q^{12}/S^4$ of
$O(E_\eps\eta^{-6}T^{-1/2})$ since
$r+s\ll P$ and $UJ=cT$.

The combined estimate at each level is therefore
\[
              \ll_\eps B^\eps c^{12}T^{12-1/4000}/S^4.
\]
Since $c\ll T^{1/100000}$ and $12/100000<1/4000$,
a fixed power of $T$ is saved. This proves
Proposition~\ref{p:large} and completes the proofs of
Theorems~\ref{t:uniform} and~\ref{t:cusp}.
\hfill$\square$

\section{Sieving for fundamental discriminants}\label{s:sieve}

Corollary~\ref{cor:ctail} bounds the contribution of large
prime squares dividing $c$. We now treat those dividing $D$.
The linear second-moment bound needed in this sieve was
proved in Theorem~\ref{t:cusp}, independently of the analytic
estimates of Pagano~\cite{P}.

We count orbits of $(\Lambda,X,Y)$ under the equivalence of
Section~\ref{s:marked}, with $F$ irreducible and $D$ nonsquare.
We may allow imprimitive $F$ and pairs spanning a nonsaturated
sublattice of $\Lambda$. Recall that $F$ is integral. Moreover,
$cZ_1 Z_2$ is integral for $Z_i\in\Lambda$, since in
\eqref{eq:graph} the denominator parts have pairwise zero
products. In particular $x,y$ are integral.
Write $D=d f^2$ with $d$ a fundamental discriminant and $f>0$.
Put $K=\Q(\sqrt d)$ and $h_3(d)=|\Cl(K)[3]|$. In this section
$C>1$ is a fixed constant in the archimedean bounds
\begin{equation}\label{e:support}
          C^{-1}B^4\le |D|\le CB^4,\qquad
          c\le CB,\qquad 0<|x|\le CB^2 .
\end{equation}

\begin{thm}\label{t:sieve}
Let $B\ge1$ and $H\ge3$. The number of orbits satisfying
\eqref{e:support} and
\[
   f>1,\qquad p\mid f\Longrightarrow p>H,\qquad
                    p>H\Longrightarrow p^2\nmid c
\]
is $O_C(B^4/H)$. The same bound holds if the last condition
is imposed only at $p\mid f$.
\end{thm}

For each $d,f$ we shall obtain a factor $h_3(d)$ from the
cubic orders and another from the quadratic marks. The
remaining factors must be summable against $f^{-2}$, since
Theorem~\ref{t:cusp} gives
\begin{equation}\label{e:pg}
                 \sum_{|d|\le T}h_3(d)^2\ll T,
\end{equation}
for fundamental $d$ of either sign.

\subsection{Counting the local lattices}

Put
\[
        \beta=(y+c f\sqrt d)/2,\qquad \Nm\beta=x^3 .
\]
Equation~\eqref{eq:mark} gives the norm identity and shows
that $\beta$ is integral. Changing the sign of $y$ replaces
$\beta$ by $-\bar\beta$, which has the same properties
used below.

Fix a rational representative of the pair. Local conjugations
modulo $\PGL_3(\Z_p)$ correspond to homothety classes of lattices
$T\subset\Q_p^3$ in which the pair has the required coordinates.
For $t=v_p(c)>0$ we must also count the graphs \eqref{e:block}
in each lattice. The product of these local counts bounds the
global count. Indeed, if two global lattices are everywhere
locally homothetic, a rational scalar with the prescribed
valuations carries one to the other. The Chinese remainder
theorem recovers the projective rows and unit parameters.
Lemma~\ref{lem:quotient} gives uniqueness of the rational
orbit.

For $p\nmid f$, Proposition~\ref{prop:local} gives at most
one local possibility. At every such prime $(\beta)$ is
the cube of a primitive integral ideal of $\OO_K\otimes\Z_p$.

\subsection{The local estimate at the conductor}

Fix $p\mid f$ and put $e=v_p(f)$, $k=v_p(\operatorname{cont} F)$,
and $t=v_p(c)$. Thus $p>3$, $t\le1$, and $2k\le e$ since
$4k\le v_p(D)\le 2e+1$. Define
\begin{equation}\label{e:lambda}
                 \lambda(k)=\lceil 4k/3\rceil .
\end{equation}

\begin{prop}\label{p:bad}
For fixed invariants of Lemma~\ref{lem:quotient} and $c$, the number of
local lattices up to homothety, including the graph data, is
\[
                       \ll (1+e)^4p^{\lambda(k)} .
\]
The implied constant is absolute.
\end{prop}

\begin{proof}
Since $p>3$, a change of variables in $\SL_2(\Z_p)$
makes $v_p(F(1,0))=k$. A further shear kills the $s^2w$
coefficient, since $3$ is a unit and every coefficient of
$F$ is divisible by $p^k$. Write
\[
          \det(sX+wY)=m s^3+A s w^2+E w^3,\qquad v_p(m)=k-t .
\]

If $k=0,t=1$, then $X^{-1}=X^2/m$ is integral on every lattice
under consideration by \eqref{e:block}. It satisfies the
Eisenstein equation $z^3-1/m=0$. Thus every lattice is a
fractional ideal of the maximal ring of this totally ramified
cubic extension, giving at most three possibilities up to
homothety. As $X$ cannot be integral, its denominator determines
the projective row, and then the unit in \eqref{e:block} is
unique. This proves the assertion in this case.

In all other cases $\ell=k-t\ge0$. Put $\mathcal E=\Q_p[X]$
and let $S$ be its maximal order. The characteristic polynomial
$z^3-m$ has distinct roots, so we may identify the rational
three-space with the regular $\mathcal E$-module.
Let $\epsilon_\ell=0$ if $3\mid \ell$ and $1$ otherwise.
We have
\[
                   [S:\Z_p[X]]=p^{\ell-\epsilon_\ell}.
\]
Indeed the discriminant of the power order has valuation $2\ell$.
For $3\mid \ell$, scaling by $p^{-\ell/3}$ gives a unit with separable
polynomial modulo $p$. Otherwise the cubic extension is totally
and tamely ramified, of discriminant exponent two.

If both matrices are integral on a lattice $T$, take $R=\Z_p[X]$.
Otherwise $t=1$ and \eqref{e:block} shows that $T$ is stable
under
\[
                R=\Z_p+p\Z_p X+p\Z_p X^2 .
\]
This is an order since $m\in\Z_p$. In either case write
$[S:R]=p^a$. Thus $a=\ell-\epsilon_\ell$ in the first case and
$a=\ell-\epsilon_\ell+2$ in the second. Put $I=ST$. Since
$p^a S\subset R$ and $pYT\subset T$, we have
\begin{equation}\label{e:contain}
                p^a I\subset T\subset I,\qquad
                p^{a+1}Y I\subset I .
\end{equation}

\lead{The maximal lattice.}
We claim that up to homothety there are $O((1+e)^2)$
possibilities for the fractional $S$-ideal $I$. In the
totally ramified case there are at most three. Otherwise
pass to an unramified splitting ring $\OO$ and take the
idempotent basis of $S\otimes\OO$. In this basis the
extension of $I$ is the sum of the coordinate ideals
$p^{u_i}\OO$, $1\le i\le3$. The exponents determine $I$
by faithful flatness, and homothety translates them by a
common integer. Let $Y_{ij}$ be the entries of $Y$ in this
basis. By \eqref{e:contain}, with $v_p(0)=+\infty$,
\begin{equation}\label{e:edges}
                v_p(Y_{ij})+u_j-u_i\ge -a-1 .
\end{equation}
Summing these inequalities around cycles will restrict
two independent differences of the $u_i$ to short intervals.

In this eigenbasis $Y$ has zero diagonal, since
$\Tr Y=\Tr XY=\Tr X^2Y=0$. Put $U=Y_{12}Y_{23}Y_{31}$,
$V'=Y_{13}Y_{32}Y_{21}$ and $T_i=Y_{jk}Y_{kj}$, with
$(i,j,k)$ cyclic. Thus $U+V'=E$, $\sum T_i=0$ and
$A=-\sum\rho_i T_i$ where $\rho_i$ are the eigenvalues of
$X$. If $v_p(E)\le 2e+2$, one of $U,V'$ has valuation at most $2e+2$.
The three left sides of \eqref{e:edges} on that cycle
therefore sum to at most $2e+2$ and each is bounded below
by $-a-1$. This restricts two independent differences
$u_j-u_i$ to intervals of length $O(1+e)$.
If $v_p(E)>2e+2$, then
\[
 (D/c^4)=-4m A^3-27m^2 E^2,\qquad
                     v_p(D/c^4)\le 2e+1
\]
implies $v_p(A)\le2e+1$. Since $A=-\sum\rho_i T_i$ and
$v_p(\rho_i)\ge0$, some $T_i$ has valuation at most $2e+1$.
There are at least two such products since $\sum T_i=0$.
On each of these two edges the opposite left sides of
\eqref{e:edges} sum to at most $2e+1$, again giving
$O((1+e)^2)$ choices modulo common translation. In particular
the bound is uniform in $x$ and $y$.

For each such $I$, the local assertion of Lemma~\ref{l:sub}
gives $O((1+a)p^a)$ possibilities for the $R$-stable lattice
$T$ with $ST=I$.

\lead{The graph parameters.}
If $t=0$ there are no further choices and $a\le k$.
If $t=1$ and one matrix is nonintegral, its denominator
modulo $p$ recovers the row $b$, and the nonzero column
$v$ in \eqref{e:block} then recovers the unit. Here $a\le k+1$.
If both matrices are integral, the row $b$ must be a common
left eigenline modulo $p$, and we allow all $p-1$ units.
For $k=1$, the characteristic polynomial of $X$ is separable
modulo $p$, giving at most three eigenlines. For $k=2,3$,
$X$ is nonzero nilpotent modulo $p$, since the determinant
has valuation one or two. Thus there are at most $p+1$
eigenlines. For $k\ge4$ use all $p^2+p+1$ lines.
Here $a\le k-1$. Including the graph choices, the exponent is
at most $k+1$ for $1\le k\le3$ and $k+2$ for $k\ge4$.
Both bounds are at most $\lceil4k/3\rceil$ in their respective
ranges, as required.
\end{proof}

\subsection{Counting cubic forms and quadratic marks}

\subsubsection{The cubic orders}

Fix the content exponents $k_p$ at $p\mid f$ and put
$g=\prod_{p\mid f}p^{k_p}$. By the Delone--Faddeev
correspondence, $F/g$ determines a cubic order of discriminant
$d(f/g^2)^2$ in a non-Galois cubic field. There are at most
two $\SL_2(\Z)$-orbits per order. Ordinary substitution
and the determinant twist give the same $\GL_2(\Z)$-orbits
since the degree is odd. For the field discriminant $d n^2$
we have $n\mid f/g^2$. The number of possible fields for
this $n$ is
\begin{equation}\label{e:field}
                          \ll 9^{\omega(n)}h_3(d).
\end{equation}
Indeed their normal closures are cyclic cubic extensions
of $K$ of conductor $n\OO_K$, by the conductor-discriminant
formula (see also \cite[p.~5 of the preprint]{CT}).
The ray class sequence bounds the number of cubic characters
by $h_3(d)$ times the number of cubic characters on the residue
units. Each $p\mid n$ is $>3$ and contributes at most nine
characters. The infinite places give no additional factor.

We next count suborders of index $p^j$ in a maximal cubic
order $S_0$ over $\Z_p$, for $p>3$. The image of a suborder
in $S_0/\Z_p$ has elementary divisors $p^a,p^{a+b}$ with
$2a+b=j$. For $b>0$ it is $p^a$ times the inverse image
of a line modulo $p^b$ generated by a primitive vector $w$.
Closure under multiplication is equivalent to
\[
              p^{\max(0,b-a)}\mid \det(1,w,w^2)
\]
in any fixed basis of $S_0$, where $w$ is lifted to $S_0$.
The determinant is the binary cubic of $S_0$ up to a unit.
By the maximality criterion \cite[Theorem~14]{BST} it is
primitive and no multiple projective root modulo $p$ lifts
modulo $p^2$. Indeed moving such a lift to $(1:0)$ would make
the first two coefficients divisible by $p^2$ and $p$,
respectively. Thus by Hensel's lemma there are at most three
projective roots modulo $p^m$ for every $m\ge1$. For $b>a$
each root modulo $p^{b-a}$ gives $p^a$ lines modulo $p^b$.
For $b\le a$ all $O(p^b)$ choices are allowed. This gives
$O(p^{\min(a,b)})$ choices, including $b=0$.
Since $\min(a,b)\le\lfloor j/3\rfloor$, summing over $a,b$
and the possible field indices gives
\begin{equation}\label{e:forms}
 \#\{F\bmod\SL_2(\Z)\}
 \ll h_3(d)\prod_{p^e\Vert f} C_1(1+e)^2
                         p^{\lfloor(e-2k_p)/3\rfloor}
\end{equation}
for an absolute $C_1$. The local suborders determine the
global one by intersection.

\subsubsection{The quadratic marks}

\begin{prop}\label{p:marks}
Fix $d,f$ with $p>3$ for every $p\mid f$. Among triples
$(x,y,c)$ satisfying \eqref{e:support}, \eqref{eq:mark}, and
$v_p(c)\le1$ for $p\mid f$, the number satisfying the ideal
condition of Proposition~\ref{prop:local} away from $f$ is
\begin{equation}\label{e:marks}
          \ll_C h_3(d)\prod_{p^e\Vert f}
                        C_2(1+e)p^{\lfloor e/3\rfloor}.
\end{equation}
\end{prop}
\begin{proof}
We first extract from $(\beta)$ an ideal $\mathfrak a$
supported above $f$ such that
\begin{equation}\label{e:ideal}
      (\beta)=\mathfrak a\,\mathfrak j^3,\qquad
      \mathfrak j\text{ integral primitive},\qquad
      \Nm\mathfrak a=a^3 .
\end{equation}
Here $a$ is a positive integer. For $p^e\Vert f$ write
$s$ for the least of the valuations of $\beta$ above $p$,
normalized to give $p$ valuation one. In particular $s$ may
be half integral in the ramified case. Since
\[
              \pi_d(\beta):=(\beta-\bar\beta)/\sqrt d=f c
\]
we have $\lfloor s\rfloor\le e+1$.
\begin{enumerate}
 \item At a split prime the two exponents are $s$ and $s+r$,
 $r\ge0$. Take the exponents of $\mathfrak a$ to be
 $s$ and $s+(r\bmod 3)$, using the least nonnegative
 residue. Their sum is a multiple of three.
 \item At an inert or ramified prime put the entire local
 part of $(\beta)$ into $\mathfrak a$. Its norm has
 exponent $2s$, a multiple of three.
\end{enumerate}
The choice of the local ideal thus has $O(1+e)$ possibilities,
and $v_p(a)\ge 2s/3$. The complementary cube root is primitive
at every prime, using Proposition~\ref{prop:local} off $f$.

If $s<e$, the formula for $\pi_d$ shows that $\beta$
is congruent to a rational integer modulo $p^e\OO_K$.
Thus $s$ is integral and every normalized valuation above
$p$ equals $s$. Since $\Nm\beta=x^3$, we have $3\mid s$,
$\mathfrak a_p=p^s\OO_{K_p}$ and $\mathfrak j_p=\OO_{K_p}$.
We retain the additional congruence
\begin{equation}\label{e:line}
       \beta/p^s \bmod p^{e-s}\OO_{K_p}
                    \ \in\ (\Z/p^{e-s}\Z)^\times.
\end{equation}

Fix $\mathfrak a$. The pairs $(J,\alpha)$ satisfying
$\mathfrak a J^3=(\alpha)$, modulo $(J,\alpha)\sim
(zJ,z^3\alpha)$ for $z\in K^\times$, form, if nonempty,
a torsor under the group of virtual units of exponent three.
By the unit theorem there are at most $3h_3(d)$ classes,
including when $d=-3$. For each representative write
$\mathfrak j=zJ$ and $\beta=\alpha z^3$.
Then $z$ is a primitive vector of $J^{-1}$, and conversely
it determines $\beta$ and hence $x,y,c$. In the algebra at
infinity choose a cube root of $\alpha$, componentwise real
in the split case. The lattice $\alpha^{1/3}J^{-1}$ has covolume
$\kappa_\sigma a\sqrt{|d|}$, where $\sigma=\mathrm{sgn}(d)$
and $\kappa_\sigma$ is as in Section~\ref{s:counts}. Both archimedean coordinates
of $\beta$ have size $O_C(B^3)$ by \eqref{eq:mark} and
\eqref{e:support}. Hence the vector $\alpha^{1/3}z$ has
length $O_C(B)$.

For $s<e$ the condition \eqref{e:line} cuts out at most
three projective classes modulo $p^{e-s}$ in a local basis
of $J^{-1}$. Indeed, write $J_p=t_0\OO_{K_p}$. Then
$t_0 z$ is a unit whose cube, multiplied by the fixed unit
$\alpha t_0^{-3}/p^s$, is scalar modulo $p^{e-s}$.
The quotient
\[
        (\OO_{K_p}/p^{e-s}\OO_{K_p})^\times/
                      (\Z/p^{e-s}\Z)^\times
\]
has at most three cube roots of unity. Indeed, reduction
to the residue fields has $p$-group kernel and cyclic image.
Including the nonunits on each projective line gives a
sublattice of index $p^{e-s}$. Combining the local conditions
gives at most $3^{\omega(f)}$ lattices, each of index
$m=\prod_{p^e\Vert f,\ s<e}p^{e-s}$.
The vectors in question remain primitive in each of these
sublattices that contains them.

By the bound for primitive vectors in a planar lattice in the
proof of Theorem~\ref{t:unmark}, each lattice contributes
\[
            \ll_C 1+\frac{B^2}{a m\sqrt{|d|}}
                 \ll_C 1+\frac{f}{a m}.
\]
At a prime with $s<e$ the exponent of $p$ in $f/(a m)$ is
at most $s/3$. At a prime with $s\ge e$ it is at most
$e-2s/3\le e/3$. Since the exponents are integers, summing
over $\mathfrak a$, the virtual units and the projective
classes gives \eqref{e:marks}. Primitivity is essential here.
It removes the error term involving the inverse shortest
length of the new lattice.
\end{proof}

\subsection{The summable estimate}

\begin{proof}[Proof of Theorem~\ref{t:sieve}]
For fixed $d,f$ combine \eqref{e:forms}, Proposition~\ref{p:marks},
Lemma~\ref{lem:quotient} and the two local multiplicity bounds.
At each $p^e\Vert f$ we have at most $e+1$ choices of $k=k_p$.
By \eqref{e:lambda} the exponent of $p$ in the combined estimate is at most
\[
       \lambda(k)+\lfloor e/3\rfloor+\lfloor(e-2k)/3\rfloor
       \le \begin{cases}0&e=1,\\ e&e\ge2.\end{cases}
\]
Indeed $e=1$ forces $k=0$. In general the left side is an
integer at most $(2k+2e+2)/3\le e+2/3$, since $2k\le e$.
Thus the number of orbits for $d,f$ is
\begin{equation}\label{e:tail}
                         \ll_C h_3(d)^2 L(f),
 \quad L(f)=\prod_{p^e\Vert f}
        C_3(1+e)^8 p^{e\ind_{e\ge 2}}
\end{equation}
for an absolute $C_3$. For $f>1$ with all prime factors $>H$,
use \eqref{e:pg} at $T=CB^4/f^2$ and sum \eqref{e:tail}.
The resulting bound is
\[
 \ll_C B^4\left(
  \prod_{p>H}\left(1+\frac{2^8C_3}{p^2}
         +\sum_{e\ge2}\frac{C_3(1+e)^8}{p^e}\right)-1\right)
                         \ll_C B^4/H.
\]
Indeed, each local factor is $1+O(p^{-2})$ and
$\sum_{p>H}p^{-2}\ll H^{-1}$. This proves the theorem.
\end{proof}

\section{Proofs of the main theorems}\label{s:completion}

\subsection{Evaluation of the second moments}

We first count the marked pairs, then remove the mark by
Theorem~\ref{t:unmark}. Let $W_0$ and $\Phi$ be as in
Section~\ref{s:counts}. Fix $R\ge1$, put $X=B^4$, and apply
Theorem~\ref{thm:marked} with the weight
\[
 W(d,t,u)=\ind_{\sigma d>0}\Phi(|d|)\frac1{R^2}
 W_0\left(\frac{u}{R^2\sqrt{|d|}},\frac{t}{R^3|d|^{1/4}}\right).
\]
For fixed $R$ this weight has compact support in the requisite
open set. We impose the fundamental discriminant condition at
the primes $p\le H$. To pass to all primes, first discard those
$c$ divisible by $p^2$ for some $p>H$. By
Corollary~\ref{cor:ctail} their contribution is
$O_W(B^4/H)+o_W(B^4)$. For the remaining $c$,
Theorem~\ref{t:sieve} bounds the contribution of nonfundamental
discriminants by $O_W(B^4/H)$. We may thus let $B$ tend to
infinity and then let $H$ tend to infinity. By absolute
convergence, the product of local ratios in \eqref{eq:main}
tends to one. By Proposition~\ref{prop:ident} the resulting
count, with the factor of $1/2$ in that theorem, is $S_R(X)$.

In the real integral of \eqref{eq:main} make the substitution
\[
                   u=R^2\sqrt{|d|}\,x,\qquad
                   t=R^3|d|^{1/4}c .
\]
The differential $du\,dt/\sqrt{4u^3+d t^2}$ becomes
$R^2\,dx\,dc/\sqrt{4x^3+\sigma c^2}$. Thus for every fixed $R$
we have
\[
 \lim_{X\to\infty}\frac{S_R(X)}X
 =\frac{3}{2a_\sigma\zeta(2)^2}
   \int\Phi\int\frac{W_0(x,c)\,dx\,dc}{\sqrt{4x^3+\sigma c^2}}
 =\frac{9}{2\pi^2} A_\sigma(W_0)\int\Phi .
\]
For the last equality we used \eqref{e:A} and $a_\sigma=\nu_\sigma$.
In particular, the limit is independent of $R$. Letting $R$
tend to infinity and applying Theorem~\ref{t:unmark}, we find
that the mean of $(h_3(D)-1)(\nu_\sigma h_3(D)-1)$ is $3$ for either sign.
Writing $\mathbf E_\sigma$ for the corresponding
mean, we obtain
\[
 \nu_\sigma\mathbf E_\sigma[h_3(D)^2]
    =2+(\nu_\sigma+1)\mathbf E_\sigma[h_3(D)]
    =2+(\nu_\sigma+1)(1+1/\nu_\sigma).
\]
Thus $\mathbf E_\sigma[h_3(D)^2]=1+4/\nu_\sigma+1/\nu_\sigma^2$.
This proves Theorems~\ref{thm:positive} and~\ref{thm:negative}.
\hfill$\square$

\subsection{Congruence conditions and the class of a split prime}

We record two consequences of the fact that the main term in
Theorem~\ref{thm:marked} is a product of local densities. In the
following corollary the fields are ordered as in
Theorems~\ref{thm:positive} and~\ref{thm:negative}.

\begin{cor}\label{cor:local3}
Fix a sign $\sigma$ and any set of residue classes modulo a fixed
positive integer. Restrict to quadratic fields $K$ of that sign whose
discriminants lie in the given classes, and suppose this family has
positive density. Put $\nu=\nu_\sigma$.
\begin{enumerate}
\item The mean of $h_3(D)^2$ is $1+4/\nu+1/\nu^2$.
\item Suppose in addition that a fixed prime $p$ splits in every field
in the family. For either prime $\mathfrak p$ above $p$, put
$h_{3,p}(D)=|(\Cl(K)/\langle[\mathfrak p]\rangle)[3]|$.
The two primes above $p$ have inverse classes, so this definition
is independent of the choice of $\mathfrak p$. The mean of $h_{3,p}(D)^2$ is
\[
                        1+\frac4{3\nu}+\frac1{9\nu^2}.
\]
\end{enumerate}
\end{cor}

\begin{proof}
We first show that, among binary cubic forms over $\Z_p$ with
locally fundamental discriminant, the discriminants are
distributed according to additive measure. We give the four
coefficients the measure of Lemma~\ref{lem:density}. The substitution
$F\mapsto(\det g)^{-1}F((s,t)g)$ for $g\in\GL_2(\Z_p)$ preserves
measure and multiplies the discriminant by $(\det g)^2$.
It remains to compare the masses of the square classes.

Among separable reductions the types $111$, $12$, and $3$
occur in the ratio $1:3:2$ by the proof of Lemma~\ref{lem:density}.
Types $111$ and $3$ give the split quadratic algebra and type
$12$ the unramified field, also at two. Thus the two unramified
classes have equal mass. In the double-root case the discriminant
is $b^2-4d$ up to a unit square, with $b\in p\Z_p$ and
$d\in p\Z_p^\times$ independently uniform. For odd $p$ this
difference is uniform on $p\Z_p^\times$. At two it is uniform
on $8+16\Z_2$ or $12+16\Z_2$ according as $b/2$ is even or
odd, with equal probabilities. Together with the ratio $p:1$
of the separable and double-root contributions, this gives
precisely the additive proportions.

The remaining factor in Lemma~\ref{lem:density} is independent of
$F$. Thus imposing the given congruences in
Theorem~\ref{thm:marked} multiplies the answer by the density of
the family. The absolute error bounds for sieving and removing
the mark still apply. It follows that
$\mathbf E[(h_3(D)-1)(\nu h_3(D)-1)]=3$ in the family. The same local
calculation for the first cubic alone gives
$\mathbf E[h_3(D)-1]=1/\nu$ by the congruence form of the
Davenport--Heilbronn theorem \cite[Theorem~27, Remark~3 and \S8]{BST}
(cf.\ \cite[Corollary~4]{BV}). Alternatively, this count follows
directly from \eqref{e:powerone} below. This proves (i).

For (ii), the number of cubic fields whose corresponding characters
are trivial on $[\mathfrak p]$ is $(h_{3,p}(D)-1)/2$. By class field theory
this amounts to requiring splitting type $111$ at $p$. Among
the split quadratic algebras the ratio of types $111$ and $3$
is $1:2$, even after restricting the discriminant within its unit
square class, since the substitutions above preserve each type.
Thus type $111$ has relative mass $1/3$ in both counts. Consequently
\[
       \mathbf E[h_{3,p}(D)-1]=\frac1{3\nu},\qquad
       \mathbf E[(h_{3,p}(D)-1)(\nu h_3(D)-1)]=1 .
\]
Passing to the quotient by $[\mathfrak p]$ lowers the $3$-rank
by one precisely when $[\mathfrak p]$ is nonzero modulo cubes.
Thus $h_{3,p}(D)$ is either $h_3(D)$ or $h_3(D)/3$. In either case
\[
       3h_{3,p}(D)^2=4h_3(D)h_{3,p}(D)-h_3(D)^2.
\]
The two displayed means give $\mathbf E[h_3(D)h_{3,p}(D)]=1+2/\nu+1/(3\nu^2)$.
Taking means in the identity above and using (i) gives (ii).
\end{proof}

\subsection{The \texorpdfstring{$3$}{3}-ranks of a pair of reflected quadratic fields}

We now evaluate the mean of the product $h_3(D)h_3(D')$ that arose
in Section~\ref{s:descent} and bound the frequency with which
the two $3$-ranks in Scholz's reflection theorem differ.

\begin{cor}\label{cor:jump}
For a real quadratic field of discriminant $D$, let $D'$ be the
discriminant of $\Q(\sqrt{-3D})$. When these real quadratic fields
are ordered by discriminant, the mean of $h_3(D)h_3(D')$ is $10/3$.
The proportion for which the $3$-rank increases upon reflection
has lower limit at least $8/27$ and upper limit at most $1/3$.
The lower densities for which the pair of $3$-ranks is $(0,1)$ or
$(1,1)$ are at least $5/18$ and $5/36$, respectively.
All these assertions hold also under the congruence restrictions
of Corollary~\ref{cor:local3}\textup{(i)}.
\end{cor}

\begin{proof}
Let $j$ be the indicator of an increase in rank. By Scholz's
reflection theorem \cite{Sch} we have $h_3(D')=(1+2j)h_3(D)$.
We may apply the first and second moment formulas separately
to $h_3(D)$ and $h_3(D')$.
Indeed $D'=-3D$ if $3\nmid D$ and $D'=-D/3$ otherwise. Each branch
is a bijection onto the corresponding family of negative fundamental
discriminants with fixed congruence conditions, up to the omission
of $-3$. Since $(h_3(D')-h_3(D))(h_3(D')-3h_3(D))=0$, we have
\[
        4h_3(D)h_3(D')=3h_3(D)^2+h_3(D')^2.
\]
Taking means gives $(3\cdot22/9+6)/4=10/3$.

Writing $\mathbf E$ for the mean in the given family, we have
\[
 \mathbf E[h_3(D)j]=\frac{\mathbf E[h_3(D')]-\mathbf E[h_3(D)]}{2}=\frac13,
 \qquad
 \mathbf E[h_3(D)^2j]=\frac{\mathbf E[h_3(D')^2]-\mathbf E[h_3(D)^2]}{8}=\frac49.
\]
Since $h_3(D)=1$ or $h_3(D)\ge3$, we have
$(4h_3(D)-h_3(D)^2)j/3\le j\le h_3(D)j$. This gives the bounds on the frequency
of an increase. For the pair $(0,1)$ use the lower bound
$(3h_3(D)-h_3(D)^2)j/2$ for its indicator. For $(1,1)$ use
$(h_3(D)-1)(9-h_3(D))(1-j)/12$ as in Corollary~\ref{cor:third}.
Here $\mathbf E[h_3(D)(1-j)]=1$ and $\mathbf E[h_3(D)^2(1-j)]=2$, while
the upper limit of the mean of $1-j$ is at most $19/27$.
The two lower bounds follow.
\end{proof}

\subsection{The distribution of primitive vectors}

We may also retain the mark and ask how the primitive vectors
themselves are distributed. We use the lattices $M$ and the
notions of length and area of Section~\ref{s:counts}.

\begin{cor}\label{cor:vectorlaw}
Let $f$ be a continuous function of compact support on
$\R^2$ or $\C$, according as the discriminant is positive
or negative. In the complex case suppose that $f$ is
invariant under multiplication by a primitive cube root of unity.
In either signature we have
\begin{equation}\label{eq:vectorlaw}
 \mathbf E_\sigma\left[
 (h_3(D)-1)\sum_{1\ne M\in\V_D}
      \sum_{w\in M_{\pr}} f\left(\frac{w}{|D|^{1/4}}\right)
                     \right]
       =\frac{3}{\kappa_\sigma\zeta(2)}\int f(z)\,dz ,
\end{equation}
where $dz$ is ordinary area. In particular for $0<\rho<1/\sqrt2$,
\[
 \mathbf E_\sigma\left[
  (h_3(D)-1)\#\{1\ne M\in\V_D:\ell(M)\le\rho |D|^{1/4}\}
                          \right]
   =\begin{cases}
      6\rho^2/\zeta(2)&(D>0),\\
      3\pi\rho^2/\zeta(2)&(D<0).
    \end{cases}
\]
The conclusions hold also under the congruence restrictions
of Corollary~\ref{cor:local3}\textup{(i)}.
\end{cor}

\begin{proof}
Both sides are unchanged on replacing $f$ by its
average under negation and conjugation, since the set of
lattices is stable under conjugation. We can thus assume
these two symmetries. Conjugation in the real case interchanges
the two coordinates. Put
\[
        x_0=\frac{x(w)}{\sqrt{|D|}},\qquad
        c_0=\frac{c(w)}{|D|^{1/4}} .
\]
On the region where $c_0>0$, the value of $f$
at $w/|D|^{1/4}$ depends only on $x_0,c_0$. Indeed, in the
real case the two points $(u,v)$ and $(-v,-u)$ have the same
image, and these exhaust the fibre since $u^3$ and $-v^3$
are the roots of $T^2-c_0 T-x_0^3$. In the complex case
the fibre is generated by $z\mapsto-\bar z$ and rotation
through $2\pi/3$.

First suppose that the support avoids the zeros of
$c_0$, $x_0$, and $4x_0^3+\sigma c_0^2$.
For a smooth function of $x_0,c_0$ apply the calculation
in Section~\ref{s:completion} at $R=1$, also permitting
$x_0<0$ in the real case. The Jacobian in \eqref{e:A}
is unchanged there. The count on $c_0>0$ with weight
$(h_3(D)-1)/2$ has mean
\[
        \frac{3}{2\kappa_\sigma\zeta(2)}
               \int_{c_0>0} f(z)\,dz .
\]
Here $c_0$ is the second coordinate of the corresponding map
in the proof of Theorem~\ref{t:unmark}. The identity lattice contributes
nothing for large $|D|$ since its only vectors in range
lie on the rational line. Doubling once for the weight
and once for the negative values of $c_0$ gives
\eqref{eq:vectorlaw} on this support.

It remains to remove the three restrictions on the support.
On a dyadic interval $B^4\le|D|<2B^4$, the region
$0<|c_0|<\epsilon$ has $|c|\ll\epsilon B$ and
$|x|\ll_f B^2$. Change the sign of the vector if necessary
and apply Theorem~\ref{t:uniform} with $R$ a constant multiple
of $\epsilon^{1/3}$. By Proposition~\ref{prop:ident}, the
contribution to the mean is $O_f(\epsilon^{2/3})$ in the
limit superior. No nonidentity lattice has a nonzero vector
with $c_0=0$, as shown in Section~\ref{s:uniform}.

For $|c_0|\ge\epsilon$ the other two zero sets have measure
zero in the real orbit charts of Section~\ref{s:unfold}.
Indeed the relative differential $dx/y$ is regular also at
$y=0$, where it equals $dy/(6x^2)$ for fixed $D,c$.
We may majorize shrinking neighbourhoods of these sets by
smooth functions on the charts, dropping the finite conditions
for this upper bound. Equidistribution and the estimate at
the cusps in Section~\ref{s:heights} bound the limiting
contributions by Haar integrals tending to zero. Finally,
a fixed compact set contains a bounded number of primitive
vectors of any normalized lattice, by the argument of
Theorem~\ref{t:unmark}. The second moment bound thus permits
uniform approximation of continuous functions. Approximation
from above and below gives the same formula for balls, whose
boundaries have area zero. The proof of Corollary~\ref{cor:local3}
applies without change to the congruence restrictions.

Finally in a lattice scaled to covolume $\kappa_\sigma$
any two vectors in the ball of radius $\rho$ have
absolute determinant at most $2\rho^2$ in the real
case and $\rho^2$ in the complex case. Thus when
$\rho<1/\sqrt2$ there are either zero or two primitive
vectors in the ball. Its area is $4\rho^2$ or
$\pi\rho^2$, respectively. The last assertion follows.
\end{proof}

\section{A power saving in the second moment}\label{s:effective}

To obtain a power saving we must let both the congruence modulus
and the region in which we count primitive vectors grow with $X$.
We first deduce a bound on the congruence covers, with explicit
dependence on their degree, from the equidistribution estimate
\eqref{eq:emv} at level one and decay of matrix coefficients.

Let $\Psi$ be the characteristic function of any set of binary
cubic forms modulo $N$, invariant under $\SL_2(\Z)$. For $D$
fundamental put
\[
 b_\Psi(D)=
    \sum_{\substack{[F]\ \mathrm{irreducible}\\ \disc F=D}}\Psi(F),
\]
where equivalence is by ordinary $\SL_2(\Z)$ substitution.
Each cubic field of discriminant $D$ gives two classes under
$\SL_2(\Z)$, so $b_1(D)=h_3(D)-1$. Let $\lambda_N(\Psi)$ be the
probability of the condition $\Psi$ on the product, over $p\mid N$,
of the spaces of binary cubic forms over $\Z_p$. At each prime
we use additive probability on the coefficients conditioned on
the discriminant being locally fundamental. We allow $N=1$.

\begin{thm}\label{t:power}
There exist absolute constants $\delta>0$ and $A>0$ such that
for either sign $\sigma$, with $\nu=\nu_\sigma$, we have
\begin{align}
 \sum_{0<\sigma D\le X} b_\Psi(D)
       &=\frac{3}{\nu\pi^2}\lambda_N(\Psi)X
                     +O\big(N^A X^{1-\delta}\big),\label{e:powerone}\\
 \sum_{0<\sigma D\le X} b_\Psi(D)(\nu h_3(D)-1)
       &=\frac{9}{\pi^2}\lambda_N(\Psi)X
                     +O\big(N^A X^{1-\delta}\big).\label{e:powertwo}
\end{align}
In particular for any set $\mathcal A$ of residues modulo $N$,
\begin{equation}\label{e:powerthree}
 \sum_{\substack{0<\sigma D\le X\\ D\bmod N\in\mathcal A}}
    \left(h_3(D)^2-1-\frac4\nu-\frac1{\nu^2}\right)
                  \ll N^A X^{1-\delta}.
\end{equation}
All three sums are over fundamental quadratic field discriminants.
\end{thm}

For the first assertion sharper estimates are available in a
number of cases, including a secondary term for $N=1$
\cite{BTT,TT}. We give the estimates for the two assertions
together in order to make clear the uniformity in $\Psi$.

\subsection{Averaging on a congruence cover}

Let $\mathcal X$ be the spin quotient of Section~\ref{s:periods}
at level one, and let $\pi:\mathcal X'\to\mathcal X$ be a
congruence cover of degree $m$. Denote by $\mu'$ the invariant
probability on a closed $H$-orbit in $\mathcal X'$ and by $\mu$
its projection. Write $\lambda'$ and $\lambda_0$ for Haar probability on
$\mathcal X'$ and $\mathcal X$, respectively. Suppose that $\mu$
is one of the orbit measures in \eqref{eq:emv} of parameter $c$.

We claim that for $f$ smooth and supported at height $A\le L$
in the notation of Section~\ref{s:periods}, there are absolute
constants $a,\epsilon_0>0$ and an integer $j$ such that
\begin{equation}\label{e:cover}
   |\mu'(f)-\lambda'(f)|\ll
          m^{1/2}c^{-\epsilon_0}L^a\|f\|_j ,
\end{equation}
where $\|f\|_j$ is the largest supremum norm of derivatives
through order $j$ in fixed Lie algebra directions, including $f$.

The idea is to average $f$ along a unipotent subgroup of $H$
before summing over the fibres of $\pi$. The average leaves
the integral against $\mu'$ unchanged, while decreasing the
variance with respect to $\lambda'$. Identify $H(\R)$ with
$\SL_3(\R)$ and put $u(t)=I+tE_{12}$. For some fixed $0<\rho<1$
and all sufficiently large $j$ we have
\begin{equation}\label{e:covermean}
 \left\|\frac1Z\int_0^Z (f(u(t)\,\cdot)-\lambda'(f))\,dt
                            \right\|_{L^2(\lambda')}^2
                \ll Z^{-\rho}\|f\|_j^2\qquad (Z\ge2).
\end{equation}
Indeed $G(\R)$ is connected and almost simple of real rank
three with finite centre. By Kazhdan's property~$(T)$ its
representations on $L^2_0(\lambda')$ have a common spectral gap,
since none has invariant vectors. Thus for $f_0=f-\lambda'(f)$ the
matrix coefficient estimates of \cite[\S6.3, (6.4) and (6.10)]{EMV}
give, uniformly in the cover,
\[
   \big|\langle f_0(u(t)\,\cdot),f_0\rangle_{L^2(\lambda')}\big|
          \ll (1+|t|)^{-\rho}\|f\|_j^2 .
\]
Here the $L^2$ norms of the derivatives are bounded by the
corresponding supremum norms since $\lambda'$ is a probability
measure. Integrating at $t-s$ over $0\le s,t\le Z$ proves
\eqref{e:covermean}.

Write $\mathcal A_Z$ for averaging over $0\le t\le Z$.
By invariance under $u(t)$, Cauchy--Schwarz,
and positivity,
\[
    |\mu'(f_0)|^2\le \mu'\big(|\mathcal A_Z f_0|^2\big)
       \le \mu(\mathcal D),\qquad
    \mathcal D(x)=\sum_{\pi(y)=x}|\mathcal A_Z f_0(y)|^2 .
\]
Since each fibre has $m$ points, \eqref{e:covermean} gives
\[
    \lambda_0(\mathcal D)=m\|\mathcal A_Z f_0\|_{L^2(\lambda')}^2
                             \ll m Z^{-\rho}\|f\|_j^2 .
\]
Outside a set of height $O(LZ^{O(1)})$ every translate of $f$
occurring in the average vanishes. There $\mathcal D$ is the
constant $m|\lambda'(f)|^2$. Subtract this constant before applying
\eqref{eq:emv}. The derivatives through order $j$ of the resulting
function are $O_j(m Z^{O_j(1)}\|f\|_j^2)$, by the polynomial
growth of $\Ad(u(t))$. Using the height comparison of
Section~\ref{s:periods} in the weighted Sobolev norm, we obtain
for some fixed $a_1,a_2>0$ and sufficiently large $j$
\[
 |\mu'(f)-\lambda'(f)|^2
    \ll m\bigl(Z^{-\rho}+c^{-\delta}L^{a_1} Z^{a_2}\bigr)\|f\|_j^2 .
\]
Taking $Z$ to be a sufficiently small positive power of $c$
proves \eqref{e:cover}.

\subsection{A quantitative truncation}

On the spin quotient at level one, the Haar expectation of
the number of primitive isotropic planes of covolume at most
$K$, restricted to $A>L$, is
\begin{equation}\label{e:haartail}
                        O_K(L^{-\epsilon_1})
\end{equation}
for $L\ge1$, with $\epsilon_1=1/2$. Indeed the plane measure
has degree five in the two-vector by Section~\ref{s:uniform}.
Summing dyadic annuli in the formula of Section~\ref{s:periods}
thus gives Haar mean $O(u^5)$ for covolumes at most $u$.

Use $A,B_1,E$ as in Section~\ref{s:heights}, with $A$ large.
We claim that the lattice contains a primitive isotropic plane
of covolume $\ll(AB_1)^{-1}$. If $B_1$ is large, the first two
short independent vectors span such a plane after saturation,
by integrality. Otherwise a shortest vector $e$ is isotropic,
and the rank-six lattice in $e^\perp/\R e$ contains a nonzero
isotropic vector of bounded length, as in the first paragraph
of the proof of Lemma~\ref{lem:qcount}. Lift this vector and
saturate the plane it spans with $e$. This proves the claim.
Consequently the probability of a given dyadic range of
$A,B_1$ is $O((AB_1)^{-5})$.

For each plane of covolume at most $K$, take $J^2$ comparable
to the ratio of the reduced lengths. These lengths are
$O_K(1/J)$ and $O_K(J)$, so $J\ll_K A$. Let $k$ count the
inverse minima exceeding $K_0J$, with $K_0$ sufficiently large
in terms of $K$. The pointwise counts at the end of
Section~\ref{s:heights} still apply, including the division
by $J^2$. For $k\le2$ they give
$O_K(P_k^2J^{4-2k}\log^2(2J))\ll_K A^4\log^2(2A)$ planes per
range of $J$. For $k=3$ they give $O_K((AB_1E)^2)$, which is
$O_K((AB_1)^3)$ since $E\le B_1\le A$. Multiplying by
$O((AB_1)^{-5})$ and summing over dyadic $J\ll_K A$, $B_1\le A$
and $A>L$ gives $O_K(L^{-1}\log^3(2L))$, proving \eqref{e:haartail}.

We use the following uniform version of Theorem~\ref{thm:marked}.
Suppose $W$ is supported in a fixed compact subset of its
stated domain, and replace it by
\[
       W_R(d,t,u)=R^{-2}W(d,t/R^3,u/R^2),
                  \qquad 1\le R\le B .
\]
For a test on $c,F$ modulo $M$, invariant under $\SL_2(\Z)$,
with values between zero and one, we can replace $o(B^4)$
in \eqref{eq:main} by
\begin{equation}\label{e:qmarked}
      O\big((MR)^a\|W\|_j B^{4-\epsilon_2}\big)
\end{equation}
for some fixed $a,j,\epsilon_2>0$. The constants may depend
on the support. Here $\|W\|_j$ is the supremum of the ordinary
derivatives up to order $j$, including $W$ itself. It suffices
to prove the estimate for nonnegative tests. For signed $W$ use
$W=(W+\|W\|_0\psi)-\|W\|_0\psi$, where $\psi$ is a fixed
nonnegative smooth cutoff equal to one on the given compact set
and supported in the same open domain. For a finite test that is
not of product type extend the formula by linearity.
In what follows exponents of polynomial losses may be increased,
and positive saving exponents decreased.

Indeed $c\asymp C=R^3B$. A plane test giving
\eqref{eq:partition} is now
\[
                    R^{-2}f_{t/R^3}(R^2 w),\qquad t=c/B ,
\]
where $f$ is the original test for $W$. The invariant degrees
in $w$ are $6,2,3$, respectively. The plane tests have support
in a fixed ball, and their group derivatives of each fixed
order are bounded by corresponding norms of $W$, using the
fixed compact charts. Cut off at $A\le C^\xi$ as before.
The theta function on the cover now has norm through order
$j$ bounded by $O(C^{O_j(\xi)}\|W\|_j)$, uniformly in the
finite test. The covering degree is at most $M^{64}$ by
reduction on the eight-dimensional lattice. Thus
\eqref{e:cover} allows a power saving with polynomial loss
in $M$ for $\xi$ sufficiently small. Equation~\eqref{e:haartail}
bounds the omitted Haar integral by a power saving as well.

The omitted period integral on irreducible planes of nonsquare
discriminant has the same saving as in Section~\ref{s:heights}.
Indeed the two lengths are now comparable to
$R^{-1}/J,R^{-1}J$. In the upper bounds we can enlarge these
to $O(1/J),O(J)$, retaining the multiplicity $\gg J^2$.
All determinant bounds on $J,B_1$ and the polynomial height
truncation remain valid. This proves the required estimate
for the tail, independently of the finite test.

\subsection{The auxiliary splitting conditions and the sum over the levels}

Two steps remain in the proof of \eqref{e:qmarked}. We must
bound the contribution on the compact part from reducible $F$
and square discriminants, and sum the local weights over $c$.

For the first step take the primes $P<p\le2P$, $P=B^\alpha$,
with $\alpha>0$ sufficiently small. For each of the two
reduction types used in Section~\ref{s:unfold} let $Z_p$ be
the indicator that the reduction of $F$ has this type.
For fixed $c$ use the $N_0\gg P/\log P$ primes in this interval
not dividing $c$, losing at most $O(\log B)$ primes. In the
full Haar integral the $Z_p$ are independent with means
$\beta_p$ independent of the lattice and of the unit $c$ at $p$,
since the shear is integral and scaling by a unit preserves
the type. Moreover $\beta_p\gg1$ for each type. Indeed
Section~\ref{s:unfold} gives this lower bound after averaging
over $c\in\Z_p$, and $p\mid c$ accounts for only
$J_p(1-p^{-3})/p=O(J_p/p)$ of the mass $I_p(1)$.

The indicator that \emph{none} of the chosen primes gives this
type is bounded above by
\[
               \frac{\big(\sum_p(Z_p-\beta_p)\big)^2}
                    {(\sum_p\beta_p)^2}.
\]
We use this square as a weight on \emph{each plane} in the
truncated sum, dropping the original finite tests. On expanding
the square, the absolute values of the coefficients have bounded
sum and each term has level at most $4P^2$. Apply \eqref{e:cover}
to these terms and recombine them. Positivity now allows us to
remove the truncation in the Haar integral for an upper bound.
The mixed terms have zero integral by independence. The diagonal
terms give a proportion at most
\[
       \frac{\sum_p\beta_p(1-\beta_p)}{(\sum_p\beta_p)^2}
                 \ll N_0^{-1}\ll P^{-1}\log P.
\]
This saves a power of $B$. Since a reducible cubic cannot have an irreducible
reduction, and a square discriminant precludes the second
type, this proves the assertion. All these estimates are
uniform in $c$ on the truncated part.

For the sum over $c$ apply the formula in Section~\ref{s:unfold}
with $C=R^3B$ and $g(t)$ replaced by $R^{-12}g(t)$.
Indeed, in the real integral for $W_R$ the substitutions
$D_*=R^{-12}D'_*$ and $x_*=R^{-4}x'_*$ give exactly this factor
at $c/B=R^3t$. Since $\|g\|_{C^1}\ll\|W\|_1$ on the fixed
support, the error is $O(MB^3R^{-3}\|W\|_1)$.
This proves \eqref{e:qmarked} for products of local tests.
By the Chinese remainder argument of Section~\ref{s:periods},
any finite test here is a sum of at most $M^5$ such products
of orbit indicators with coefficients bounded by one.

\subsection{The first cubic alone}

For comparison we give the count of the first cubic alone,
which will yield \eqref{e:powerone}. Let $\phi$ be smooth,
nonnegative and supported in $[1/2,3]$. Summing over
$\SL_2(\Z)$-classes of irreducible integral binary cubics
of nonsquare discriminant, we claim that
\begin{equation}\label{e:qfirst}
 \sum_{[F]}\phi(\sigma\discF/B^4)\Psi(F)
   =\frac{\zeta(2)}{2\nu} B^4\int\phi\,
      \frac{\sum_{F\bmod N}\Psi(F)}{N^4}
        +O(N^a\|\phi\|_j B^{4-\epsilon_2})
\end{equation}
after decreasing $\epsilon_2$ if necessary. We have yet to
impose the fundamental discriminant condition.

As in \eqref{eq:partition}, multiply a fixed smooth nonnegative
cutoff of group integral one along the orbits over $[1/2,3]$
by $\phi(\sigma\disc F)$. This gives a nonnegative test $f(F)$
on a fixed compact set with $\|f\|_j\ll_j\|\phi\|_j$.
Unfolding as in Section~\ref{s:unfold} gives the integral of
the sum of $f(gF/B)\Psi(F)$ on $\SL_2(\R)/\SL_2(\Z)$ in
measure of total mass $\zeta(2)$. The integral stabilizers
are trivial. The real coefficient integral of $f$ is
$\int\phi/(2\nu)$ by the binary cubic Jacobian there.

Use $g=k\diag(1/y,y)n$ with $y\gg1$, $k$ compact, $n$ bounded
upper unipotent, and measure a constant times
$y^{-2}d^\times y\,dn\,dk$. In the action by row substitution
the coefficient of $t^3$ after $n$ is unchanged. In the
support of the test it is an integer of absolute value
$O(B/y^3)$ before diagonal scaling. It must be nonzero for
an irreducible cubic. Thus $y\ll B^{1/3}$. The other three
coefficients in triangular order have ranges in translates
of intervals of lengths $O(B/y),O(By),O(By^3)$. Counting
successively gives $O(B^4)$ choices. It follows that
$y>B^\gamma$ costs $O(\|\phi\|_0 B^{4-2\gamma})$ for any
sufficiently small $\gamma>0$.

On $y\le B^\gamma$ first sum over all forms. Riemann
summation in residue classes gives an error
$O(N^{O(1)} B^{3+O(\gamma)}\|\phi\|_1)$, since the
support radius is $O(By^3)$ and the first derivatives
are $O(y^3\|\phi\|_1/B)$. For example compare on each
cube of side $N$ the sum of the test over any subset
of its residues with its integral times the fraction
of the residues retained. The same bound holds for
the separating tests of level $\le4P^2$ in the preceding
argument. In the squares used there, centre $Z_p$ at its mean
for additive measure on \emph{all} binary cubics. By
Section~\ref{s:measures} this is $(1-p^{-1})(1-p^{-2})$
times $1/3$ or $1/2$, respectively. Independence again kills
the mixed terms, giving a power saving for the discarded part.
Restoring the missing cusp volume gives \eqref{e:qfirst}.

\subsection{A sieve with a growing cutoff}

In \eqref{e:qfirst} and \eqref{e:qmarked} we may impose
fundamentality at all primes, with errors of the same form
for some new $a,j,\epsilon_2$. For the second estimate it
will suffice to do so with the finite test $\Psi(F)$
of Theorem~\ref{t:power}. Take $Y=B^\theta$ for a sufficiently
small fixed $\theta>0$. We give the argument for large $B$,
so that $Y>3$. Call a prime bad for a cubic if the
discriminant fails to be locally fundamental there.
For odd $p$ this is a test modulo $p^2$. At $2$ the permitted
discriminants are $1\bmod4$ or $8,12\bmod16$. In either unrestricted main
term the proportion of the bad set is $O(p^{-2})$ by
Section~\ref{s:measures}. At distinct primes the tests
are independent before imposing $\Psi$.

Let $b_p$ indicate that $p$ is bad. Expand
$\prod_{p\le Y}(1-b_p)$ in increasing order of the primes,
stopping each term as soon as the product $\ell$ of its selected
primes exceeds $Y$. The completed terms give
$\sum_{\ell\le Y}\mu(\ell)\prod_{p\mid \ell}b_p$. In each stopped term
$Y<\ell\le Y^2$, and the unexpanded factors have product at most
one. Since each squarefree $\ell$ occurs at most once, the absolute
error is bounded by $\sum_{Y<\ell\le Y^2}\mu(\ell)^2\prod_{p\mid \ell}b_p$.
In either formula the main term for this bound, dropping
$\Psi$, is at most a constant times
\[
 B^4\sum_{Y<\ell\le Y^2}\frac{K^{\omega(\ell)}}{\ell^2}
                       \ll_\eps B^4Y^{-1+\eps}
\]
times the supremum norm of the test, for a fixed $K$.
Here $\omega(\ell)$ counts the distinct prime divisors.
In the marked formula the real mass is independent
of $R$, by changing $t,u$ to $R^3 t,R^2 u$. The same
majorant with $\ell>Y$ bounds the difference between the
truncated main term and the full product, even for a
test $\Psi$ involving primes in the sieve. The levels are at most $16NY^4$. Thus, apart from the
derivative norm of the test, the sum of the errors over
$\ell\le Y^2$ is
\[
      \ll (NR)^a B^{4-\epsilon_2}Y^{4a+2},
\]
where in the first count we take $R=1$. It suffices to take
$\theta(4a+2)<\epsilon_2$ and $\eps<1$.

We are left with discriminants $D=d f^2$ for which $f>1$
and every prime divisor of $f$ exceeds $Y$. In the first
sum, \eqref{e:forms}, summed over the possible contents,
bounds the count for fixed $d,f$ by
\[
        \ll h_3(d)\prod_{p^e\Vert f} K(1+e)^3 p^{\lfloor e/3\rfloor}
\]
with an absolute $K$. Since $\sum_{|d|\le x}h_3(d)\ll x$,
the same product estimate as at the end of
Section~\ref{s:sieve} gives $O(B^4/Y)$ orbits.
In the second sum first discard levels divisible by $p^2$
for some $p>Y$. The argument for Corollary~\ref{cor:ctail},
now with the truncation and \eqref{e:cover} above, costs
\[
               \ll \|W\|_j R^{O(1)}
                        (B^4/Y+B^{4-\epsilon_3})
\]
for some $\epsilon_3>0$. Indeed for each retained height
truncation the full Haar main term is $O(c^3\|W\|_0)$
and the number of excluded levels is $O(C/Y)$ by summing
over multiples of $p^2$. We use the full period tail
bound before any restriction on the levels. Finally
Theorem~\ref{t:sieve} applies to the remainder, with
a polynomial loss in $R$. The only change in its proof
is that the two archimedean coordinates of $\beta$ are
now $O(R^3B^3)$, so the radius in the proof of
Proposition~\ref{p:marks} is $O(RB)$. This proves the
sieving assertion.

\subsection{Removal of the mark and proof of Theorem~\ref{t:power}}

The product of the fundamental proportions in \eqref{e:qfirst}
is $\zeta(2)^{-2}$. Thus the leading term with $\Psi$ becomes
\[
                 \frac{3}{\nu\pi^2}B^4\lambda_N(\Psi)\int\phi .
\]
In the marked sum use the test of Section~\ref{s:completion}
with $\Phi=\phi$ and fix a single admissible $W_0$. This is
precisely the rescaling defining $W_R$. By
Lemma~\ref{lem:density} the factor imposing $\Psi$ in the
fundamental main term is again $\lambda_N(\Psi)$, since the
remaining local measure is independent of $F$. The count
in \eqref{e:marked} with $h_3(D)-1$ replaced by $b_\Psi(D)$
therefore has leading term
\[
              \frac9{2\pi^2}B^4 A_\sigma(W_0)
                                    \lambda_N(\Psi)\int\phi .
\]
To see why the factor of $1/2$ still occurs when $\Psi$
distinguishes the two orientations, fix a representative $F$
of each $\SL_2(\Z)$-class. Each representative gives the full
set of marks, by Section~\ref{s:matrix}. Thus the new weight
is $b_\Psi(D)/2$ in place of $(h_3(D)-1)/2$.

Since $0\le b_\Psi(D)\le h_3(D)-1$, the absolute error estimate
in the proof of Theorem~\ref{t:unmark} applies unchanged to
this weight. Thus for $R=o(B)$ we may replace the sum over
lifts and primitive vectors in \eqref{e:marked} by
$A_\sigma(W_0)(\nu h_3(D)-1)$ at a total cost of
\[
                O\big(B^4\|\phi\|_0(R^{-1}+B^{-\eta})\big).
\]
Take $R=B^\gamma$ for a sufficiently small fixed $\gamma>0$.
The sieved estimates now prove both smooth formulas with
errors $O(N^a\|\phi\|_j B^{4-\epsilon_4})$ for some
$\epsilon_4>0$.

For the interval $B^4<\sigma D\le 2B^4$ use smooth upper
and lower approximations of transition width $B^{-\gamma'}$
in $\sigma D/B^4$. The derivatives through order $j$ cost
$O(B^{j\gamma'})$, so taking $\gamma'$ sufficiently small
retains a power saving. Both sums have nonnegative summands.
Summing dyadic intervals proves \eqref{e:powerone}
and \eqref{e:powertwo}.

Finally take $\Psi(F)=\ind_{\disc F\bmod N\in\mathcal A}$.
By the calculation in the proof of Corollary~\ref{cor:local3}
its mass $\lambda_N(\Psi)$ is the relative additive density of
these residue classes among fundamental discriminants.
Their number up to $X$ in either sign is
\[
         \frac3{\pi^2}\lambda_N(\Psi)X+O(N\sqrt X).
\]
Indeed test fundamentality at $2$ modulo $16$ and exclude
odd square factors by M\"obius inversion through $\sqrt X$.
For the multiples of each odd square the error in counting
the allowed classes in the quotient is $O(N)$, and the omitted
density is $O(X^{-1/2})$. Excluding $D=1$ costs at most one.
Applying \eqref{e:powerone} and \eqref{e:powertwo} to
\[
 \nu h_3(D)^2=(h_3(D)-1)(\nu h_3(D)-1)+(\nu+1)(h_3(D)-1)+\nu
\]
gives \eqref{e:powerthree} and completes the proof.
\hfill$\square$

\appendix
\section{Pencils of ternary cubic forms}\label{ap:pencil}

We give a second interpretation of the count of pairs in
Section~\ref{s:counts}, this time in terms of pencils of ternary
cubics. Both constructions give cubics with vanishing Aronhold
invariant. The Hessian of the plane section in Section~\ref{s:sections} has
the rational linear factor $u$, whereas the Hessians in the pencils
below are irreducible over $\Q$. The pencil count is independent
of the analytic argument. Let $D$ be a quadratic field discriminant,
put $K=\Q(\sqrt D)$, $\sigma=\mathrm{sgn}(D)$, and write $u_D=9$ for $D>0$
and $u_D=3$ for $D<0$.

A cubic tensor here is a symmetric trilinear form $B_f$
over $\Z$ with cubic $f(x)=B_f(x,x,x)$. We normalize its Hessian by
\[
          H_f(x)=\det\big(B_f(x,e_i,e_j)\big)_{i,j=1}^3
                 =6^{-3}H(f)(x),
\]
where $H(f)$ is the determinant of second derivatives as in
Section~\ref{s:descent}. We retain the notation $I(f)$ for the
Aronhold invariant of degree four. We
consider pairs of linearly independent tensors $f,g$ up to
simultaneous change of variables by $\GL_3(\Z)$ and change
of basis of the pencil by $\GL_2(\Z)$.

\begin{thm}\label{thm:pencil}
Consider pairs $f,g$ for which $f$ is smooth, $I(f)=0$,
and $H_f$ is irreducible over $\Q$. Suppose further that
\begin{equation}\label{eq:hes-pencil}
              H_{sf+tg}(x)=P(s,t)R(x),
                      \qquad \disc P=D ,
\end{equation}
where $R$ is a primitive integral polynomial, so that
$P$ is integral and the two factors are unique up to
simultaneous sign. Then the number of orbits is
\[
                            u_D\,\frac{h_3(D)(h_3(D)-1)}6 .
\]
Every nonzero rational member of this pencil is smooth
with $I=0$ and irreducible Hessian. The stabilizer on
integral bases consists just of the simultaneous signs.
\end{thm}

Since $u_D=3\nu_\sigma$, this is exactly $\nu_\sigma h_3(D)(h_3(D)-1)/2$, the count
of pairs in Section~\ref{s:counts} before omitting the identity
in the second factor. Subtracting $(h_3(D)-1)/2$ gives
\eqref{eq:pairnumber}. To obtain the number $(h_3(D)-1)(h_3(D)-3)$ of
surjections from $\Cl(K)$ onto $(\Z/3\Z)^2$, multiply the pencil
count by $6/u_D$ and subtract $3(h_3(D)-1)$.

The reason for considering a pencil is that, in suitable
coordinates, its two generators determine by their cross product
a generator of the cube of an ideal. We describe this construction
in the trace dual of a cubic field.

\subsection{The common directions}

In characteristic zero a smooth ternary cubic with $I=0$
is diagonalizable over an algebraic closure. Indeed, take
Weierstrass coordinates at a flex and write the equation as
$y^2z=x^3+axz^2+bz^3$. The Aronhold quartic is then a
nonzero constant times $a$. When $a=0$ smoothness implies
$b\ne0$, so all such cubics are equivalent to the Fermat
cubic. Its Hessian is $x_1x_2x_3$, so the three
directions are determined by the Hessian factors.

Work in coordinates in which $f=x_1^3+x_2^3+x_3^3$.
In $H_{f+tg}$ the coefficient of $t$ is
\[
      \sum_i B_g(x,e_i,e_i)\prod_{j\ne i}x_j.
\]
Proportionality to $x_1x_2x_3$ forces all entries
$B_g(e_i,e_i,e_j)$ for $i\ne j$ to vanish.
Now write $b=B_g(e_1,e_2,e_3)$. The coefficient
of $t^2$, modulo the span of $x_1x_2x_3$, is
$-b^2(x_1^3+x_2^3+x_3^3)$. Hence $b=0$ and
$g$ is diagonal in the same coordinates.

Return to the original rational coordinates. The three Hessian
factors are conjugate by irreducibility and linearly independent,
so the coefficient of $x_1$ in each is nonzero. Normalize it to
one. The coefficients of any one factor $\ell$ then form a basis
of the cubic field $C$ they generate, since the three embeddings
give an invertible matrix. Comparing the diagonal coefficients gives
\[
          f=\Tr_{C/\Q}(\alpha\ell^3),\qquad
          g=\Tr_{C/\Q}(\beta\ell^3)
\]
for $\Q$-linearly independent $\alpha,\beta\in C$. Every nonzero
rational combination $s\alpha+t\beta$ has three nonzero conjugates,
proving the assertion about the rational members of the pencil.

\subsection{A cross product in the trace dual}

Write $\OO=\OO_C$, $D_C=\disc C$ and $\Dfr$ for the
different. Set
\[
        I=\ell(\Z^3),\quad J=\OO I,\quad
        n=\Nm J,\quad j=[J:I],\quad i=[J^3:I^3].
\]
Here lattice products are additive spans and ideal norms are
positive. We claim that $\Nm_{C/\Q}(\ell)/n$ is primitive and
$i\mid j$. Work locally, dividing $\ell$ by a generator of $J$
so that $J=\OO$. Since $\OO I=\OO$, the coefficients of $\ell$
cannot all vanish in any residue field factor. Thus modulo $p$
the norm is a product of nonzero linear forms over $\overline\F_p$,
with multiplicities at ramified primes. This proves primitivity.
After a finite unramified extension with sufficiently large residue
field, the norm therefore takes a unit value. For the resulting
unit $v\in I$, the inclusion $v^2 I\subseteq I^3$ gives $i\mid j$,
since unramified extension preserves the lengths of both quotients.

Take $R=\Nm_{C/\Q}(\ell)/n$ in \eqref{eq:hes-pencil}. The squared
determinant of the conjugate forms is $D_C j^2n^2$, so taking
the determinant of the trace form gives
\[
                P(s,t)=D_C j^2 n^3\Nm_{C/\Q}(s\alpha+t\beta).
\]
Each root of $P$ generates a copy of $C$ since $\beta/\alpha$
is nonrational.

By trilinear integrality $\alpha,\beta$ lie in the trace dual
$(I^3)^\vee$. Orient this lattice and define $\gamma\in I^3$ by
\[
             \Tr_{C/\Q}(\gamma z)=
                  \det_{(I^3)^\vee}(\alpha,\beta,z)
                         \quad (z\in C).
\]
Then
\begin{equation}\label{eq:cross}
     \boxed{\displaystyle
       \disc P=D_C\left(\frac{j^4\Nm_{C/\Q}\gamma}
                                      {i^3 n^3}\right)^2 .}
\end{equation}
To check this in the three embedding coordinates, write
$w$ for the ordinary cross product of the embedding
columns of $\alpha,\beta$. The embedding column of
$\gamma$ is $\pm\sqrt{D_C}\,i n^3 w$ since the dual
determinant is the reciprocal of the determinant of
$I^3$. On the other hand the discriminant of the
product of the three conjugate linear factors of
$s\alpha+t\beta$ is $(w_1 w_2 w_3)^2$. Substituting for $w$ and using the fourth power of the
scalar $D_C j^2n^3$ gives \eqref{eq:cross}, including its sign.

By \eqref{eq:cross} the quadratic resolvent of $C$ has
discriminant $D$, so $D_C/D$ is an integer square. Also
$|\Nm\gamma|/n^3$ is a positive integer
as $\gamma\in J^3$. Thus \eqref{eq:cross} and
$j^4/i^3=j(j/i)^3$ force $D_C=D$, $j=i=1$ and $\gamma\OO=I^3$.
In particular $\gamma$ is primitive in $I^3$, so by its determinant
definition $\alpha,\beta$ span the entire plane perpendicular
to $\gamma$ in the dual. Hence
\begin{equation}\label{eq:plane}
       \Z\alpha+\Z\beta=\gamma^{-1}U_C,\qquad
       U_C=\{\delta\in\Dfr^{-1}:\Tr_{C/\Q}(\delta)=0\}.
\end{equation}

\subsection{Counting the orbits}

Conversely, given the field $C$ of discriminant $D$
and $I^3=\gamma\OO$, choose a basis of $I$ for
$\ell$ and a basis of the plane in \eqref{eq:plane}
for $\alpha,\beta$. This gives integral tensors
satisfying \eqref{eq:hes-pencil}, by reversing the
calculations. Rescaling $\ell$ by $z\in C^\times$
replaces the pair $(I,\gamma)$ by $(zI,z^3\gamma)$
and accounts for the only ambiguity besides sign
and field isomorphism, by uniqueness of the three
directions. The sign of $\gamma$ is absorbed by
$z=-1$. Since $C$ is non-Galois, an integral stabilizer
acts on $I$ by multiplication by a unit $u$. It preserves
the trace plane in \eqref{eq:plane}, so $u^{-3}$ preserves
its annihilator $\Q\gamma$. Thus $u^3\in\Q^\times$,
whence $u=\pm1$. This gives precisely the simultaneous signs.

There are $u_D|\Cl(C)[3]|$ such pairs by the unit
theorem. The number of cubic fields of discriminant
$D$ is $(h_3(D)-1)/2$ by class field theory and for each
one we have $|\Cl(C)[3]|=h_3(D)/3$ by the unramified rank formula
proved below.
This proves Theorem~\ref{thm:pencil}.
\hfill$\square$

\subsection{The cubic fields and their class groups}

Write $B_E$ for the $3$-primary part of $\Cl(E)$ and use
additive notation and arithmetic Frobenius. Put
$V=\Cl(K)/3\Cl(K)$. The cubic fields $C$ of discriminant $D$
correspond to lines $\langle\chi\rangle$ in
$V^\vee=\operatorname{Hom}(V,\F_3)$ via the unramified cyclic
extension $N/K$ of degree three cut out by $\chi$.
Indeed conjugation acts on $B_K$ as inversion, so $N/\Q$
has group $S_3$ and $C$ is the fixed field of an involution.
If a rational prime $\ell$ ramifies in $K$, the prime ideal
of $K$ above it has class of order dividing two. Its image
under $\chi$ is therefore zero, and it splits completely in
$N/K$. Hence $C\otimes\Q_\ell=\Q_\ell\times K_\ell$ at each such
prime. All other finite primes are unramified in $C$, and
the signature of $C$ is determined by that of the quadratic
resolvent $K$. Thus $\disc C=D$.
Conversely, the Galois closure of a cubic field of fundamental
discriminant $D$ has quadratic resolvent $K$. At every $\ell\mid D$
the cubic algebra is $\Q_\ell\times K_\ell$, as shown in
Section~\ref{s:matrix}. Hence the closure is unramified over $K$
at every finite prime, and also at infinity since its degree
over $K$ is odd.

We give the argument for the unramified case of Gerth's rank
formula \cite{G}, since it determines the multiplicity in the
pencil count. For $\chi\ne0$ we shall construct an isomorphism
\begin{equation}\label{eq:gerth}
               \Cl(C)/3\Cl(C)\simeq
                       \ker(\chi:V\longrightarrow\FF_3).
\end{equation}
Put $A=B_N$, $B=B_K$, and $B_0=\ker(\chi:B\to\FF_3)$.
Let $\sigma\in\Gal(N/K)$ correspond to $1\in\FF_3$ under
$\chi$, and let $\tau$ be the involution fixing $C$.
Thus $\tau\sigma\tau=\sigma^{-1}$.

Write $A=A^+\oplus A^-$ for the two eigenspaces of $\tau$.
Extension of ideals identifies $B_C$ with $A^+$, since extension
and norm compose to $2$ and $1+\tau$ in the two directions.
The operator $t=\sigma-\sigma^{-1}$ carries each eigenspace into the other.

We claim that the ideal norm induces $A/tA\simeq B_0$.
To see this, let $L$ be the Hilbert $3$-class field of $N$.
It is Galois and unramified over $K$ and contains the Hilbert
$3$-class field of $K$. Thus $G=\Gal(L/K)$ has abelianization
$B$, and the norm is induced by inclusion of $A=\Gal(L/N)$ in
$G$. Its image is $B_0$. Since $A$ is abelian and $G/A$ is
generated by $\sigma$, we have $[G,G]=(\sigma-1)A=tA$,
as $t=-(\sigma-1)\sigma$. In particular $A^+=t A^-$ and
$A^- /t A^+\simeq B_0$, since $\tau$ acts by
inversion on $B_0$. On $A^+$ the operator
$1+\sigma+\sigma^2$ vanishes, being the norm
followed by extension from $K$. Therefore
$t^2=-3$ there.

It remains to determine the kernel on the minus part.
We claim that
\begin{equation}\label{eq:ambiguous}
      \ker(t:A^-\to A^+)=j_{N/K}(B)
\end{equation}
where $j$ denotes extension of ideals. Since
$t=-(\sigma-1)\sigma$, its kernel on $A$ is the subgroup of
$\sigma$-invariant classes. For such a class choose a
representative $\mathfrak a$ and write
$\sigma\mathfrak a=(z)\mathfrak a$.
The class of $\Nm_{N/K}z$ in
$\OO_K^\times/\Nm_{N/K}\OO_N^\times$
is independent of the choices. Its kernel consists
precisely of extended classes. Indeed adjust $z$ by
a unit to have norm one, then use Hilbert 90 to make
the representative ideal invariant. Invariant ideals
are extended because $N/K$ is unramified.
For $\tau\mathfrak a$ the corresponding generator
may be taken as $\tau\sigma^{-1}(z^{-1})$.
Its norm is $\tau(\Nm z)^{-1}$, which agrees with
$\Nm z$ modulo norms of units, since the absolute norm
of a unit is $\pm1$ and both signs are norms.
Hence the quotient by the extended classes has
trivial $\tau$ action. Its three-primary minus part
vanishes. This proves \eqref{eq:ambiguous}.

Now $t:A^-\to A^+$ is onto and carries $tA^+$ onto $3A^+$.
Its kernel maps onto $3B$ under the ideal norm by
\eqref{eq:ambiguous}. Hence $t$ induces an isomorphism
$B_0/3B\simeq A^+/3A^+$. This proves \eqref{eq:gerth} and
gives $|\Cl(C)[3]|=h_3(D)/3$ as required.


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\small
\bibitem{B} M. Bhargava, \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v159-n1-p03.pdf}{Higher composition laws I. A new view on Gauss composition, and quadratic generalizations}, \emph{Ann. of Math.} \textbf{159} (2004), 217--250.
\bibitem{BES} M. Bhargava, N. D. Elkies and A. Shnidman,
\href{https://doi.org/10.1112/jlms.12271}{The average size of the $3$-isogeny Selmer groups of elliptic curves $y^2=x^3+k$}, \emph{J. Lond. Math. Soc.} (2) \textbf{101} (2020), 299--327.
\bibitem{BS} M. Bhargava and A. Shankar,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v181-n2-p04-p.pdf}{Ternary cubic forms having bounded invariants, and the existence of a positive proportion of elliptic curves having rank 0}, \emph{Ann. of Math.} (2) \textbf{181} (2015), 587--621.
\bibitem{BST} M. Bhargava, A. Shankar and J. Tsimerman,
\href{https://www.math.toronto.edu/~ila/BST.pdf}{On the Davenport--Heilbronn theorems and second order terms}, \emph{Invent. Math.} \textbf{193} (2013), 439--499.
\bibitem{BTT} M. Bhargava, T. Taniguchi and F. Thorne,
\href{https://arxiv.org/abs/2107.12819}{Improved error estimates for the Davenport--Heilbronn theorems}, \emph{Math. Ann.} \textbf{389} (2024), 3471--3512.
\bibitem{BV} M. Bhargava and I. Varma,
\href{https://doi.org/10.1112/plms/pdv062}{The mean number of $3$-torsion elements in the class groups and ideal groups of quadratic orders}, \emph{Proc. London Math. Soc.} \textbf{112} (2016), 235--266.
\bibitem{CL} H. Cohen and H. W. Lenstra, Jr.,
Heuristics on class groups of number fields, in \emph{Number Theory} (Noordwijkerhout, 1983), Lecture Notes in Math. \textbf{1068}, Springer, 1984, 33--62.
\bibitem{CT} H. Cohen and F. Thorne,
\href{https://doi.org/10.1307/mmj/1401973050}{Dirichlet series associated to cubic fields with given quadratic resolvent}, \emph{Michigan Math. J.} \textbf{63} (2014), 253--273. See also the \href{https://arxiv.org/abs/1301.3563}{preprint}.
\bibitem{D} H. Davenport and H. Heilbronn,
\href{https://www.math.toronto.edu/~ila/DH2.pdf}{On the density of discriminants of cubic fields II}, \emph{Proc. Roy. Soc. London Ser. A} \textbf{322} (1971), 405--420.
\bibitem{EMV} M. Einsiedler, G. Margulis and A. Venkatesh,
\href{https://arxiv.org/abs/0708.4040}{Effective equidistribution for closed orbits of semisimple groups on homogeneous spaces}, \emph{Invent. Math.} \textbf{177} (2009), 137--212.
\bibitem{G} F. Gerth III,
\href{https://doi.org/10.4064/aa-30-4-307-322}{Ranks of $3$-class groups of non-Galois cubic fields}, \emph{Acta Arith.} \textbf{30} (1976), 307--322.
\bibitem{Ta} R. E. Kottwitz, \href{https://doi.org/10.2307/2007007}{Tamagawa numbers}, \emph{Ann. of Math.} (2) \textbf{127} (1988), 629--646.
\bibitem{P} C. Pagano, \href{https://github.com/google-deepmind/superhuman/blob/main/cohen_lenstra/second_moment_3_torsion.pdf}{The second moment of the $3$-torsion in class groups of quadratic fields is bounded}, preprint, December 3, 2026. See also the \href{https://github.com/google-deepmind/superhuman/tree/main/cohen_lenstra}{accompanying formalization} of the upper bound in the imaginary case.
\bibitem{Sch} A. Scholz,
\href{https://doi.org/10.1515/crll.1932.166.201}{\"Uber die Beziehung der Klassenzahlen quadratischer K\"orper zueinander},
\emph{J. Reine Angew. Math.} \textbf{166} (1932), 201--203.
\bibitem{TT} T. Taniguchi and F. Thorne,
\href{https://arxiv.org/abs/1102.2914}{Secondary terms in counting functions for cubic fields}, \emph{Duke Math. J.} \textbf{162} (2013), 2451--2508.
\end{thebibliography}
\end{document}